\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{174965}
\definecolor{soft}{HTML}{587380}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The nondeterministic parity index and cost monadic logic on infinite trees}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Bu}{B\"uchi}
\newcommand{\N}{\mathbb N}

\newcommand{\eps}{\varepsilon}
\newcommand{\Tree}{\{0,1\}^*}

\newcommand{\pow}[2]{#1^{[#2]}}
\newcommand{\join}{\mathbin{\|}}
\newcommand{\bx}{\mathsf{B}}
\newcommand{\ax}{\mathsf{A}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1}\quad}
\usepackage[final,notref,notcite]{showkeys}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\newcommand{\low}{\ensuremath{\mathrm{Low}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The nondeterministic parity index\\[3pt]
and cost monadic logic on infinite trees\par}
\medskip
{\small 26 December 2026}
\end{center}
\begin{abstract}
We decide whether a regular language of infinite binary trees can
be recognized by a nondeterministic parity automaton with priorities
in a prescribed interval. More generally, we decide separation by
such an automaton and construct a separator whenever one exists.

We express separation by a sentence of cost monadic second-order
logic on the full binary tree. A single bound must work for all
inputs, with a choice of run on each input. We show that the
general boundedness problem of this logic is undecidable. Finite
value of sentences is $\Sigma^0_1$-complete and domination of
costs is $\Pi^0_2$-complete. For sentences with a monadic prefix
over positive cardinality tests and ordinary MSO predicates,
finite value is decidable for both three-block orders. With four
blocks we prove decidability for
$\exists^*\forall^*\exists^*\forall^*$ and undecidability for
$\forall^*\exists^*\forall^*\exists^*$.

Both the separation algorithm and the positive four-block
algorithm select a bounded number of histories to refute proposed
bounds. This gives a translation from nondeterministic $B$-parity
to nondeterministic $S$-parity tree automata. The inclusion of
cost classes is strict. For one fixed nondeterministic $S$-\Bu{}
automaton, minimizing over a single set of nodes makes uniform
boundedness on a supplied safety domain undecidable.
\end{abstract}

\section{Introduction}

How many priorities does a nondeterministic automaton need to
recognize a given language of infinite trees? On infinite words two
priorities suffice. On trees the nondeterministic Rabin--Mostowski
hierarchy is strict \cite[Theorem~2.1]{NW}. Even the question whether
a given regular tree language has a nondeterministic \Bu{} automaton
has resisted a general decision procedure \cite{IL}.

One approach, due to Colcombet and L\"oding \cite{CL}, asks instead
how large certain counters need to become. It led to a more general
question. Can we decide whether a single finite bound suffices in
a monadic second-order description of an infinite tree? For the
index problem we give an algorithm. For the general question we
give an undecidability proof. We also identify a change of quantifier
order that separates the two answers.

The two algorithms meet in a game on a finite graph. For separation
we ask whether the cost of labeling a run stays bounded over all
inputs in a regular language. For the decidable four-block order we
ask whether a cost is finite on at least one input. We will see why
in the second case it suffices to find a regular input. On such an
input the finite game can use a generator of that one tree as its
constraint. Both reductions use the same way of combining histories
that refute a proposed bound.

We work with full ordered binary trees over a finite alphabet.
An index $J$ is a nonempty finite interval of nonnegative integers.
A $J$-automaton is a nondeterministic parity tree automaton using
only priorities in $J$. On each branch the largest priority seen
infinitely often must be even. In particular $[1,2]$ means \Bu{}
and $[0,1]$ means co-\Bu{}. Regular languages are presented by
nondeterministic parity automata of arbitrary index.

\begin{thm}[Separation]\label{sep}
Given regular tree languages $X,Y$ over a common alphabet and an index
$J$, it is decidable whether a $J$-automaton $B$ exists such that
\[
                       X\subseteq L(B)\subseteq\overline Y.
\]
If one exists, one can construct it.
\end{thm}

\noindent
The input carries no disjointness promise and no bound on the number
of states of $B$. Taking $Y=\overline X$ gives the following result.

\begin{cor}[Index]\label{index}
For every regular tree language one can compute all its minimal
nondeterministic parity indices up to even translation, and construct
equivalent automata for them.
\end{cor}

Indeed it suffices to query intervals beginning at zero and at one.
For an input with $n$ states, an interval of length $2n+2$ always
suffices. Rename the distinct priorities in increasing order, taking
each time the least available larger number of the required parity.
Keep the minimal feasible intervals under inclusion up to even shifts.

\heading{One bound for all assignments.}
The domain of the logic is the set $\Tree$ of nodes with its two
successor relations. Sets range over arbitrary subsets of this
domain. In Cost-MSO one may use the additional tests $|Z|\le b$
positively, with the same natural number $b$ throughout
\cite[Section~II.B]{cms}. A formula with free variables defines a
cost on assignments, the least $b\in\N=\{0,1,\ldots\}$ making it
true, with value $\infty$ on failure. The \emph{finite-value problem}
for sentences asks whether such a $b$ exists. It is chosen before
any quantifier of the sentence. Tree letters and other finite labels
can be encoded by tuples of sets using a total surjection from bit
patterns to letters.

For costs on the same input space write $F\preceq_D G$ if
\[
  \forall b\in\N\ \exists c\in\N\ \forall t\in D\qquad
                  G(t)\le b\ \Longrightarrow\ F(t)\le c.
\]
We call this \emph{domination} and omit $D$ for the whole space.
Equivalence means mutual domination, that is, boundedness on the
same sets of inputs. Uniform boundedness on $D$ is domination by
zero there. A deterministic safety condition checks a tree by
propagating states from the root, sending a prescribed pair to
the children at each step. An undefined transition rejects.
A tree passes if this never happens.

\begin{thm}[Cost-MSO]\label{cost:hard}
Finite value of sentences is $\Sigma^0_1$-complete. Hardness holds
for a fixed ordinary MSO predicate $\theta$ in
\[
  \forall t\ \exists X\ \forall U\ \exists Z\
    \bigl((D(t)\to\theta(t,X,U,Z))\land |Z|\le b\bigr),
\]
where only the deterministic safety condition $D$ is supplied.
The inner cost on $t$ before restriction to $D$ is finite everywhere.
Here $t,X,U$ are fixed finite tuples of sets and $Z$ is one set.

Domination and equivalence of Cost-MSO costs are
$\Pi^0_2$-complete. Hardness already holds for a fixed pair of
everywhere finite costs on varying deterministic safety domains.
\end{thm}

Completeness is under computable many-one reductions. We can
equivalently incorporate the domain into the formulas by giving
the costs value zero outside it. In Corollary~\ref{cost:five}
we count \emph{all} monadic quantifiers in the hard sentences.
Five individual sets and two first-order variable names suffice.

\heading{The boundary.}
Count blocks of set quantifiers before a positive Boolean
combination of ordinary MSO predicates and cardinality tests on
the displayed variables. The ordinary predicates can contain
quantifiers of their own but have no access to $b$. Each star
allows a finite block of arbitrary length, including length zero.
Decidability here concerns sentences with the indicated prefix,
with the matrix also supplied as input.

\begin{thm}[Quantifier order]\label{cost:boundary}
Finite value is decidable for
$\exists^*\forall^*\exists^*\forall^*$, hence for both orders
of three blocks. It is $\Sigma^0_1$-complete for
$\forall^*\exists^*\forall^*\exists^*$ and every alternating
order of five or more blocks.
\end{thm}

Separation will give a sentence with prefix
$\forall t\,\exists L\,\forall U$. Here $L$ labels a run with
one history per address, and $U$ tests a finite sequence of
factors. In Theorem~\ref{cost:hard} the decoration $X$ fixes only
part of a strategy. Several histories may reach the same address.
Now $U$ supplies a table of replies and the last existential
block lets us answer it by one play, counting payments in $Z$.

\heading{Three conjectures.}
Colcombet \cite[Section~9.1]{HDR} proposed a route to deciding
domination in Cost-MSO (Conjecture~9.1) via an effective coincidence
of two classes of counter automata (Conjecture~9.2), in turn via
finite memory with a change of bound (Conjecture~9.3).
Theorem~\ref{cost:hard} rules out the decision procedure. The two
intermediate questions admit more precise answers.

A nondeterministic $B$ machine minimizes the peak over accepting
runs. An $S$ machine maximizes the least value seen at designated
checks. Guessing a set takes an infimum in the first model and
a supremum in the second. We can convert $B$-parity machines
to $S$-parity machines up to equivalence (Theorem~\ref{cost:bs}).
The reverse conversion fails even without effectiveness
(Corollary~\ref{cost:strict}). In terms of free inputs these
classes correspond exactly to $\exists^*\forall^*$ and
$\forall^*\exists^*$, respectively (Section~\ref{cost:projection}).
Minimizing an $S$ cost over one set can already take us outside
the $S$ class. Theorem~\ref{negative} below gives
an exact memory obstruction for the $\mathrm{hB}\wedge\text{parity}$
part of Conjecture~9.3.

\heading{Where the difficulty lies for separation.}
Suppose we want a \Bu{} separator. We can enumerate candidates and
test them. To certify a negative answer we need to rule out even
automata with arbitrarily many states. Following Colcombet and
L\"oding \cite{CL}, we use a specially chosen automaton $A$ for
$\overline Y$. An accepting run of a separator guides an accepting
run of $A$ on the same tree. On that run of $A$, mark the nodes
where the separator visits a \Bu{} state. Along every branch we must see infinitely many
marks. There is also a finite constraint. For instance, if priority
$3$ is the greatest priority of $A$, we cannot have too many
consecutive intervals each containing both a mark and a $3$. Two
of their starting points would repeat a pair of states. Repeating
the intervening segment forever would make the separator accept
while its guided run rejects.

This bound can replace the unknown separator. Fixing a bound makes
the constraints finite-state, and guessing the run and its marks
then gives a \Bu{} automaton. We have to decide whether \emph{one}
bound works on \emph{every} tree of $X$. Different trees may use
different runs. On a given tree a choice made at a node has to
work for both children.

\heading{The main step for separation.}
View the construction of the labeled run as a game. Eve offers a
transition and a target priority, Adam chooses a child. Many histories
of Eve's choices can lead to the same node and state. If Adam needs an
unbounded record of those choices, we cannot write his strategy on the
tree over a fixed finite alphabet. Theorem~\ref{sim} shows that such
an alphabet suffices if we allow a uniform change in the bound. The proof
also works when the replies depend on the target priority.
We can now guess Adam's replies at every node and look
for a branch on which Eve can still win. The finite game of
Section~\ref{sec:finite} tests whether, for arbitrarily large
bounds, some tree in $X$ admits a choice of replies leaving
\emph{no} such branch.

\heading{Limits of memory trade-offs.}
What if we ask the player who must \emph{keep} a counter bounded
to use little memory? For one counter and co-\Bu{}, the worst case
among games winnable at peak $N$ requires exactly $N+1$ memory
states, even after any prescribed relaxation to $K\ge N$. Here width counts
the vertices at a single tree address, and peak bounds the counter
value at every step of every play.

\begin{thm}[Memory on tree arenas]\label{negative}
For every $N\ge1$ and $K\ge0$ there is a regular binary tree arena of
width two with one counter and a co-\Bu{} condition on which Eve
wins with peak $N$, but no strategy with at most $N$ memory states
wins with peak $K$.
\end{thm}

The arena, including its full binary address, is visible for free.
Section~\ref{sec:payment} proves this result independently and explains
its bearing on the Colcombet--L\"oding conjecture.

\heading{Certificates and complexity.}
On a negative instance, a different tree of $X$ might at first seem
necessary to refute each candidate. For each state bound a single tree suffices.
A \emph{regular tree} is the unfolding of a finite rooted graph with
a letter and two ordered successors at each vertex. Call such a graph
a generator.

\begin{thm}[Common witnesses]\label{miss}
Fix a negative instance of Theorem~\ref{sep}. For each $n\ge1$ one
can construct a single regular tree in $X$ rejected by every
$J$-automaton of at most $n$ states whose language misses $Y$.
Its generator has size polynomial in $n$ and both its undirected
pathwidth and its directed cycle rank are bounded independently of
$n$. The polynomial and the bounds are computable from the instance.
\end{thm}

For explicit input tables we obtain $4$-EXPTIME for separation
and $5$-EXPTIME for index, including synthesis
(Section~\ref{sec:complexity}). Appendix~\ref{app:domains} takes a
different perspective on restrictions of the input. It characterizes
the regular domains in which \emph{every} regular sublanguage admits
a given index.

\heading{Related work and consequences.}
Niwi\'nski and Walukiewicz \cite{NW} solved the nondeterministic
index problem for deterministic inputs. Facchini, Murlak and
Skrzypczak \cite{FMS} extended that result to game automata.
Colcombet, Kuperberg, L\"oding and Vanden Boom
\cite[Theorem~9]{CKLV} decided co-\Bu{} definability for arbitrary
regular inputs. Niwi\'nski and Skrzypczak \cite{NS} decided index
when the output is required to be guidable. Their Corollary~24
shows that this requirement can raise the index arbitrarily.
Clemente and Skrzypczak \cite{CS} decided separation with deterministic
or game automata as outputs.

Colcombet and L\"oding \cite{CL} reduce index to uniform
universality of distance-parity automata. Section~\ref{cost:prefix}
decides both this problem and their limitedness problem.
Idir and Lehtinen \cite{IL} use register games. We take their condition
on consecutive factors as a game objective in its own right.
For guidable inputs our result also decides the equivalent
conditions of \cite[Theorems~2 and~3]{IL} on attractor decompositions
and universal trees for $[1,2j]$.

We can also decide whether an arbitrary regular tree language is
definable in weak monadic second-order logic. Every weakly
definable language admits a \Bu{} automaton \cite[Section~4]{CKLV}.
If the \Bu{} test succeeds, apply the weak definability test
of \cite[Theorem~10]{CKLV} to the automaton we obtain. On this
\Bu{} class one can also apply the topological dichotomy of
Skrzypczak and Walukiewicz \cite{SW}. The general alternating
index problem and the problem of deciding Borelness for all regular
tree languages are outside the scope of our result.

Kuperberg, Niwi\'nski, Parys and Skrzypczak
\cite[Theorem~7.1 and Section~8]{KNPS} study index quantifiers
\emph{inside} MSO. The recognizing automaton may depend on fixed
parameter sets. The resulting theory on trees is undecidable
even for safety. Corollary~\ref{index} answers the case of one
outermost nondeterministic parity index query without parameters.

\heading{Cost logic.}
Colcombet and Rabinovich \cite[Section~1.3]{CR} ask about
Cost-MSO on the full binary tree. Restriction to finite sets gives
weak cost logic \cite{Weak}. Finiteness is decidable even for weak
quantitative counting MSO \cite[Theorem~1(b)]{KLLL}. The quasi-weak
fragment allows some quantifiers over infinite sets
\cite[Theorem~2 and Corollary~3]{cms}. Our sets are unrestricted.

On infinite words MSO with the unbounding quantifier is undecidable
\cite{BPT}. Even a predicate for unbounded gaps in a set suffices
\cite[Theorem~1.3]{BDGPS}. Such a predicate can test unboundedness
\emph{after} a set is chosen. Here the bound precedes every choice.
We use the tree to test a column of a computation across many
histories with the same instruction.

\clearpage
\begingroup\small
\heading{Reading guide.}
For separation follow Sections~\ref{sec:game}--\ref{sec:finite}.
For the positive four-block order start at Section~\ref{cost:prefix}.
It uses the $B$ to $S$ conversion of Section~\ref{cost:routing}
and the finite game of Section~\ref{sec:finite} on a single regular
tree. Appendix~\ref{app:word} supplies the word construction for both.
The undecidability proof in Sections~\ref{cost:tables}--\ref{cost:machine}
can be read directly after the introduction. Section~\ref{cost:projection}
combines the two arguments to separate the automaton classes.
Section~\ref{sec:scope} describes the Lean proofs.

\let\contentsgap\addvspace
\renewcommand{\addvspace}[1]{\contentsgap{.35em}}
\tableofcontents\endgroup

\medskip
\subsection*{Guide to the main results}
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Result & Statement & See page\\
\midrule
Separation and synthesis & Theorem~\ref{sep} & \pageref{proof:sep}\\
Routing with two margins & Lemma~\ref{cost:route} & \pageref{sec:routing}\\
Simultaneous spoiling & Theorem~\ref{sim} & \pageref{proof:sim}\\
Conversion from $B$ to $S$ & Theorem~\ref{cost:bs} & \pageref{cost:routing}\\
Finite test for unboundedness & Lemma~\ref{finite} & \pageref{sec:finite}\\
Common witnesses & Theorem~\ref{miss} & \pageref{proof:miss}\\
Time bounds & Theorem~\ref{cx:time} & \pageref{sec:complexity}\\
Memory lower bound & Theorem~\ref{negative} & \pageref{sec:payment}\\
Cost-MSO hardness and upper bounds & Theorem~\ref{cost:hard} & \pageref{cost:machine}\\
Four-block classification & Theorem~\ref{cost:boundary} & \pageref{cost:prefix}\\
Infimum projection & Theorem~\ref{cost:project} & \pageref{cost:projection}\\
Strict inclusion & Corollary~\ref{cost:strict} & \pageref{cost:strict}\\
Word conversion & Lemma~\ref{word} & \pageref{app:word}\\
All sublanguages of a domain & Theorem~\ref{dom:table} & \pageref{app:domains}\\
Degree of the factor bound & Theorem~\ref{sim:sharp} & \pageref{sec:spoiling}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage


\section{Replacing an unknown separator by a bound}\label{sec:game}

A tree $t$ is a map $\Tree\to\Sigma$. At address $u$, a run in state
$q$ chooses a transition $(q,t(u),q_0,q_1)$, putting $q_i$ at $ui$.
The state at $\eps$ must be initial. Every state has a priority.
Transitions may be missing, and a run must exist on the entire tree.
Acceptance requires parity on all branches of this one run.
We use the usual effective Boolean operations, emptiness test and
regular basis theorem for regular tree languages \cite{Thomas}.

\subsection{The game}

Fix an input tree. A position consists of an address and a state from
a finite set. The current state and letter determine a finite menu of
moves. Each move has a source priority and a finite list of replies,
each specifying a child direction and a new state. In one round
\begin{enumerate}
\item Eve chooses a move and, independently, any target priority in $J$.
\item Adam sees both choices and selects one of the listed replies.
\end{enumerate}
A completed round advances to the indicated child and writes the pair
of source and target priorities. All choices, including the identity
of replies with the same destination, are visible. Strategies may
depend on the whole past and on the fixed input tree. If Eve has no
move she loses. If her move has no reply she succeeds subject to
the bound below. Neither stop writes a pair.

A factor is a nonempty finite interval of completed steps. Its maxima
are taken separately in the two coordinates. For example, the word
\[
             \underbrace{(3,1)(0,2)}_{\text{one factor}}\,
             \underbrace{(1,2)(3,1)}_{\text{one factor}}
\]
has two consecutive factors with maxima $(3,2)$, even though no
step writes $(3,2)$. Following Idir and Lehtinen \cite[between
Lemmas~9 and~10]{IL}, impose the following \emph{factor bound} $h$.
For each odd $p$ and even $e$, at most $h$ consecutive factors may
all have maxima $(p,e)$. The sequence may start anywhere and must have
no gaps. Eve needs this bound on every finite prefix, even before
a successful stop. On infinite plays she also needs target parity.

Write $G_J(x)$ for the least $h\in\N=\{0,1,\ldots\}$ for which Eve
has a winning strategy from position $x$, or $\infty$ if none exists.
Each start has a fresh budget. We call this a \emph{factor game}.

\heading{Testing a fixed bound.}
For each relevant pair $(p,e)$ keep two bits and a counter, initially
zero. A larger source or larger target clears all three. Otherwise
record sightings of $p$ and $e$. Whenever both have been seen, increment
the counter and clear the bits. Between resets this greedy rule
completes its $i$th factor no later than the $i$th end in any proposed
sequence, by induction on $i$. Conversely its cuts witness the count.
Thus the largest counter value is exactly the least factor bound, with
zero for an empty set of counters.

\subsection{How to choose the source}

\begin{prop}\label{guide}
From a regular $Y$ one can construct a parity source automaton
$A$ with one initial state such that the following holds for
every $J$ and every set $X$ of trees, even a nonregular set.
In the factor game let Eve choose an actual whole transition of
$A$ and a label, Adam the direction, and use the priority of the
current state of $A$ as source priority. A separator of index $J$
exists exactly when the root values are uniformly bounded on $X$.
If $A$ has $q$ states and a separator has $n$ states, $qn$ is a
sufficient bound. Conversely any sufficient bound effectively
gives a separator.
\end{prop}
\begin{proof}
Use a guidable automaton $A$ for the complement of $Y$, as given
by Colcombet and L\"oding \cite[Definition 1 and Theorem 1]{CL}.
For every automaton $B$ with language contained in that complement,
a guide maps a current $A$-state and whole $B$-transition to an
$A$-transition on the same letter. Starting from the initial
$A$-state it carries every accepting $B$-run to an accepting
$A$-run.

Recall why the construction of \cite{CL,NS} starts directly from
the automaton for $Y$. At each node guess a direction for every
transition of that automaton on the current letter. A complete deterministic
parity word automaton checks on each branch that there is no accepting
trace starting in an initial state and following these directions.
It reads the letter, the row of directions and the branch direction.
Project out the rows. Correctness follows from positional determinacy
of the parity acceptance game on the given tree. For guidability use
the game building two runs, of $B$ and of the automaton for $Y$, on
a common input. The builder chooses the initial states, then at
each step a letter and both transitions, losing if stuck. The
opponent chooses a direction. The opponent wins since the languages
are disjoint. The disjunction of the two parity failures is a Rabin
condition, so the opponent has a positional strategy as in \cite{CL}.
Holding the $B$-transition fixed gives the required row, with unused
entries arbitrary. On an accepting
$B$-run every compatible trace for $Y$ must fail. This explains why
the guide sees the whole transition before the direction is chosen.

If $B$ is a separator of index $J$, use such a pair of runs and
the $B$-priorities as labels. Consider consecutive factors with one common pair of maxima,
odd in the source and even in the target. More such factors than
the product of state counts would repeat a state pair at two
factor starts. Iterate the intervening context including its side
subtrees. The pumped $B$-run accepts, since its new infinite spine
has even recurrent maximum and every departing branch has an
accepting suffix in a copied side tree. The guide repeats the corresponding
$A$ context from the repeated state, giving an odd recurrent
maximum, a contradiction. This is the simultaneous pumping
argument of \cite[Lemma 2]{CL}.

Conversely, for a fixed strategy of Eve, each sequence of directions
determines exactly one history as long as it prescribes legal
moves. A winning strategy therefore gives a single run and a single
labeling of the whole input, and such witnesses conversely specify
a strategy. At a fixed bound guess these witnesses and test the factor
bound on each branch by a finite safety monitor using the greedy
counters above. Store the guessed
target label in the state and use it as acceptance priority. Use initial states with the
source initial state, zero counters, clear bits and any target label.
A transition updates the monitor, sends a copy of the updated values
to each child, and guesses the two next target labels independently.
Omit transitions exceeding the bound. If a branch of an accepting
run had odd recurrent source maximum, its recurrent target maximum
would still be even. Past all larger priorities, cutting each time
both maxima have appeared gives arbitrarily many such factors.
Thus this target automaton avoids $Y$ and contains all the inputs
of value at most the bound.
\end{proof}

\heading{Separation as a sentence of Cost-MSO.}
Return to regular $X$. Write $R(t,L)$ if $L$ labels $t$ with a
run of $A$ from its initial state, including whole transitions,
and with priorities in $J$ satisfying target parity on every branch.
We do not ask for source parity. Write $B(L,U)$ if $U$ is the
nonempty set of starts of consecutive factors on one path with
the same maxima $(p,e)$, for some odd $p$ and even $e$.

Both predicates are ordinary MSO. For the second, guess a node
$y$ strictly below every element of $U$. Its ancestors form a
finite chain. From each start use the interval up to but excluding
the next start, or $y$ for the last interval. Choose the pair
$(p,e)$ once and check both upper bounds and both attainments on
every interval. This gives exactly $|U|$ factors. Conversely any
finite sequence as required supplies the starts and the endpoint
after its last step. Consequently
\[
  \forall t\ \exists L\ \forall U\
   \bigl[t\notin X\ \lor\
       (R(t,L)\land(\neg B(L,U)\lor |U|\le b))\bigr]
\]
holds at $b$ exactly when the root values are at most $b$ throughout
$X$. The uniqueness of the history for a given sequence of directions
is what lets us quantify a single labeling $L$ here.

Thus the positive part of Theorem~\ref{cost:boundary} will also
decide separation. On a positive instance one can then search
for a sufficient bound by ordinary MSO tests and construct the
separator of Proposition~\ref{guide}. We develop the direct
algorithm to recover more information, in particular the common
witnesses of Theorem~\ref{miss}.

\section{Deciding uniform boundedness}\label{sec:algorithm}

We give the algorithm now, isolating its three ingredients as
Theorem~\ref{sim} and Lemmas~\ref{word} and~\ref{finite}. Their
proofs occupy the next sections and Appendix~\ref{app:word}.
The first ingredient exchanges a strategy quantifier for a labeling
of the input tree. The second makes this labeling testable on all
branches at once. The last replaces the unbounded search for a
threshold by a finite game.

\subsection{One strategy for all starts}

An Adam strategy with $m$ memory states can be written as one
\emph{table} at each address. Given a game state, a memory state,
a move and a target label, the table chooses a listed reply and
updates the memory whenever replies exist. The table can depend
arbitrarily on the address and the whole input. Only the $m$ possible
values carried to the next address count towards the memory bound.
There is one common initial memory state. We say the strategy
\emph{spoils} $h$ at a position if every play from it following the
strategy loses for Eve at bound $h$.

\begin{thm}[Simultaneous spoiling]\label{sim}
For a factor game one can compute a number $m$ and a polynomially
bounded nondecreasing function $f$ such that, on each input tree
and for each $h$, one Adam strategy with $m$ memory states spoils
$h$ simultaneously from every $x$ with $G_J(x)>f(h)$.
\end{thm}

In particular $m$ is independent of $h$. The strategies themselves
may vary with $h$. We will never need to compute a table on a given
infinite tree. We enumerate the finite alphabet of possible local
tables instead.

Section~\ref{cost:routing} proves this using a more general
class of counter games. For separation only the root matters.
Allowing several starts lets us ask whether even one of them
admits a win, using a single assignment of tables.
Mark any set $R$ of positions by a subset of states at each node.
Write $g=\inf_{x\in R}G_J(x)$, taking $\inf\varnothing=\infty$.
For a fixed legal assignment $T$ of tables, call a play \emph{cheap
at $h$} if it starts at some mark with fresh memory, follows $T$,
and wins for Eve at $h$. Let $P_h$ say that \emph{every} legal
assignment admits such a play. Then
\begin{equation}\label{eq:sandwich}
                    g\le h\quad\Longrightarrow\quad P_h
                         \quad\Longrightarrow\quad g\le f(h).
\end{equation}
For the first implication play a winning strategy at a suitable
mark against each table. For the second, if every marked position
has value above $f(h)$, Theorem~\ref{sim} supplies a single assignment
with no cheap play at any mark. Thus we should look for a witness
to the \emph{failure} of $P_h$,
\[
 \exists\,T\text{ legal}\quad
 \forall\,\text{branches}\quad
 \text{no play on this branch is cheap at }h\text{ against }T.
\]
Every finite play can be read on a branch extending its path. We
will first test the opposite condition on a single branch.

\subsection{A word test that works on a tree}

A branch of a decorated tree gives an infinite word. At each address
read the input letter, the marks and the table there, together with the
direction taken by the branch. A nondeterministic word machine can
search for a mark and then follow one play. It chooses the starting
state among the marks at a node and plays the first round on that
very letter. It guesses Eve's choices and uses the table with the
current memory, requiring each actual reply to agree with the branch
direction. A successful stop enters a permanent accepting state.
A failed stop rejects. No pair is counted on a stop. Search forever
rejects, and an infinite play is tested by the actual target
priorities. The greedy counters enforce precisely the factor bound.
Consequently a cheap play exists exactly when \emph{some} branch
admits a cheap accepting run of this machine.

We recall the two types of machines we use. A nondeterministic
$B$ word machine is a finite parity automaton with priorities on
transitions and counters starting at zero. Each step independently
holds, increments or resets each counter. The bound applies
after every step. A word belongs to $L_b$ if it has an accepting run in
which the counters never exceed $b$. There may be several initial
states. The machine above has this form.

In an $S$ word machine a counter can hold, increment, reset, or
\emph{check its old value and reset}. A run is \emph{above $k$} if
it satisfies parity and every checked value is strictly greater than
$k$. A run with no checks meets the numerical requirement for every
$k$. Write $H_k$ for the words with such a run. In either kind of
machine numerical values never affect which transitions are available.

\begin{lem}[Word conversion]\label{word}
Given a $B$ word machine with $s$ states and $c$ counters, one can
construct an $S$ word machine with one initial state and compute a
polynomial $D_{\rm w}$ such that, writing $\kappa(b)=2s(b+1)^c$,
\begin{enumerate}
\item $L_b\cap H_{\kappa(b)}=\varnothing$ for all $b$,
\item for every $k$ there is one rule choosing transitions from
the prefix read so far, including the current letter, that produces
a run above $k$ on every word outside $L_{D_{\rm w}(k)}$.
\end{enumerate}
\end{lem}

This is the direction of Colcombet's history determinism theorem
\cite[Theorem~7.35]{HDR} that we need. Appendix~\ref{app:word}
proves the lemma with explicit bounds. Here $\kappa(b)$ and $D_{\rm w}(k)$
refer only to the word conversion.

An $S$ tree machine chooses a whole transition, specifying both
successors and a priority and counter actions on each edge. Each
child inherits the counter values obtained along its own edge.
A run above $k$ must meet the word requirement on every branch.

We state the lifting step in a form that will also apply to
other games. Suppose each input letter permits a finite set of
local tables, given effectively. The branch alphabet records
the input letter, the chosen table and the direction. Given a
$B$ word machine on this alphabet, let $P_h$ say that for every
legal assignment of tables, some branch word lies in $L_h$.

\begin{prop}[From reply tables to an $S$ tree machine]\label{lift}
Suppose a cost $g$ on the input trees and a function $f$ satisfy
\eqref{eq:sandwich} for these predicates $P_h$. One can construct
an $S$ tree machine such that
\begin{align*}
 \text{a run above }\kappa(h)\text{ exists}
     &\quad\Longrightarrow\quad g>h,\\
 g>f(D_{\rm w}(k))&\quad\Longrightarrow\quad
      \text{a run above }k\text{ exists}.
\end{align*}
Here the bounds are those of Lemma~\ref{word} for the given word
machine.
\end{prop}

\begin{proof}
At a node guess one legal table for that address. Choose a transition
of the $S$ word machine from the current state for each of the two
possible branch letters, using that same table. Send the resulting
states and actions down the respective edges. These two choices
together form one tree transition.

If a run above $\kappa(h)$ exists, the resulting table assignment has no
branch word in $L_h$, by part~1 of Lemma~\ref{word}. Apply
\eqref{eq:sandwich}. Conversely, if $g>f(D_{\rm w}(k))$, some assignment
has no branch word in $L_{D_{\rm w}(k)}$. Use the rule in part~2 on both edges at each node.
The incoming state is well-defined because branches reaching a node
share the same earlier word. This is the reason we need one causal
rule for all the words. Independently chosen accepting runs on the
branches could prescribe incompatible choices on their common prefix.
\end{proof}

Write $V$ for the supremum, over accepting runs, of the least
value checked anywhere in the run. The empty supremum is zero
and the empty minimum is infinity. Thus $V>k$ means that a run
above $k$ exists. Taking contrapositives gives
\[
      g\le h\ \Longrightarrow\ V\le\kappa(h),\qquad
      V\le k\ \Longrightarrow\ g\le f(D_{\rm w}(k)).
\]
In particular $V$ and $g$ are bounded on the same sets of inputs.
The second implication will give us a separator. We will use the
first to find one tree missed by all small candidates.

\subsection{The algorithm}

\begin{lem}[Unboundedness under a regular constraint]\label{finite}
Given an $S$ tree machine with $b$ counters and a regular language $X$,
one can decide whether for every $k$ some tree in $X$ has a run above
$k$. If this fails one can compute a $k$ for which no such tree exists.
Otherwise one can compute $C$ and, for each $a\ge1$, produce a tree
in $X$ with a run above $a-1$ and a generator with at most $Ca^b$
vertices, pathwidth at most $(2b+1)C-1$ and directed cycle rank at
most $(b+1)C$.
\end{lem}

\begin{proof}[Proof of Theorem~\ref{sep}]\phantomsection\label{proof:sep}
Construct $A$ by Proposition~\ref{guide} and use only its initial
position at the root as a mark. This fixed marking can be supplied
by a root bit. Compute the table alphabet of Theorem~\ref{sim} and
the machine of Proposition~\ref{lift}. Apply Lemma~\ref{finite}.

If arbitrarily high runs exist on $X$, the first implication in
Proposition~\ref{lift} rules out every uniform factor bound. Hence
there is no separator. Otherwise take the returned $k$. By the
second implication the single bound $f(D_{\rm w}(k))$ suffices throughout
$X$. Output the automaton of Proposition~\ref{guide} at this bound.
\end{proof}

The algorithm computes finite sets of possible table entries. The
ordinal ranks used below to prove their sufficiency are never
computed on input trees.


\section{Routing with two margins}\label{sec:routing}

To prove Theorem~\ref{sim} we will keep a bounded number of
histories at each address. Think of a history as carrying
two kinds of information. A tuple of digits records counter values.
Ordinal ranks certify that certain priorities cannot recur forever
without a larger priority. To answer a move, Adam uses the reply
prescribed by one of the histories he kept. At the child he may
switch to another history at the same state. The play retains all
its actual counter updates. Only the history used to choose the next
reply changes. Choosing the least tuple leaves room for later
increments, but may undo progress in the ranks.

In this section we solve the selection problem. Section~\ref{cost:routing}
will supply the tuples and ranks from strategies in counter games.
The number of possible tuples grows with the requested bound.
The number we keep will depend only on the number of states and
the priority palette.

\subsection{Candidates and numerical updates}

At each address of the binary tree we have a finite list of
\emph{candidates}. Each occurrence has a state and its own data.
Select a sublist of representatives and \emph{route} every candidate
to a representative of the same state, fixing selected occurrences.
At each child the next list consists of fresh arrivals and extensions
of the representatives just selected. Each extension specifies its
actual parent. We allow any finite lists subject to the update
conditions below, including empty lists. A routed path starts at
a representative and alternates extension with routing. It follows
a branch, using the labels of its extensions.

Each candidate carries a \emph{raw tuple} of $d$ base-$K$ digits
in decreasing order of significance. An extension updates this
tuple by an emission in $\{0,\ldots,2d\}$. Number digits from the
right, starting at one. Emission $2i-1$ clears the $i-1$ digits
to the right of digit $i$ and increments digit $i$ with carry.
Emission $2i$ clears the last $i$ digits. Zero holds. Overflow
gives an absorbing greatest element $\top$. Each update is monotone
in lexicographic order, being a truncation followed by addition
of a fixed amount. Only nonoverflowing updates may be included
as extensions. A path is $H$-safe if every odd emission occurs
at most $H$ times in every finite interval without a larger emission.

\heading{Room for later increments.}
For a margin $u$ a tuple is $u$-admissible if each digit is in
$[u,K-1-u]$. Let $F_u(z)$ be the lexicographically least admissible
tuple at least $z$, or $\top$ if none exists, with $F_u(\top)=\top$.
This also defines ceilings on prefixes, including the empty tuple.
Write $\pow{u}{l}$ for $l$ copies of the digit $u$.

Write (R) at margin $v$ for the comparison required of each routing,
\[
                     F_v(z_{\rm receiver})\le F_v(z_{\rm candidate}).
\]
Since admissible sets are nested, $F_v F_u=F_v$ for $u\le v$.
Thus (R) at $u$ implies (R) at $v$, and finiteness of $F_v$ implies
finiteness of $F_u$. The smaller \emph{inner} margin gives the stronger
comparison. A strict drop even at the \emph{outer} margin will be
particularly useful.

\subsection{How to detect progress after a carry}

Fix $H\ge1$, $v\ge H$, $K\ge 2v+H+2$ and $u=v-H$.
Consider an infinite $H$-safe routed path with finite $F_v$ at
all representatives. Suppose that from some point on every
routing satisfies (R) at $u$. The greatest recurrent emission $e$
is even, possibly zero. Indeed, after the last larger emission,
infinitely many copies of an odd $e$ would contradict $H$-safety.
Work on this tail and put $\ell=e/2$.

Immediately before each step emitting $e$, write the raw tuple of
the representative as $a\join b$ with $|b|=\ell$, and sample
$P=F_v(a)$. It is finite. The candidate on this step has tuple
$a\join\pow{0}{\ell}$, with ceiling $P\join\pow{v}{\ell}$. Consider
the interval from this step inclusive to the next $e$ exclusive.

\heading{Example.}
Take digits for $3,1$ and sample at $2$, with $H=1$, $K=11$,
$u=2$, $v=3$. After routing from $(5,0)$ to $(4,10)$, a $1$ returns
the tuple to $(5,0)$. Both outer ceilings are $(5,3)$.
A decrease to $(4,7)$ is strict even at the outer margin. A
subsequent $1$ can raise the comparison tuple to $(4,8)$, whose
outer ceiling is again $(5,3)$. The inner comparison keeps the
prefix sampled at the next $2$ at most $4$. The outer comparison
alone would allow routing $(4,8)$ to $(5,3)$.

\begin{lem}\label{sample}
The next sample is at most $P$. It is strictly less if any routing
in the interval strictly decreases the $v$-ceiling.
\end{lem}
\begin{proof}
After the opening emission compare the raw candidate and its
receiver with
\[
             P\join (u+d_1,\ldots,u+d_\ell),
\]
where $d_1,\ldots,d_\ell$ count emissions $2\ell-1,\ldots,1$,
respectively, since the opening clear or the latest larger emission.
Initially they vanish. Each is at most $H$. This bound is
$u$-admissible. Updating it never carries, and a clear leaves
zero where the new bound allows $u$. Monotonicity of the raw
update and (R) at $u$ therefore preserve the bound throughout.
In particular the next raw prefix is at most $P$, hence so is
its $v$-ceiling.

As $u+d_i\le v$, each candidate has $v$-ceiling at most
$P\join\pow{v}{\ell}$. At a strict drop the receiver thus has
$v$-ceiling $Q\join b'$ with $Q<P$, since the displayed suffix
is already the smallest admissible one. From there compare with
\[
             Q\join (b'_1+d'_1,\ldots,b'_\ell+d'_\ell)
\]
using counts started afresh just after that routing. These digits
are between $v$ and $K-1-v+H=K-1-u$. The same induction applies
at $u$, so the next raw prefix is at most $Q$. Since $Q$ is
$v$-admissible, the next sample is at most $Q$. This argument
also covers an empty suffix. With empty prefix a strict drop
is impossible.
\end{proof}

\begin{cor}\label{cost:drops}
On an infinite $H$-safe path with finite $F_v$ at the representatives,
if all sufficiently late routings satisfy (R) at $v-H$, only finitely
many routings strictly decrease the $v$-ceiling.
\end{cor}
\begin{proof}
The samples lie in a finite ordered set. Apply Lemma~\ref{sample}
on their successive intervals.
\end{proof}


\subsection{Routing with several ranks}

We now add the parity data. Each extension carries a priority $p$
from a finite palette, independently of its numerical emission.
For each even priority $c$ every occurrence has a rank in a
well-order. A large priority can undo progress at smaller
priorities. On extensions these ranks obey
\[
 \begin{array}{c|ccc}
     & p<c & p=c & p>c \\
 \hline
 \text{rank at }c & \text{does not increase} & \text{decreases strictly}
                   & \text{unrestricted}.
 \end{array}
\]
Ranks need not determine the tuple. There is no rank requirement
on fresh arrivals.

Width counts distinct states in a list. A single state can occur
arbitrarily often, and its representatives may come from several
recursive calls. For width $j$ and $t$ even priorities define the
number of slots per state by
\[
  M(0,t)=0,\qquad M(j,0)=1\ (j>0),\qquad
  M(j,t)=M(j,t-1)+2M(j-1,t)\quad(j,t>0).
\]
For $t\ge1$ this gives
\[
 M(j,t)=\sum_{i=0}^{j-1}2^i\binom{t+i-1}{i}.
\]
Indeed for $t=1$ the recurrence gives $2^j-1$, and for $t>1$
the sum satisfies the recurrence by Pascal's identity.

\begin{lem}\label{cost:route}
Suppose at most $n\ge1$ states occur in any one list. Let $t$ count
the even priorities, $H\ge1$, $D=2(n+t-1)H$ and $K\ge 2D+H+2$.
Allow arbitrary finite fresh arrivals at every address and any
subsets of the extensions. There is a routing using at most
$M(n,t)$ representatives per state with the following properties.
\begin{enumerate}
\item Every routing satisfies (R) at $D$.
\item Consider an infinite $H$-safe routed path on which all
representatives have finite $F_D$. For each even $c$ such that
priorities above $c$ occur only finitely often, eventually every
priority is below $c$ and the rank at $c$ stays unchanged through
both extension and routing.
\end{enumerate}
In particular the greatest recurrent priority on such a path is odd.
\end{lem}

\begin{proof}
A procedure works down the tree using just the current list and
the past on the branch. Its work can be continued separately at
each child. Its guarantees apply to paths starting at any
selected representative. We prove both assertions at the margin
of the procedure. They then hold at every larger margin up to $D$,
by nesting of the admissible sets.

Induct on the size of the palette. For the empty palette there
are no extensions. Choose one minimum raw tuple per state and
route all occurrences of that state to it. If the greatest priority
is odd, treat every extension of this priority as a fresh arrival
for the procedure on the smaller palette. Use its routing also
for these arrivals. For every $c$ in the second assertion there
is a tail without such steps, so the assertion follows by induction.
The number of even priorities did not change.

Suppose now that the greatest priority $s$ is even. For this
palette induct also on the width $j$, the number of states allowed
in each list after filtering the incoming candidates. Width zero
takes only empty lists. For positive $j$ first construct
a closed procedure $\bx_j$, taking fresh arrivals only in its initial
list, and then an open procedure $\ax_j$ allowing them everywhere.
Their parameters are
\begin{center}
\begin{tabular}{lcc}
\toprule
Procedure & Margin & Slots per state\\
\midrule
Closed $\bx_j$ & $(2j+2t-3)H$ & $M(j,t-1)+M(j-1,t)$\\
Open $\ax_j$ & $2(j+t-1)H$ & $M(j,t)$\\
\bottomrule
\end{tabular}
\end{center}
Write $v$ for the margin and $u=v-H$. In a closed list the
greatest rank at $s$ cannot increase. Once it stabilizes, extensions
retaining that rank use a smaller palette. If every state allowed
a lower rank at minimum $F_v$, we could reduce the greatest rank.
So we can reserve at least one state for the greatest rank and
handle lower ranks at smaller width. Routing back to the greatest
rank will strictly decrease $F_v$.

Fresh arrivals can raise the greatest rank. The open procedure
therefore keeps a closed copy. Each restart on a path already
in that copy strictly decreases $F_v$. In both arguments a strict
drop at $v$ implies a strict drop at $u$, since $F_v F_u=F_v$.

\heading{The closed procedure.}
Initially choose a minimum raw tuple per state. Subsequently let
$L$ be the greatest rank at $s$ among the parent representatives.
Without parents the list is empty. Every incoming candidate has
rank at most $L$. Call those of rank $L$ \emph{old}. An old
candidate must have a parent of rank $L$ and a priority below $s$.

Reserve a state if it contains an old candidate whose $F_v$ is
strictly smaller than that of every candidate of lower rank there.
This includes states with only old candidates. If no state is
reserved, in each state choose a candidate of lower rank minimizing
$F_v$ over the whole state and route all to it. This is possible
by the definition, and the greatest selected rank drops whenever
the new list is nonempty.

If some state is reserved, use two open procedures.
\begin{itemize}
\item Pass \emph{all} old candidates to the procedure for the
palette below $s$, at width $j$. Keep these candidates in its
input even in unreserved states.
\item Pass all lower-rank candidates of unreserved states to the
procedure for the full palette at width $j-1$. Call this the
outside procedure.
\end{itemize}
In a reserved state route each lower-rank candidate via an old
candidate minimizing $F_v$ there, then use that candidate's routing.
Call this a \emph{diversion}. It gives a strict drop at $v$.
Both recursive margins are at most $u$, since either $t$ or $j$
decreases by one. A strict drop at $v$ also holds at $u$, so
even the diversions satisfy (R) at $u$. Keeping
old candidates in unreserved states avoids a possible difficulty
here. Routing them to a lower rank at a tie for the minimum
$F_v$ would give no guarantee at $u$.

Continue the two procedures while $L$ persists. At the start of
each pair of procedures treat the supplied lists as fresh.
During continuation keep the actual parent of each extension
internal to its procedure. A drop from rank $L$ to the outside
procedure counts as a fresh arrival there. No outside parent can
extend to rank $L$ while it persists. Each selected occurrence is
fixed by its own routing, and the two procedures use disjoint slots
even in a state represented in both. This proves the slot bound
and (R) at $v$.

On the branch of an infinite routed path, the greatest selected
rank at $s$ never increases, since every selected occurrence has a
genuine parent. Eventually it stabilizes at some $L$. From then on
there is always a reserved state and both procedures run without
interruption. All routings on this tail satisfy (R) at $u$. Under
the hypotheses of the second assertion, Corollary~\ref{cost:drops}
permits only finitely many diversions. Past the last, a path
entering the outside procedure stays there, so induction on
width applies. A path remaining old uses priorities below $s$
and preserves rank $L$ through both extension and routing.
Induction on the palette gives the assertion for the smaller
even priorities. In each application of induction we use that
finite ceilings at $v$ are finite at the recursive margin.

\heading{The open procedure.}
Keep a main closed copy $\bx_j$ at $u$ and a side open copy
$\ax_{j-1}$ at margin $2(j+t-2)H$ (empty at $j=1$). Say that a state qualifies if
a main extension attains the minimum $F_v$ over the whole state.
If no state qualifies, restart the main copy on the entire list
and discard the side copy. This includes initialization. Otherwise
pass all main extensions to the main copy. In qualifying states
route each remaining candidate via a minimizing main extension
and its main routing. In the other states pass the remaining
candidates to the side copy, preserving side parentage. At most
$j-1$ states are passed to it.

All routings satisfy (R) at $v$. The number of slots per state is
at most
\[
   M(j,t-1)+2M(j-1,t)= M(j,t).
\]
A path never entering the main copy
stays in one uninterrupted side copy, so induction applies.
Once a path reaches a main representative it stays in the main
copy, including across restarts. This is why a tie at $v$ suffices
to qualify here. The routing into the main copy need only satisfy
(R) at $v$, since the path enters it at most once. On this tail each routing
satisfies (R) at $u$, since restarts select minimum raw tuples.
At every restart the outer ceiling drops strictly on the path,
as the incoming main extension failed to qualify. Thus
Corollary~\ref{cost:drops} permits only finitely many restarts
on a path as in the second assertion. The final closed copy
gives the result.
\end{proof}

\section{From bounded counters to lower bounds on checks}\label{cost:routing}

We now prove simultaneous spoiling for games with any finite
number of independent counters. This will give Theorem~\ref{sim}
for the greedy counters of the factor game. The same proof will let us proceed
from an existential to a universal block in Section~\ref{cost:prefix}
by converting one type of counter machine into another.

A nondeterministic $B$ tree machine chooses one whole transition at
each node of its run, as for the $S$ tree machines of
Section~\ref{sec:algorithm}. Each edge carries a parity priority
and, independently for each counter, a hold, a unit increment or
a reset. Counters start at zero and the bound applies after every
step. The value is the least common bound on all counter
values throughout some accepting run, or infinity if none exists.
Acceptance requires max-even parity on every branch.

\begin{thm}\label{cost:bs}
Given a nondeterministic $B$ tree machine with any finite number of
counters, one can construct a nondeterministic $S$ tree machine
whose cost is bounded on exactly the same sets of input trees.
In fact, for the respective costs $g,V$ one can compute
nondecreasing polynomial bounds $p,q$ such that on every input
\[
       g\le h\ \Longrightarrow\ V\le p(h),
       \qquad
       V\le k\ \Longrightarrow\ g\le q(k).
\]
\end{thm}

We prove the theorem also for the following game version of $g$.
At an address and state, Eve chooses a whole move and Adam chooses
one listed reply. Each reply advances to a child with a new state
and carries the priority and actions of a $B$ edge. Several replies
can use the same direction. The finite menu depends only on the
state and input letter. Both players know the input and the entire
history, including reply identities. Eve needs the bound on all
prefixes and parity on infinite plays. A player unable to move
loses, subject to the bound already incurred. There is no counter
action on stopping.

Allow a set of marked starting states at each node, supplied as
part of the input. Take $g$ to be the infimum of Eve's least winning
bounds over these positions, starting with zero counters and taking
the empty infimum to be infinity. For the machine mark just its
initial states at the root and give each move one reply per direction.
Then fixing a winning strategy determines one history per address,
hence one accepting run, and conversely.

\subsection{One numerical action per edge}

Suppose there are $d\ge1$ counters, adding an idle one if necessary.
Use the $d$ digits of Section~\ref{sec:routing} in two ways.
Without carry, allow each digit to hold an arbitrary natural
number. The peak from zero is at most $H$ exactly when the emission
sequence is $H$-safe, since larger emissions clear the digit
before its next increment. With carry we use the raw tuple in
base $K$. We will bound the original counters using just this one
tuple, even when several counters change in the same step.

Keep the identities of the original counters in order of last
reset, oldest first, with a fixed initial order. This permutation
is part of the state. Associate the positions in the list, from
left to right, with the digits in decreasing significance.
On each edge find the first position where an action other than
hold occurs. For an increment perform the corresponding digit
increment, clearing every less significant digit, and for a reset clear the suffix starting there. If
there is no such position, hold. Then move \emph{all} identities
reset on the edge to the back, preserving the relative order
within each of the two groups.

\begin{lem}\label{cost:digits}
On each play the digit peak without carry is at most the original
peak. Conversely, run the same emissions from zero on the raw
tuple of Section~\ref{sec:routing}, with base $K$ and carry.
If it never overflows, the original peak is at most
\[
                        K+K^2+\cdots+K^d-1.
\]
\end{lem}
\begin{proof}
Without carry, after each edge every digit is at most the value of its current
occupant. Indeed every position whose occupant could have changed
was cleared. The digits that remain uncleared held or performed the
indicated increment with the same occupants.

Fix an original counter and a finite interval without its reset.
Set aside the edges resetting any identity ahead of it. There are
at most $d-1$ such edges, since each moves at least one preceding
identity permanently behind it for this interval. Between them the
prefix through our counter is fixed, say of length $l$. Every
increment of our counter causes an increment somewhere in this
prefix. No reset in it is possible. In the raw calculation with carry, the
base-$K$ value of this prefix increases strictly on each such step
and never decreases. An increment farther to the right can at worst
carry into this prefix, which only helps. Thus there are at most
$K^l-1$ increments of our counter in the stretch.

The lengths $l$ of these prefixes strictly decrease from stretch
to stretch. Counting one possible extra increment on each separating
edge, we get at most $\sum_{l=1}^d K^l-1$ increments in the whole
interval. Apply this since the last reset or the start, including
at the end of a finite play.
\end{proof}

\subsection{Ranks from spoiling strategies}

Let $n\ge1$ bound the number of
states, including the permutation, and let $t$ count the even
priorities. For a requested bound $h$ put
\[
  H=\max(1,h),\quad D=2(n+t-1)H,\quad K=2D+H+2,\quad
  f(h)=\sum_{l=1}^d K^l-1.
\]

\begin{lem}\label{cost:spoil}
One Adam strategy with at most $d!\bigl(1+M(n,t)\bigr)$ memory
states spoils $h$ simultaneously from every position at which Eve
cannot win the original game with bound $f(h)$ from zero.
\end{lem}

\begin{proof}
Replace the original counters by the raw tuple with carry,
keeping the permutation in the state. Eve now needs to avoid
overflow and satisfy parity, with the same stopping rules.
By Lemma~\ref{cost:digits} a win here would give a win at $f(h)$
in the original game. All moves and replies are unchanged.

The two uses of the digits now separate. We use carry to obtain
a forest of spoiling strategies at a finite base. Later, on a play
of the routed strategy whose original peak stays at most $h$, the
digits without carry will certify $H$-safety. This is the hypothesis
needed to control the routings along that play.

By determinacy of parity games, from each required position with
raw tuple zero, Adam has a winning strategy for this modified game.
Overflow and the two stops can be represented by absorbing sinks
of the appropriate parities. Fix one such strategy per start and
form the forest of its finite histories before overflow, keeping
the starts separate. At each history every Eve move has a reply,
since a replyless move would win for her. Extend by all moves
with the prescribed replies, omitting just the extensions that
overflow. Every infinite path in the forest has odd greatest
recurrent priority.

For each even $c$ consider the relation from a history to its proper
descendants reached using priorities at most $c$ with at least one
$c$. No infinite chain exists, since concatenating the intervening
segments would give an infinite path with greatest recurrent priority
$c$. By well-founded recursion give each history $x$ the rank
\[
   \rho_c(x)=\sup\{\rho_c(y)+1:y\text{ is such a descendant of }x\},
\]
with empty supremum zero. On an extension
of priority $c$ the rank thus drops strictly. On one of smaller
priority the set of such descendants can only shrink, so the rank
does not increase. These are precisely the rank conditions of
Lemma~\ref{cost:route}.

Apply that lemma, adding each required start at its address as a
fresh occurrence. Extend only the selected representatives, using
the indicated extensions of the forest. A slot for a state at an
address now identifies an actual history. For each offered move
write the reply prescribed at that history and the receiving slot
after routing its extension at the child. After overflow choose
the next slot arbitrarily. A common extra initial memory state
first looks up the receiver of the fresh start and uses its reply
and update. Fill unused entries with arbitrary legal replies
and updates wherever replies exist. In the original game keep
the permutation in memory, initialized in the fixed order and
updated on the actual reply. This gives the stated factor $d!$.

Suppose a play from a required start following these tables wins
for Eve at $h$. By Lemma~\ref{cost:digits} the emissions are
$H$-safe. Let $w$ be the digits computed without carry along
this actual play, and $z$ the representative's raw tuple. We claim
that $z\le D\mathbf 1+w$ in lexicographic order, adding $D$ to
each digit. The right side is $D$-admissible by $H$-safety and
$K\ge 2D+H+2$. The claim holds initially by routing zero.

Write $w'$ for the next digits and $a$ for the raw update of $z$.
Updating $D\mathbf 1+w$ never carries, and a clear leaves zero
where $D\mathbf 1+w'$ allows $D$. Monotonicity therefore gives
$a\le D\mathbf 1+w'$. In particular the step cannot overflow, so
the extension exists. Its receiver has tuple $z'$ satisfying
\[
           z'\le F_D(z')\le F_D(a)\le D\mathbf 1+w'
\]
by (R) and admissibility. Routing preserves the state, so the
permutation stays correct throughout the play.

There is no successful stop at a reached representative. Thus the
play is infinite and follows an $H$-safe routed path with finite
$F_D$ throughout. Lemma~\ref{cost:route} gives odd greatest recurrent
priority, contradicting the assumed win.
\end{proof}

\subsection{The two applications of simultaneous spoiling}

\begin{proof}[Proof of Theorem~\ref{sim}]\phantomsection\label{proof:sim}
Use the greedy monitor of Section~\ref{sec:game}. Let $q\ge1$ bound
the number of game states, $t$ the even target priorities and $r$ the
pairs of an odd source and an even target priority. A move now
includes the choice of target priority. Give each reply this
priority and the actions of the greedy counters. Include the two
bits per pair in the game state. Both types of stop are unchanged.
From clear bits and zero counters the winning bounds coincide
exactly with the original factor bounds.

Use $d=\max(1,r)$ counters, including an idle one if necessary.
In Lemma~\ref{cost:spoil} take $n=q4^r d!$ including the bits and
permutation. Store the bits in Adam's memory when returning to the
factor game, updating them on each completed step. Initialize them
to zero at a fresh start. The lemma gives the required strategy with
\[
  m=4^r d!\bigl(1+M(n,t)\bigr),\qquad f(h)=\sum_{l=1}^d K^l-1,
\]
where $K$ is as in that lemma. This also works if replies depend
on the target priority.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cost:bs}]
Use the memory bound of Lemma~\ref{cost:spoil}, independent
of $h$, and its correction $f$.
Enumerate the finite alphabet of legal local response tables
with this many memory states. Each table specifies a reply and
an update for each state, memory state and whole move admitting
a reply. As in Section~\ref{sec:algorithm}, use a $B$ word machine
on branches with these tables. It searches for a marked start
and begins there on that very letter with fresh memory. It guesses
Eve's moves, uses the replies and updates in the table, and checks
agreement with the branch directions. It reads the original
priorities and uses the original counters. An infinite search
and a missing move reject. A replyless offer enters an accepting
sink with idle counters, so all earlier increments still count.

Let $P_h$ say that every assignment of legal tables admits some
branch with an accepting run of this word machine at peak at most
$h$. A winning Eve strategy from a suitable mark gives such a play
against each table assignment, extending a finite path arbitrarily
to a branch. If every marked value exceeds $f(h)$, our single
spoiling strategy supplies tables excluding all these plays.
Consequently
\[
           g\le h\quad\Longrightarrow\quad P_h
                \quad\Longrightarrow\quad g\le f(h).
\]
Proposition~\ref{lift} gives the $S$ machine with corrections
$\kappa(h)$ and $f(D_{\rm w}(k))$. For nondecreasing polynomial
bounds use~\eqref{w:bound} and replace $\max(1,h)$ by $h+1$ in
$f$. We compute the table alphabet without finding ranks or
strategies on the input tree.
\end{proof}

\heading{Alternating automata.}
Vanden Boom~\cite[Section~4.5]{VB} asks for both nondeterministic
forms. The game of Theorem~\ref{cost:bs} includes alternating
$B$-parity automata~\cite[Section~3.3]{VB}. Mark the initial state
at the root. In disjunctive normal form Eve chooses a disjunct
and Adam an atom in it, specifying direction, actions, priority
and next state. For empty offers and missing moves one may use
idle even and odd sinks, respectively.

By effective duality~\cite[Theorem~3.15]{VB}, alternating $B$
and $S$ thus both reduce to nondeterministic $S$, itself a special
case of alternating $S$. A single initial state offers the union
of the initial transitions on the root letter, with their edge
actions, possibly none. So all three classes coincide up to
equivalence. Section~\ref{cost:projection} rules out the conversion
to nondeterministic $B$.

\heading{Scope of the parity guarantee.}
The spoiling result concerns plays on which a proposed bound is
respected. On other infinite plays the construction need not
win parity. In particular it gives no conclusion here about the
$\neg\mathrm{B}\wedge\text{parity}$ part of Conjecture~9.3
of \cite{HDR}. There the maximizing player must still satisfy
parity on infinite plays, even after a counter has exceeded
the requested bound \cite[Sections~7.4 and~7.5]{HDR}.


\section{A finite game and small witness trees}\label{sec:finite}

We prove Lemma~\ref{finite} and then apply it to
Theorem~\ref{miss}. Our game is a version of the finite domination
games of Colcombet~\cite[Sections~7.9 and~8]{HDR} and
Vanden Boom~\cite[Section~4.4]{VB}. In our case the second automaton
just tests membership in $X$. In fact, the decision part alone
follows from the mixed domination theorem \cite[Theorem~4.32]{VB},
with the $S$ machine on the left and a $B$ machine of cost zero
on $X$ and infinity elsewhere on the right. We also need bounds
and control over the generators of witnesses.

The roles have changed. Eve now
tries to exhibit high runs in $X$, so a win for her from some
initial pair gives a \emph{negative} answer to separation. Here
Eve chooses the input letter as well as a move. In
Section~\ref{cost:prefix} we will fix the input first. For a regular
input, a guard recognizing its singleton will force exactly the
letters and successor states of its generator.
The game forgets the numerical values
of the $S$-counters. A winning strategy for Adam will give a uniform
threshold above which no tree in $X$ admits a run. From a winning
strategy for Eve we will recover a tree for each threshold, with
control over the shape of its finite presentation.

\subsection{The deactivation game}

Fix the $S$-machine on trees and a nondeterministic parity automaton
recognizing $X$, called the guard. A round starts with a state of
each machine and a set of \emph{active} counters. We solve the game
from each pair of initial states, with all $b$ counters active.

Eve chooses a letter and a whole transition of each machine on that
letter. This fixes both successor pairs and the actions of every
counter in both directions. Each counter checked in \emph{either}
direction must already be inactive. Eve loses if she has no legal
move. Adam chooses a direction and may deactivate any subset of the
active counters incremented in that direction. We follow the chosen
edge. Every reset on this edge, checked or unchecked, makes its
counter active again. These are the only changes to the active set.

Eve wins an infinite play if at least one of the following holds.
\begin{enumerate}
\item Both parity conditions hold.
\item Some counter is eventually always active, is never reset from
      then on and is incremented infinitely often.
\end{enumerate}
The second clause gives Adam a reason to deactivate counters.
Without it he could always keep every counter active and thus
prevent Eve from ever making a check.

\heading{Finite memory.}
Record on each edge the two priorities, tagged by their respective
machines. For each counter record a reset event on every reset and
an increment event only on increments of that counter while active,
using the activity bit at the start of the round. The second clause
holds exactly when some increment event occurs infinitely often
and the corresponding reset event only finitely often. Indeed,
after the last reset a deactivation would prevent all further
active increments. Thus the set of events occurring infinitely
often determines the winner, a Muller condition.

For $r$ event names we can take $r!$ memory values. Use a latest
appearance record~\cite{GH}, a permutation of the names in order
from least to most recently seen, initialized arbitrarily. Process
the events of an edge in a fixed order. When a name is read, look at
the suffix starting at its position, then move the name to the end.
If the suffix has length $i$, output $2i$ when its set of names
satisfies the Muller condition and $2i-1$ otherwise. Eventually the
recurrent names occupy the final block. From then on no longer
suffix occurs, and the entire block occurs infinitely often since
its oldest member must be read again. Hence the largest recurrent
output is even exactly when Eve wins. Taking the maximum output on
each edge preserves this test.

The resulting finite parity game can be solved positionally in
the product. Intermediate positions for the two choices and edge
priorities need no extra memory at round boundaries. Write $v$ for
the number of round positions before taking this product, including
the active set.

\heading{A bound from Adam's strategy.}
Suppose Adam wins from every initial position. We claim that
$k=v\,r!$ works in Lemma~\ref{finite}. Fix one initial position and
a winning strategy for Adam with the memory just described.
Consider any finite legal play from there consistent with the
strategy. For the proof, evaluate the actual counters from zero
along the chosen edges.

Every counter active at the end of the play has value at most
$v\,r!$. Indeed, it has been active since its last reset or, in the
absence of a reset, since the start. If there were more than $v\,r!$
increments in that interval, two of them would start with the
same position and strategy memory. The intervening rounds,
including the first increment and excluding the second, could
be repeated forever. Eve need only repeat her moves and Adam
would give the same replies each time.
In particular Eve can repeat the letters, since the guard state
also repeats. For a fixed regular input this argument uses its
generator state. It need not preserve an arbitrary fixed input. The repeated
segment keeps the counter active, never resets it and increments
it at least once, giving Eve the second winning clause.

Now suppose a tree in $X$ had an $S$-run above $k$. Fix this run
and an accepting run of the guard. Start at their initial pair and
play the transitions of the two runs against Adam's strategy.
Inductively, after any legal prefix, every check proposed by the
runs sees an old value greater than $k$. This includes a check on
the edge that Adam will leave unchosen, since the two edges have
the same counter history up to this node. By the bound just proved,
each such counter is inactive. Thus the next whole move is legal.
The resulting infinite play follows a branch on which both parity
conditions hold, a contradiction. The bound is common to all
initial pairs and also works if there are none.

\subsection{One strategy for all thresholds}

Suppose instead that Eve wins from some initial position. Fix a
winning strategy there with $r!$ memory values. We will unfold it
in both directions, choosing Adam's deactivations ourselves.
For a prescribed $a\ge 1$,
we must wait for at least $a$ increments since the last reset before
deactivating a counter. We must also ensure that on every branch
the second winning clause fails, so that the strategy guarantees
both parities.

We could simply deactivate each counter on its $a$th increment
since its last reset or the start. To control the graph of the resulting
generator, we use a more restrictive rule. We advance at most one
digit at a time and clear every less significant digit when we do
so. The order of the counters will ensure that these losses of
progress do no harm. We adapt the reset order used by Vanden Boom
in the construction of hierarchical counters
\cite[Lemmas~2.17 and~3.6]{VB}.

Store the counters in order of last reset, oldest first, starting
in an arbitrary fixed order. The round position, strategy memory
and permutation form the finite control, with at most
$C=v\,r!\,b!$ possible values. In addition keep $b$ digits in
$\{0,\ldots,a-1\}$, initially zero. The first is most significant.
Digits belong to positions in the order. Call a reset performed
by the machine a \emph{real reset} to distinguish it from clearing
a digit.

At each vertex Eve's strategy supplies the letter and both
transitions. For each direction independently, compute the
successor as follows.
\begin{enumerate}
\item In the current order find the first counter undergoing a
      real reset or an active increment on this edge. If there
      is none, leave all digits unchanged.
\item If a counter was selected, clear every less significant
      digit. For a reset clear the selected digit too.
      For an active increment advance the selected digit by one
      modulo $a$. If the advance wraps to zero, deactivate just
      this counter.
      In all other cases deactivate nothing.
\item Feed the direction and deactivation choice to the strategy
      and update the game position. Move all counters undergoing
      real resets to the end of the order, keeping the relative
      order within each of the two parts.
\end{enumerate}
Only zero digits can change owners in the last step. Indeed, the
first real reset, if any, is at the selected position or later,
and every digit from that reset onwards has just been cleared.
Clearing a digit has no effect on the machine counter itself.

\heading{Checks.}
At every node, the digit of each active counter is at most its
actual value, and each inactive counter has actual value at least
$a$. Both assertions hold initially. A digit advances only on a
genuine increment and losing progress preserves the first bound.
A wrap requires an old digit of $a-1$, so the increment brings
the actual value to at least $a$. This bound persists while the
counter is inactive. A real reset restores activity with digit and
value zero. This proves both assertions by induction, even when
several actions occur on the same edge. In particular every check
in either direction sees at least $a$.

\heading{Parity.}
Fix a branch. The counters that are reset only finitely often eventually
occupy a fixed initial segment of the order. To see this, wait past
their last resets and then for one more reset of each remaining
counter. Suppose some counter in the segment still has infinitely
many active increments. Choose the first such counter. Eventually
no earlier counter has an active increment or a reset. From then
on, every active increment of the chosen counter advances its
digit, and no other action can erase its progress. Within $a$ such
increments it wraps and becomes inactive forever, a contradiction.
Here it matters that increments of inactive counters are ignored.
Thus the second winning clause fails on this branch. Since each
branch follows Eve's strategy against legal replies, both parities
hold everywhere. We have constructed a tree in $X$ with a run
above $a-1$.

\subsection{Size, pathwidth and directed cycle rank}

Recall that a \emph{generator} is a finite directed graph with a root, a letter
at each vertex and one successor in each direction. Its unfolding
labels a node by the letter reached from the root along its address.
The reachable configurations of the construction form such a
generator $G_a$, with at most $Ca^b$ vertices. We can retain both
transitions at each vertex as well. The same controller works for
all $a$, using only the wrap signal on a digit advance.

The pathwidth $\operatorname{pw}$ is taken on the underlying
undirected graph. A path decomposition is a sequence of bags of
vertices. Each vertex must occur in a nonempty interval of bags,
and the two ends of each edge must share a bag. Pathwidth is
the minimum possible largest bag size minus one. Directed cycle
rank $\operatorname{cr}$ is zero on acyclic graphs, with loops
counting as cycles. On a strongly connected cyclic graph $G$ it is
\[
  1+\min_{x\in V(G)}\operatorname{cr}(G-x).
\]
Otherwise take the maximum over the strongly connected components,
with empty maximum zero.

We prove
\[
  \operatorname{pw}(G_a)\le (2b+1)C-1,\qquad
  \operatorname{cr}(G_a)\le (b+1)C .
\]
Allow all $Ca^b$ configurations and arbitrary changes of control.
The allowed digit updates are to do nothing, to clear a suffix,
or to increase one digit by one without wrap and clear all less
significant digits. A wrap is already covered by clearing a suffix.
We prove the bounds for any subgraph of this graph.

For pathwidth use induction on $b$, requiring the first bag to
contain every vertex with all digits zero. With no digits, one bag
suffices. Otherwise group configurations by first digit $i$ and
write $Z_i$ for the vertices in group $i$ with all remaining digits
zero. Edges staying in group $i$ are allowed updates on the remaining
digits. An edge leaving that group ends in $Z_0$ or $Z_{i+1}$.
Take the inductive decomposition in each group and add $Z_0$ and,
when $i+1<a$, $Z_{i+1}$ to all bags of group $i$. Concatenate the
decompositions in increasing order. This covers the edges between
groups. The vertices of $Z_0$ occur throughout, and for $i>0$ the
added occurrences of $Z_i$ in the preceding group meet the first
bag of group $i$ without a gap. This preserves the first bag
requirement and adds at most $2C$ to the bag size per digit.

For cycle rank we use the inequality
$\operatorname{cr}(G)\le 1+\operatorname{cr}(G-x)$ for any vertex
$x$. Indeed, if its component is cyclic, we may choose $x$
first there, and all other components remain unchanged. Consequently
a graph on at most $C$ vertices has rank at most $C$, giving
the base case. For $b>0$ delete $Z_0$, at cost at most $C$.
All remaining changes of the first digit strictly increase it,
so every remaining strongly connected component lies in one
group and the induction for $b-1$ applies. This also covers
$a=1$. The two estimates complete the proof of Lemma~\ref{finite}.

\subsection{One tree missed by all small candidates}

\begin{proof}[Proof of Theorem~\ref{miss}]\phantomsection\label{proof:miss}
Fix a negative instance of Theorem~\ref{sep}. By the reduction
in its proof, the $S$-machine on trees of Proposition~\ref{lift}
has arbitrarily high runs under the guard $X$. Apply the preceding
construction once to obtain a controller, with $b$ digits and $C$
finite controls. Write $t_a$ for the unfolding of $G_a$.

Let $q$ be the number of states of the guidable automaton for
$\overline Y$, and let $s,c$ be the numbers of states and counters
of the $B$-machine on words in Lemma~\ref{word}. Given $n\ge 1$, take
\[
               a(n)=1+\kappa(qn)=1+2s(qn+1)^c .
\]
The run on $t_{a(n)}$ is above $\kappa(qn)$. Proposition~\ref{lift}
therefore gives a root factor value strictly greater than $qn$.
Yet if any nondeterministic $J$-automaton with at most $n$ states
and language disjoint from $Y$ accepted this tree, the product
bound of Proposition~\ref{guide} would give a value at most $qn$.
The same tree therefore defeats every such automaton.

For the fixed instance the generator has at most
$C(1+2s(qn+1)^c)^b$ vertices and both graph bounds are independent
of $n$. We can write the generator in time polynomial in $n$ by
exploring reachable configurations and computing both successors
at each. The entire family lies in $X$, and no nondeterministic
$J$-automaton separates it from $Y$, since each candidate has
some finite number of states.
\end{proof}

In this application even the permutation of the counters can be
omitted. In the word construction of Appendix~\ref{app:word},
order the counters by increasing layer number, breaking ties
arbitrarily. Each step resets precisely the layers above the
stopping layer, hence a suffix of the order. Moving this suffix
to the end leaves the order unchanged. The tree construction uses
the same actions on each edge. Thus we can take $C=v\,r!$ here.


\section{Complexity}\label{sec:complexity}

\begin{thm}\label{cx:time}
For explicit input tables, separation as in Theorem~\ref{sep} can be
solved in $4$-EXPTIME and ordinary index as in Corollary~\ref{index}
in $5$-EXPTIME. Both bounds include synthesis.
\end{thm}

\begin{proof}
Write $E_0(x)=x$ and $E_{i+1}(x)=2^{E_i(x)}$. A quantity has
\emph{height at most} $i$ if it is bounded by $E_i(p(L))$ for some
polynomial $p$ in the input bit length $L$. We use $j=1$ for
separation and $j=2$ for ordinary index. The main point in achieving
height $j+3$ is that the number of priorities in the final game can
be kept one height below its size.

\heading{Normalization.}
We allow priorities and interval endpoints in binary. Compress the
distinct priorities of each input in increasing order, preserving
parity and taking the smallest possible value at each step. Shift
$J$ down by an even number to begin at zero or one, undoing the
shift on the output. If the presentation of $X$ has $u$ states,
we may keep just the first $2u+2$ colors of a longer interval.
Indeed $X$ itself then fits the shortened interval by renaming
priorities. This gives a separator whenever $X$ and $Y$ are disjoint,
and overlap makes separation impossible for either interval.
Thus $a=|J|$ is polynomially bounded. Computing all minimal indices
requires only polynomially many queries.

\heading{Guidable complementation.}
The complementation used in Proposition~\ref{guide} takes singly
exponential time. Consider the response rows in the proof
of~\cite[Theorem~1]{CL}. Each row lists one direction per transition,
so the alphabet of triples consisting of a letter, a row and a
direction is at most singly exponential in the given table size.
A nondeterministic word machine guesses a legal trace from an initial
state, requiring that the row sends each guessed transition in the
given direction. Its states and priority set have polynomial size.
To recognize accepting traces by a \Bu{} machine, guess a recurrent
even maximum and a point after which no larger priority occurs,
requiring the guessed maximum infinitely often. This still uses
only polynomially many states.

Determinize by~\cite[Theorem~3.10]{Piterman} and complement by
flipping parity. A minimum convention can be changed to maximum by
subtracting priorities from an even upper bound. The complete deterministic
observer has a singly exponential state bound and polynomially many
priorities. Its table can be listed in singly exponential time.
The states in the determinization are labeled trees of polynomial
description length, and updating the state sets, pruning and
renaming for one given letter take polynomial time in the size of
the \Bu{} transition table and the tree description. Running the
observer on both children with one common row and projecting away
that row stays within this bound.

Starting with $Y$ gives the guidable automaton $A$ for $\overline Y$.
For ordinary index first construct $Y=\overline X$ by the same
procedure. Thus the table of $A$, including its $q$ states and $c$
source colors, has height at most $j$. In fact $c$ has height at
most $j-1$, since each complementation uses only polynomially
many priorities in its own input size.

\heading{Decorated words and trees.}
Use the parameters from the proof of Theorem~\ref{sim} in
Section~\ref{cost:routing}. There are $t\le a$ even target colors
and $r_0\le ca$ relevant pairs. Thus $d=\max(1,r_0)$ has height at
most $j-1$. The quantities $4^{r_0}$, $d!$ and $n=q4^{r_0}d!$ have height
at most $j$. For $t\ge1$ the sum of binomial coefficients defining
$M(n,t)$ with weights $2^i$ is at most $2^{2n+t}$, by bounding
each coefficient by $2^{n+t}$ and summing the weights. For $t=0$
we have $M(n,0)=1$. Thus $m=4^{r_0}d!(1+M(n,t))$ has height at most
$j+1$. For a fixed letter
there are at most $q^3 a$ offers, counting all source states. A
response table on $m$ labels therefore has at most $q^3 a m$
entries with at most $2m$ choices per legal entry. Even allowing
all $2^q$ sets of marks, the decorated alphabet has height at most
$j+2$.

Let $s,b,p$ count states, counters and priorities of the $B$ word
machine used in Proposition~\ref{lift}, including zero in the
priority palette.
There are at most $ca$ counters. The two bits per pair of colors
give at most $4^{ca}$ possibilities. The remaining information
to follow one play, including the current state and memory label,
has size polynomial in $q,m,a$. Thus $s$ has height at most $j+1$,
and $p$ is bounded by $a$ plus a constant. In particular
\[
                        M=2^{s^2p\,3^b}
\]
has height at most $j+2$. This count uses the states of the word
machine independently of the size of its alphabet. Its explicit
table is obtained by enumerating the decorations and looking up
responses to the guessed offers.

By Appendix~\ref{app:word}, the $S$ word machine can be built in
time of height at most $j+3$, with at most $M^3$ counters and
maximum priority at most $2M+1$. Passing to trees involves guessing
one common decoration and pairing two word moves. The resulting
table still has height at most $j+3$.

\heading{Solving the game.}
Form the game of Section~\ref{sec:finite}. The guard, the pairs of
moves and the masks of active or deactivated counters all fit within
height $j+3$. Its $r$ event names have height at most $j+2$, since
we use only the two priority palettes and two events per counter.
Thus the $r!$ permutations and the product with the game have
height at most $j+3$. Each update, including evaluation of the
winning condition on a suffix of the permutation, takes polynomial
time in the explicit data. Introduce intermediate vertices for
choices and edge priorities, and sinks for dead ends. The parity
game has $N$ vertices and $\ell\le 2r+O(1)$ distinct priorities.
Thus $N$ has height at most $j+3$ and $\ell$ at most $j+2$.

Use the recursive parity game algorithm
of~\cite[Algorithm~1]{Friedmann}, choosing \emph{all} vertices of
the largest priority in line~9. In line~14 take $W_i=V_G$, the
whole current game, as in the explanation preceding the algorithm.
The first recursive call removes
their attractor and therefore decreases both the vertex count and
the number of priorities. Any second call removes a nonempty
attractor and decreases the vertex count. A path in the recursion
tree has length at most $N$ and takes the first child at most
$\ell$ times. Its length and the positions of those first-child
steps specify it uniquely. Thus the algorithm, with polynomial work
per call, takes time $(N+1)^{O(\ell+1)}$, including the computation
of strategies. The logarithm of this bound has height at most $j+2$.

\heading{Writing the separator.}
On a positive answer use $k=v r!$ from Lemma~\ref{finite}, where
$v$ counts round positions including the active set. This has
height at most $j+3$. By~\eqref{w:bound},
\[
          \log(D_{\rm w}(k)+1)=O\bigl(M^3\log(k+2)\bigr)
\]
has height at most $j+2$. The bound $h=f(D_{\rm w}(k))$ still has height at
most $j+3$. Indeed, in Lemma~\ref{cost:spoil}, $K$ is linear
in $H$ with coefficients of height at most $j$. The largest exponent in
$f$ is $d$, of height at most $j-1$.
These integers can be computed by ordinary binary arithmetic within
the same time bound. At bound $h$ the greedy test stores at most
$[4(h+1)]^{ca}$ combinations of bits and counter values, discarding
overflowing moves. Combining these with the source states and
target colors, then listing all legal transitions, takes time of
height at most $j+3$. This proves both bounds.
\end{proof}

\begin{prop}\label{cx:hard}
Deciding index feasibility is EXPTIME-hard already for a nondeterministic
$[2,3]$ input and the \Bu{} target $[1,2]$.
\end{prop}

\begin{proof}
We specialize the reduction of~\cite[Theorem~4.1]{Wal}, keeping
track of the input priorities. Start from the EXPTIME-hard
universality problem for nondeterministic automata on finite
ranked binary trees~\cite[Table~1, nTA]{Martens}. We may assume a leaf letter
and at least one other letter. Use the same alphabet to label
full infinite binary trees.

Reverse the bottom-up rules, starting in a final state. At a binary
letter send the two states of the selected rule to the two children.
At a leaf letter require a matching leaf rule and send both children
to an accepting sink. If unary letters are allowed, use the left
child for the unary rule and send the right child to the sink.
Give every state priority $2$. Write $P$ for the resulting language.

A rejected finite tree gives a tree outside $P$ by filling in all
unused subtrees arbitrarily. Conversely, if all finite trees are
accepted, take any infinite input. Follow the ranks of its letters
down to depth $i$, replacing the frontier there by leaves. Accepting
runs on these finite trees give legal partial runs on the input
through depths $0,\ldots,i-1$, with the sink on ignored subtrees.
There are such partial runs to arbitrary depth. Finite branching
gives a full run by K\"onig's lemma, so $P$ is universal.

Let $W$ require that every branch see only finitely many occurrences
of one distinguished letter. Remembering the parent's letter gives
a deterministic $[2,3]$ automaton, using priority $3$ just after a
distinguished letter. Already on two letters $W$ has no \Bu{}
automaton~\cite[Theorem~8.2]{Thomas}. Ignore the root letter and
accept when the left subtree belongs to $P$ or the right subtree
belongs to $W$. This is a polynomial-size nondeterministic $[2,3]$
construction, using the accepting sink on the unrestricted side.

If $P$ is universal the new language is universal. Otherwise fix a
left subtree outside $P$ and fix the root letter. The language of
possible right subtrees is exactly $W$. A \Bu{} automaton for the
new language would recognize this section after changing its initial
set to all right successors of initial transitions on the fixed
letter whose left successors accept the fixed left subtree. Indeed
the two subruns can be chosen independently and the single root
priority is immaterial. This contradicts the choice of $W$.
\end{proof}


\section{How much memory does one counter need?}\label{sec:payment}

Can we bound the memory of both players in the same way? The following example explains
one limitation of this approach. Here the player who must \emph{keep}
a counter bounded is asked to use little memory. In Theorem~\ref{sim}
we bounded the memory of the player \emph{refuting} the bound.
Lemma~\ref{cost:spoil} does so for general counter actions.

A binary tree arena of width $W$ has at most $W$ vertices, called slots,
at each binary address. A vertex belongs to Eve or Adam. An edge goes
to a vertex at a child address, and there is at least one outgoing
edge at every vertex. We use simple directed graphs, a designated
initial vertex at the root and perfect information. Edges can increment
the counter by one, reset it to zero or leave it unchanged. The charge
starts at zero and never restricts the available moves. Eve wins at
peak $N$ if the charge is always at most $N$ and the play visits bad
vertices only finitely often. This is the inclusive convention
of \cite{Fij}, corresponding to $B(N+1)$ in \cite[Section~2]{FHKS}.

With finite memory Eve chooses using the current vertex and her
memory state. She may update on the entire traversed edge. She knows
the current charge only through the vertex and what she remembers.
The arena is regular if a finite generator produces the local lists
of slots, owners, colors and labeled edges to child slots. Even then
the full address is available to the strategy.

Fijalkow, Horn, Kuperberg and Skrzypczak \cite[Theorems~4 and~5]{FHKS}
gave a negative result on unrestricted finite arenas and a positive
trade-off on thin tree arenas. The remaining tree-arena conjecture
\cite[Conjecture~2]{Fij} would give, for fixed width, number of
counters and parity palette, a memory bound $m$ and a function
$\alpha$ such that a game of finite value $v$ admits a strategy
with $m$ states at peak $\alpha(v)$. Here $v$ is the least winning
peak. We will see that our example has value exactly $N$ whenever
$K\ge N\ge1$. Taking $N=m+1$ and $K=\max(N,\alpha(N))$ then contradicts
the conjecture, even for an arbitrary function $\alpha$.

\subsection{The game for given $N$ and $K$}

We call an event public if its outcome is recorded in the address.
Both players observe even the events that leave no such record.
In each round Adam publicly offers a number $d\in\{1,\ldots,N\}$.
Eve may \emph{pay} one increment to force a public Yes.
If she passes, Adam may answer either Yes or No. After the answer,
Adam may \emph{mark} the round. A mark resets the counter
and visits a bad vertex. These are the only increments, resets and bad visits.

There is one public rule. For each $d$, count the Yes answers to offers of
$d$ since the last offer smaller than $d$ (or since the start).
As soon as this count exceeds $dK$, play enters a permanent good sink
whose edges all skip. An increment paid before reaching the
sink still counts towards the peak. For example, with offers 1 and 2,
a new offer of 1 erases the tally for 2. The tally for 1 lasts the whole game.

\textbf{Binary implementation.}
Adam spells $d$ as $d-1$ zeros followed by a one. After $N-1$ zeros
the one is forced. Pay and pass write the same bit and lead
to two slots with the indicated answer menus. The answer bit leads to
a common slot, or directly to the sink if it exceeds the tally. Mark
and skip write the same bit and enter a bad and a good slot respectively.
A forced common bit rejoins them before the next offer. All unspecified
operations are skips. Each round is finite and the bounded public tallies
give a finite generator, of size $O_N((K+1)^N)$.

\textbf{Why Eve wins at peak $N$.}
Eve stores the least offer since the last mark, initially $N+1$.
She pays exactly when the new offer is strictly smaller, then updates
the minimum. Each mark restores $N+1$. Thus the strategy has $N+1$
memory states and each payment decreases the stored number, giving
peak at most $N$ even on a payment that leads to the sink.

On a play avoiding the sink, let $d$ be the least offer occurring
infinitely often. After the last smaller offer the tally for $d$
never resets. Hence eventually every offer of $d$ gets a No.
But after any later mark the first subsequent offer of $d$ would
be a new minimum and force a Yes. There can therefore be only
finitely many marks. A play entering the sink also has only finitely
many bad visits.

\textbf{One offer type already illustrates the lower bound.}
Take $N=1$ and always offer $1$. Against a one-state controller,
play two histories in parallel, marking
one every round and the other never. Answer Yes on both histories
exactly when Eve pays. She sees the same address and slot at each
decision, so her payments agree. A $(K+1)$st Yes overflows the unmarked
history before play enters the sink. With at most $K$ Yes answers, the
marked history continues forever. The general proof needs more histories
because the controller can remember which copy it is on.

\subsection{Why $N$ private states cannot suffice}
Suppose a controller with $N$ states wins at peak $K$. Two histories ending
at the same address, slot and memory state have exactly the same possible
future moves. Call this triple a \emph{configuration}. Counter operations are
legal at every charge, so even histories with different charges can be
continued in this way.

\textbf{A rank for marks.}
Write $c\succ c'$ if the controller allows a finite path from configuration
$c$ to $c'$ containing a mark. On reachable configurations this relation is
well-founded. An infinite descending chain could be concatenated to give
one play with infinitely many marks. Hence each configuration has an
ordinal rank
\[
  \rho(c)=\sup\{\rho(c')+1 : c\succ c'\},\qquad \sup\varnothing=0.
\]
The rank drops on a marked path. It can never increase, even on an
unmarked path, since every marked descendant of its endpoint is also a
marked descendant of its start.

\textbf{Play the same public round on several histories.}
Just before Adam names an offer, keep a list of $d$ actual histories at the
same public word and the common offer slot, with strictly decreasing ranks
$r_1>\cdots>r_d$. Initially there is just the root. Adam offers the
length $d$ of the list, spelling it identically on every history. He answers
Yes if at least one history pays and No otherwise. This is legal because a history on
which Eve passes can follow either answer.

Suppose for the moment that the answer leaves play outside the sink.
Extend all histories without a mark, and also extend the last one a
second way, this time with a mark. At the next offer slot the unmarked
extensions have ranks $s_i\le r_i$, and the extra extension has rank $t<r_d$.
\begin{itemize}
\item If some $s_i<r_i$, keep the first $i$ unmarked extensions, taking
the \emph{first} such $i$. Their ranks are $r_1,\ldots,r_{i-1},s_i$.
\item Otherwise keep all $d+1$ extensions. Their ranks are
$r_1,\ldots,r_d,t$, again strictly decreasing. At the same address and
slot, different ranks require different memory states. Hence $d+1\le N$.
\end{itemize}
In either case the next offer is legal. Pad the rank list to length $N$
with a symbol $\infty$ above all the ranks. Each round strictly decreases
this tuple in lexicographic order by lowering the first changed rank or
replacing an $\infty$ by $t$. Such a descent cannot continue forever.
Indeed the first coordinate eventually stabilizes, then the second, and
so on.

\textbf{Why the public rule always lets the round finish.}
Suppose it would first stop play on the $(jK+1)$st Yes to an offer of
$j$ since the last smaller offer. Start at the first of these successful
offers. In every round through the last, the list has length at least $j$.
Thus its first $j$ histories extend continuously without marks, since
truncation keeps a prefix and a marked extension is only ever appended.
At each of these $jK+1$ successes the list has length \emph{exactly} $j$,
so at least one of these same $j$ histories pays. One of them has paid
at least $K+1$ times without a reset, already on or before the last answer.
This contradicts the assumed peak. The construction must therefore
continue forever, contradicting the rank descent. This proves Theorem~\ref{negative}.

\textbf{The exact universal bound.}
Fix any winning strategy at peak $N$. Rank its finite histories
as above, using extensions that visit a bad vertex after the start
of the extension. At each reachable pair of vertex and charge, fix a
history of least rank realizing that pair. Eve stores the charge
and plays as at the chosen history. Every possible next step extends
that history legally, so the new charge is at most $N$. Passing to
the chosen history for the new pair can only decrease the rank
or leave it unchanged. Each visit to a bad vertex forces a strict
decrease, hence only finitely many such visits occur.

Thus $N+1$ states suffice for every arena. Together with
Theorem~\ref{negative} this gives the exact universal bound for
every width bound $W\ge2$, including the trivial case $N=0$.
For $K\ge N\ge1$ our example has value $N$. A win at $N-1$ would
give an $N$-state winner at $N-1\le K$.

\heading{A fixed alternating automaton.}
Colcombet's formulation \cite[Conjecture~9.3]{HDR} fixes an
alternating automaton and varies the input tree. Two states suffice.
Number the slots so that a payment or a mark leads to slot~1 and
every other edge leads to slot~0. Start in slot~0. Declare slot~1
bad throughout. This adds bad visits on payments, but preserves
winning at every finite peak. On a suffix without marks there are
no resets, so a bounded play has only finitely many payments there.

A letter gives a pair of formulas, one per slot. Each is a disjunction
for Eve or a conjunction for Adam of two atoms specifying direction,
counter action and next slot. Repeat the atom for a forced move.
This finite alphabet is independent of $N,K$. The arena generator
supplies a regular input tree, filling unused slots arbitrarily.
The automaton uses the slots as states and reads their formulas
directly. A move traverses one atom, so strategies in both directions
keep the same memory and can make the same updates on edges.
Thus for $K\ge N\ge1$ the value is $N$ and the least memory at
peak $K$ is $N+1$. Taking $N=m+1$ and $K=\max(N,\alpha(N))$
refutes the $\mathrm{hB}\wedge\text{parity}$ part of the conjecture.
With one counter, skip, increment and reset are precisely the
hierarchical actions $R_0,\mathrm{IC}_1,R_1$. The argument does
not address $\neg\mathrm{B}\wedge\text{parity}$.

The example concerns a common finite peak over all plays. It also
allows the arena to depend on the proposed output peak. Failure
of this memory trade-off alone would leave the logic question
open. We now prove undecidability directly. The key distinction
will be between a choice made once at an address and a choice
made separately for each history there.

\section{One common instruction and private moves}\label{cost:tables}

Consider two histories that have reached the same node of the input
tree. Must the next choice be the same on both histories? We separate
the choice into two parts. A decoration of the tree fixes one
\emph{instruction} at each node. A player may then choose a
\emph{move} separately on each history. Even after the instruction
and the player's strategy have been fixed, several histories can
still reach the same node.

\heading{The game.}
Fix an input tree $t$ and a decoration $X$, both over finite
alphabets. A position $p$ consists of an address and a private
state from a fixed finite set. The state and the two letters at the
address determine a finite family of moves. Low chooses a whole
move, a finite list of outcomes. High selects one listed outcome.
It specifies a child, a new state and an operation on a single
counter, initially zero. The operations are skip, payment of one
unit and reset to zero. Several outcomes may use the same child.
Both players know the labeled tree and the entire history. The
counter never changes which moves are available.

For a fixed $b\ge 0$, Low must keep the counter at most $b$ on
every prefix and take only finitely many resets on every infinite
play. Low loses when no move is legal and wins upon choosing an
empty list, subject to the bound already incurred. In particular
the last edge before a stop counts. Call a play \emph{cheap} at
$b$ if it meets these requirements. An infinite play of bounded
peak has only finitely many resets exactly when it eventually
uses only skips.

\heading{Response tables.}
A table gives one listed outcome for each position and each legal
nonempty move there. It sees neither the history nor the counter.
A marked table may also declare any of its selected payments.
A play follows a table if all replies agree with its entries.
There are two ways to answer a marked table.
\begin{enumerate}
\item Follow it without encountering a declaration, either up to
an empty move or forever with only skips from some point on.
\item Follow it up to and including the first declared payment.
Let $Z$ be the set of targets of payments after the last reset,
or from the start if there is none, through that payment.
Require $|Z|\le b$.
\end{enumerate}
In the first case there is no numerical test. In the second,
the path ends immediately after the declaration even if further
moves would be possible. In either case we follow the table in
the underlying arena. Although overflow already loses the cap
game, an undeclared overflow does not end this path.
A payment target here means its input
address. Since each step goes to a child, different payments have
different targets.

\begin{prop}\label{cost:exact}
For each fixed $t,X,b$ and starting position with zero charge the
following are equivalent.
\begin{enumerate}
\item Low wins at cap $b$.
\item Every table admits a cheap play following it.
\item Every marked table admits an answer.
\end{enumerate}
One marked table suffices to refute the third condition
simultaneously from all losing starts at this cap.
\end{prop}

\begin{proof}
A winning strategy gives a cheap play against each table. Given
a marked table, first ignore its marks. If the resulting cheap
play encounters a declaration, the charge just after the first
one is exactly $|Z|$. Otherwise the play itself is a qualitative
answer. This proves (1) $\Rightarrow$ (2) $\Rightarrow$ (3).

\heading{A defense with access to the charge.}
Call $(p,z)$ losing if Low cannot win from position $p$ with
current charge $z$ at cap $b$. An overflow loses immediately.
We first choose replies at losing pairs within the cap.

Rank these pairs in stages. At stage zero
include those with no legal move. At each subsequent stage include
a losing pair if for every legal move some reply overflows,
leads by a payment or reset to a losing pair, or leads by a
skip to an earlier stage. Every losing pair within the cap receives a rank.
Otherwise at each unranked losing pair some move would avoid
all three types of replies. If every move had such a reply,
finiteness of the family of moves would give a common stage.
An avoiding move must have a reply, since an empty offer would
already win. Every reply reaches a winning pair or goes by a skip
to an unranked losing pair. Thus Low can keep choosing avoiding
moves until a winning pair is reached and then use its winning
strategy. If this never happens, play continues forever by skips,
which also wins. This is a contradiction.
Choose replies witnessing the first ranks. Each overflows or
stays at a losing pair, and every skip strictly lowers the rank.

\heading{Removing the charge.}
At each position $p$ put
\[
  \ell(p)=\min\bigl(\{z\le b:(p,z)\text{ is losing}\}\cup\{b+1\}\bigr).
\]
If $\ell(p)\le b$, use the replies just chosen at $(p,\ell(p))$.
Declare precisely those that overflow at this charge. They are
payments. Fill the other rows legally without declarations.
The entire table depends only on the position and the whole move.

From a losing start at zero, up to the first declaration,
$\ell(p)$ is at most $b$ and at most the actual charge.
Initially it is zero. On an undeclared reply to $p'$ the update
of $\ell(p)$ stays within the cap and loses at $p'$, so it is
at least $\ell(p')$. It is at most the updated actual charge
by monotonicity of skip, payment and reset. This comparison
remains valid even if the actual charge has already overflowed.
At a first declaration the charge after the payment therefore
exceeds $b$, excluding the numerical answer.

An empty move is impossible at a losing pair. Nor can an
undeclared play end in an infinite tail of skips. On each
such skip $\ell$ cannot increase. If it stays equal, the rank
of $(p,\ell(p))$ strictly decreases. This excludes the qualitative
answer and proves the simultaneous assertion.
\end{proof}

\begin{cor}\label{cost:blocks}
Let $D(t)$ and $R(t,X)$ be ordinary MSO conditions. The assertion
that for every $t$ in $D$ some decoration satisfying $R$ lets Low
win from the root and a prescribed state at cap $b$ has the form
\[
 \forall t\ \exists X\ \forall U\ \exists Z\
          \bigl(\theta(t,X,U,Z)\land |Z|\le b\bigr)
\]
with $\theta$ ordinary MSO, $t,X,U$ tuples of sets and $Z$ one
set. The translation is effective.
\end{cor}
\begin{proof}
Use tuples of sets for the finite labels. The rows of the marked
table $U$ are finite labels too, since each row gives the replies
for all private states and moves at one address. Check validity
locally. Write $\mathrm{Ans}$ for the ordinary MSO test describing
an answer without the size requirement. It guesses a single path
carrying private states, moves and replies, checks successors
locally and expresses eventual skipping by a suffix of the path.
For a first declaration it ends the path at the payment target
and identifies $Z$ with the payment targets having no later reset
on the path. For a qualitative answer it takes $Z=\varnothing$.
Use
\[
  \theta=\neg D(t)\lor
  \bigl(R(t,X)\land(\neg\mathrm{Valid}(t,X,U)\lor
                           \mathrm{Ans}(t,X,U,Z))\bigr).
\]
Outside $D$ or for an invalid table we may take $Z=\varnothing$.
Proposition~\ref{cost:exact} proves the assertion at the same cap.
\end{proof}
\section{Testing a column of a moving row}\label{cost:game}

How can a fixed finite game force a comparison at the same column
in two successive rows of arbitrary length? Think of a computation
written one step per row. A row is a nonempty finite word of pairs
over a fixed finite alphabet. Its bottom track $u$ describes the
configuration before the step, its top track $v$ the configuration
afterwards. A finite automaton can check a step by reading the two
tracks together. The problem is to compare $v$ with the bottom
of the \emph{next} row.

Low would like to detect errors. Choosing column $p$ in one row,
Low can remember the symbol $v(p)$ until the next test. But the
finite control has no way to remember $p$ itself. We even allow
Low to compare different columns. The cost of this freedom will
come from playing the same tests on several private histories.
On a matching cycle we will construct an input and follow a
family of histories together. If the charge stays small, either
the tests settle on one column or they are interrupted infinitely
often. In each case the family will supply one actual play with
infinitely many resets.

\subsection{Rows and exits}

There is an initial node leading to a round. A round leads to
a nonempty finite chain of positions numbered $0,\ldots,L-1$,
followed by an end node. The positions carry a row $(u,v)$ of
length $L$ and an independent flag bit at each position. The
main child of a position continues along the chain to the next
position or end. The other child is a slot. The children of
the slot at position $h$ are
\[
             Y_{h+1},\qquad N_h\quad(h>0),
\]
with only $Y_1$ at zero. These are occurrences of Yes and No
marks. The subscript is the \emph{raw index}. The
\emph{effective index} of $N_h$ is $h$, and that of $Y_{h+1}$ is
\[
  \max\bigl(\{1\}\cup\{r+2:0\le r<h,
                                    r\text{ is unflagged}\}\bigr).
\]
Call a Yes of effective index one a unit Yes. In
Section~\ref{cost:cycle} the effective index will tell us where
a carry stops. Each mark has one successor outside the padding.
It is a new round, except that at a unit Yes it may instead be
a stop. The input specifies which. Each new round has its own row and flags.
Require that every branch has only finitely many unit Yes marks.

Use child zero for the main child, for the Yes child of a slot
and for singleton successors. Unused cones, including both
children of end and stop, are constant padding. All node kinds
are distinguished by a finite alphabet. Distinguish position
zero and its slot from later ones. No index is written in the
alphabet. A unit Yes bit can be checked by remembering if some
strictly earlier position was unflagged. The local shape with
this bit is a deterministic safety test. Finiteness of each
chain and the branch condition on unit Yes marks are ordinary
MSO. Make this entire description the fixed input guard, with
cost zero off the guard.

\subsection{Instructions}

At the initial node the unique move offers skips to two private
names $a,c$ in the same child. At a stop there is a successful
empty move. At each round the common decoration chooses one of
the following procedures.
\begin{description}
\item[Length.] Pay once at each position and terminate successfully
at the end. There are no other outcomes in this procedure.
\item[Test.] Choose a last digit position $p$ and a mark in a
later slot $j>p$. Positions $0,\ldots,p-1$ are digits of type
$A$ and position $p$ is of type $B$. The mode is $i=p+2$.
The chosen mark, called the main mark, must have effective
index at least $i$. The main continuation traverses all the
digits, advances to position $j$, and takes this mark.
Some digit moves also allow side exits at the slot of the
current digit. These bypass all later decisions of this round.
\end{description}
A test compares column $p$ with a column of the previous row if the present
round was reached via the preceding test's main mark. Let $p'$
and $v'$ be the preceding last digit position and top track
in this case. A mismatch means
\[
                       v'(p')\ne u(p).
\]
In all other cases there is no mismatch. In particular there
is none on the first round or after a side exit.
The $B$ digit is called exceptional precisely when there is
a mismatch or the main mark is a Yes of effective index $i$.
The test does \emph{not} check $p'=p$. A change of column
can therefore give a spurious mismatch.

In Figure~\ref{cost:row}, for example, the test compares
column one and has mode three. Its main No has index three,
while the three side marks have effective indices at most two.

These instructions have a fixed ordinary MSO legality condition
$R$. Store the procedure, digit types, exceptional bit, selected
slot and mark by finite labels on the chain. For a selected
$N_j$ the index test is $j\ge p+2$. For a selected $Y_{j+1}$
it requires an unflagged position in $[p,j)$, and equality of
the effective index to $i$ means the last such position is $p$.
All are regular tests on a labeled chain. To check a mismatch
one need only propagate the selected top symbol along the main
route to the next round and erase it on every side route.
Thus legitimacy of the exceptional bit is checked even when
the actual play leaves before reaching the main mark.
Unvisited rounds can always take the length procedure.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.35cm,y=1cm,>=Stealth,font=\small,
  p/.style={draw=ink,rounded corners=2pt,minimum width=1.6cm,
    minimum height=.62cm,inner sep=2pt},
  main/.style={->,ink,very thick},side/.style={->,soft,thick,dashed}]
\node[p] (r) at (-1,0) {round};
\foreach \x in {0,1,2,3} {
  \node[p] (p\x) at (\x,0) {$u_{\x},v_{\x}$};
  \node[font=\footnotesize,soft] (s\x) at (\x,-.94) {slot \x};
  \node (y\x) at (\x-.28,-1.85) {$Y_{\the\numexpr\x+1\relax}$};
  \ifnum\x>0
    \node (n\x) at (\x+.28,-1.85) {$N_{\x}$};
  \fi
}
\node[p] (end) at (4,0) {end};
\draw[main] (r) -- (p0);
\draw[main] (p0) -- (p1);
\draw[main] (p1) -- (p2);
\draw[main] (p2) -- (p3);
\draw[->,gray] (p3) -- (end);
\draw[main] (p3) -- (s3);
\draw[main] (s3) -- (n3);
\foreach \x in {0,1} {
  \draw[side] (p\x) -- (s\x);
  \draw[side] (s\x) -- (y\x);
}
\draw[side] (s1) -- (n1);
\draw[->,gray] (p2) -- (s2);
\draw[->,gray] (s2) -- (y2);
\draw[->,gray] (s2) -- (n2);
\draw[->,gray] (s3) -- (y3);
\node[ink] at (0,.58) {$A$};
\node[ink] at (1,.58) {$B$};
\end{tikzpicture}
\caption{A test of column one. The solid dark arrows lead to the
chosen mark $N_3$. The dashed arrows show all possible side routes
of this test. Gray arrows are edges of the input shape unused by
the test. Each mark has its own continuation.}
\label{cost:row}
\end{figure}

\subsection{Private moves}

Each history enters a test unfrozen in its current name, $a$ or $c$.
On digit $h$ an unfrozen history chooses \emph{higher} or
\emph{equal}. A frozen history has only the move \emph{lower}.
One can think of a history as choosing a number by saying higher
until it says equal. Thereafter it is frozen for the rest of the
test. Different histories may choose different numbers.

A move offers all the outcomes specified below. High picks one.
On the main child the order is $a<c$ at $A$ and $c<a$ at $B$.
Each move offers a skip preserving the name, with one exception
specified below. The following outcomes are additional. A payment
along an arrow is offered only from its source name. Each side
operation offers both names as separate targets at the given mark.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Move & Main payment at $A$ & Main payment at $B$ & Side outcomes\\
\midrule
Higher & none & none & pay to $Y_{h+1}$\\
Equal & $a\to c$ & $c\to a$ & none\\
Lower & none & none & reset to $N_h$\\
      &      &      & from $a$ also skip to $N_h$ or $Y_{h+1}$\\
\bottomrule
\end{tabular}
\end{center}
At $A$ the main successors of equal and lower are frozen, those
of higher are unfrozen. Thus lower is possible only for $h>0$.
At $B$ every move from the indicated source offers one additional
main reset according to the following rule.
\[
       c\longrightarrow c\quad\text{if ordinary},\qquad
       a\longrightarrow c\quad\text{if exceptional}.
\]
The exception to the skip rule is higher from $c$ at an exceptional
$B$. Its only outcomes are the side payments. Thus an ordinary
last digit permits a reset from $c$ back to $c$. An exceptional
one breaks that possibility and forces a history in $c$ choosing
higher to leave the main route.

All main outcomes of $B$ enter the prescribed route to the main
mark. All routing operations other than the stated operations
are forced skips preserving the name. A side operation goes to
the slot in a private copy remembering Yes or No, so even if
both exits are offered the slot has one common instruction
routing each copy to its own mark. The main route enters a
distinct copy at the selected slot. On leaving a mark forget
all temporary copies and keep the name. In particular neither
player can change the route of a side call at a slot.

Write $H(t)$ for the least winning cap minimized over legal common
instructions and private strategies, zero off the guard. On the
guard one can always pay the first length. The rules are finite
and Corollary~\ref{cost:blocks} applies.

\subsection{The two width estimates}

A route chooses a mark at any position in a round, then a mark in
the next round, and so on. It need not respect any moves.
In particular, on rows of length at least two we can repeatedly
choose the No at the last position.

\begin{lem}\label{cost:width}
The following estimates hold for the same fixed game.
\begin{enumerate}
\item Let $k\ge1$. Suppose that on a guarded input, every
infinite route of last Nos through rows of length greater than
$k+1$, starting anywhere, has infinitely many adjacent pairs
that disagree vertically in the first $k$ columns. Then
$H(t)\le 3(k+1)+1$.
\item Given a nonempty cyclic list of rows of length $n\ge2$,
matching vertically in all columns, including at the wrap, one
can construct a regular guarded tree of value exactly $n$.
Its first round uses the first row and every mark advances by
one row in the cycle whenever play continues.
\end{enumerate}
\end{lem}

\begin{proof}[Proof of the upper estimate]
Put $m=k+1$. From each round at least one of the following
plans is available.
\begin{enumerate}
\item A finite route with every effective index at least two,
ending at a round of length at most $m$. Use mode two
on the route and then pay the short length. The route can be empty.
\item An infinite route with a fixed mode $2\le i\le m$.
All effective indices are at least $i$. Testing at this
mode throughout makes infinitely many $B$ digits exceptional.
\end{enumerate}
A mark of effective index at least $i$ always occurs in a slot
strictly after position $i-2$, by the raw index bound. Hence
the stated tests can take these marks. To see existence, follow
last Nos as long as the rows have length greater than $m$. Their
indices are at least $m$. If a short row is reached, use the
first plan. Otherwise some column $p<k$ gives infinitely many
mismatches by hypothesis. Its mode $p+2\le m$ works on all
chosen Nos.

Call the first round and each round entered by a side exit
\emph{fresh}. At a fresh round choose a plan of \emph{least}
available mode, counting the finite plan as mode two. Keep
that plan on its main route. Only a side exit interrupts it.
The minimum is taken over all such routes,
including ones with infinitely many Yes marks of the chosen
effective index. In particular if an infinite route of indices
at least $d$ has infinitely many Yes marks of effective index
$d$, where $2\le d\le m$, the chosen mode is at most $d$.
The commitments define common choices by address. The main
continuation and different side exits enter disjoint cones,
and the shared slot of two side exits uses the forced routing
already specified. There is no dependence on the private
history in choosing a plan.

\heading{Private choices and charges.}
On each history maintain an auxiliary value $s\in[0,m]$,
initially $m$. A reset restores $m$. At a side Yes of
effective index $e$ replace $s$ by $\min(s,e-1)$.
There are no other changes. On digit $h$ an unfrozen
history chooses equal at $s=h$ and higher at $s>h$.
Indeed a history with $s<h$ is frozen at that point,
having used equal at its own earlier digit.

Write $z$ for the charge. At fresh rounds maintain
\[
                            z+2s\le 2m .
\]
Until a reset, a main payment is possible only at digit $s$
and goes strictly forward in its order. Throughout the test part of
the plan that digit has the same order when present, and all other nonreset main
steps preserve the name. So there is at most one main payment.
After a reset there are no main payments in this plan.
A paid side exit at digit $h$ requires $s>h$, and goes to a
Yes of effective index at most $h+1$. Decreasing $s$ by at least one therefore pays for
at most two new units, one main and one side.
A side skip is from frozen $a$, so digit $s$ used $A$.
A main payment in that order would have gone to $c$ with
no return to $a$ before reset. Thus there has been no main
payment since the fresh entry or the last reset, whichever
was later. A side reset restores the invariant directly.

Consequently $z+2s\le 2m$ again after a side exit, including
an exit to a stop. Along the main route the charge is at most
$2m+1$ before the length procedure. That procedure costs at
most $m$ more, giving the claimed peak $3m+1$.

\heading{Infinite plays.}
A play following a final uninterrupted plan forever sees infinitely
many exceptional last digits. A reset on this tail would put it
in $c$ with $s=m$. It must now use higher at every digit, stays
in $c$ while continuing on the main route, and must leave at
the next exceptional $B$. Thus no such reset is possible.

Otherwise there are infinitely many interruptions. All side marks
of a test of mode $i$ have effective index strictly below $i$.
The least recurring effective index $d$ on the play exists
and is at most $m$. Eventually no smaller index occurs.
There are only finitely many Yes marks of effective index $d$.
For $d=1$ this follows from the input guard. For $d>1$,
if there were infinitely many such marks, at every late fresh
round the actual remaining sequence of marks would give a route
for a plan of mode $d$. Indeed one could select each of these
marks as main mark in mode $d$, even those reached as side
exits on the actual play. The Yes marks at $d$ alone make
infinitely many last digits exceptional on this proposed main
route, irrespective of any changes to the comparisons.
The chosen least mode would then be
at most $d$, forcing a later interruption below $d$.

Each sufficiently late plan has mode greater than $d$ because
it is interrupted at index at least $d$. Hence every late
$N_d$ is a side exit from a frozen history at digit $d$,
requiring $s<d$ before the step. But after any late reset
$s\ge d$ persists, since the remaining Yes marks have effective
index greater than $d$. This contradicts recurrence of $N_d$
if there are infinitely many resets.
\end{proof}

\subsection{Matching cycles}\label{cost:cycle}
\begin{proof}[Proof of the lower estimate]
Fix $n\ge 2$. Use the given rows cyclically, advancing once at
each mark, whichever it is. Thus each row matches every possible
next row vertically at all $n$ columns. This alone gives no check
on a strategy changing its selected column.

\heading{Generating the input.}
Store at each round an $n$-digit base-$n$ word $P$, most
significant digit first, initially all zero. Digits are
numbered $1,\ldots,n$ and chain positions $0,\ldots,n-1$.
For any mark of raw index $l$, clear all digits strictly
after $l$. On No keep the prefix through $l$. On Yes
increment this prefix as a base-$n$ number, stopping on
overflow. Flag position $h$ if digit $h+2$ exists and
is maximal before the round. The effective index of $Y_l$
is therefore the last nonmaximal digit of the length-$l$
prefix if one exists, and one otherwise. An overflow is
always a unit Yes. Thus a continuing Yes of effective index $e$
leaves digits before $e$ unchanged, increases digit $e$ and clears
all later digits. A No of index $e$ preserves the prefix through
$e$ and clears the rest.

For example, at width four with record $1232$, a $Y_3$
changes the record to $1300$. The third digit was maximal,
so this Yes has effective index two. In contrast $N_3$
would give $1230$. These updates are used to generate
particular trees. No player tests an unbounded digit
of the record.

This gives a regular tree by keeping the record, cycle
position and location within a finite round. Unit Yes marks
increase the first digit or stop, so the guard holds.
The length option gives $H(t)\le n$.

\heading{Following actual histories.}
Suppose there is a decoration and a strategy of $\low$ winning
at cap $n-1$. We construct histories consistent with that same
strategy. They all visit the same input address at each step.
It is legitimate to keep several histories and to use one
history several times, since every selected extension is an
actual outcome of the whole move offered on its parent.
The common instructions are fixed in advance.

Keep $n$ roles $r=0,\ldots,n-1$, each with one history in
each name. Role $r$ will test whether Low chooses the private
number $r$ when the test reaches digit $r$. If both histories
do so, the payment between names will record whether the test
ends at this digit. If either fails, a side exit will let us
start again with the information from the earlier roles intact.

Initially copy the two histories at the split for every role. Take all prescribed routing skips.
The length procedure is impossible at our cap. We give a rule
for selecting outcomes at every digit of a test.

On entry to digit $h$, the roles below $h$ are frozen.
Require both histories in role $h$ to be unfrozen and
to choose equal. If either fails, use one such history for
a side exit as follows.
\begin{itemize}
\item If frozen, take its reset to $N_h$. This needs $h>0$,
which follows from freezing.
\item If unfrozen and choosing higher, take its payment to
$Y_{h+1}$.
\end{itemize}
From this history take both offered targets at that mark to
fill every role from $h$ upwards. For each earlier role take
its frozen $a$ history by skips to both names at the same
mark. All extensions use the same child and the same route
through the slot. The next round starts with these names
unless we reach a stop.

If both histories pass, take the main child. In role $h$ take
a greatest-charge nonreset extension to each target from its
own two histories. Both self skips are available, and a
payment is available from the earlier to the later name in
the order of this digit. At $A$ this freezes the entire role.
For every other role use its own self skips at $A$, including
the specified copy change if it used equal early. This proves
the freezing assertion by induction.

At $B$ keep earlier roles by self skips, available because these
roles are frozen. For each role above
$h$, take its new $a$ by its own self skip, and its new $c$ by
the designated reset, from its own $c$ if ordinary or its own
$a$ if exceptional. These outcomes exist whatever the moves of
those histories. Follow the prescribed route to the main mark.
Thus each completed test preserves ancestry within each role.
Every charge so obtained is less than $n$ by the assumed strategy.

\heading{Comparison after every round.}
We need to exclude a stop even when the tests keep changing.
For charges $a,c$ in a role define its private digit by
\[
                        D(a,c)=\min(2a,2c+1).
\]
Thus we use the smaller charge, with one extra bit recording
whether $a>c$. Call an odd digit marked. The two opposite
payment directions explain the choice of bit. When both
histories in a role choose equal at their own digit, the
maximizing update clears the bit at $A$ and sets it at $B$. A public digit $j$ is represented by $2j$. The private digit is monotone in both
charges. Copying $a$ into both names removes any mark without
decreasing the digit.

For each completed round, including a possible last one, the
following table describes the first $r$ roles $0,\ldots,r-1$.
All their private digits are nondecreasing, component by component.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Outcome & $r$ & New digits in the prefix\\
\midrule
Main test of mode $i$ & $i-1$ & Only the last is marked\\
Side $N_h$ & $h$ & All even\\
Side $Y_{h+1}$ & $h+1$ & All even, last strictly increases\\
\bottomrule
\end{tabular}
\end{center}
Indeed, on passing its digit a role keeps or increases each
charge. At $A$ the new charges satisfy $c'\ge a'+1$ and at $B$
they satisfy $a'\ge c'+1$, by the maximizing choice. At a side
exit all earlier roles copy $a$ after this increase. On a side
Yes the deviating role pays from one of its two histories, so
its new minimum exceeds the old one. This proves the table.

Compare the private digits in order of roles $0,\ldots,n-1$ with
twice the public digits in order $1,\ldots,n$. At every round
entry the private word is lexicographically at least this doubled
public word. Initially the words coincide. Each line of the
table preserves dominance over the \emph{old} public prefix of
length $r$. On a main test the chosen index is at least $r+1$.
Hence there is no overflow and this public prefix is unchanged.
The last private digit is odd, ruling out equality. On a side No
the public prefix stays put and the suffix becomes zero. Finally
on a side Yes the new private prefix is strictly larger than the
old public prefix and consists of even digits at most $2(n-1)$.
Consequently the old public prefix has a successor in the order
of length-$r$ base-$n$ words. The new private prefix dominates
that successor after doubling. This is exactly the required
comparison, since the public suffix is cleared. In particular
the side payment cannot lead to a stop.

\heading{Obtaining one infinite play.}
We have excluded both length and stop, and rows are finite. Take
the least recurring $r$ in the table. After all smaller lengths
disappear, the first $r$ private digits are nondecreasing and
stabilize. We have $1\le r<n$ because each last test position is
followed by a later slot.

If the stabilized last digit is odd, all sufficiently late rounds
are main tests of mode $r+1$. Indeed a side exit would remove
the mark, as would a longer main test. The compared column is
now constant and the rows match. All effective indices on this
tail are at least $r+1$. Public digit $r+1$ never decreases and
increases on every Yes of that effective index. Thus late last
digits are ordinary. Take role $r$, immediately beyond the stable
prefix. Its $c$ history uses self skips up to $B$ and the reset
from $c$ to $c$ there. These histories extend one another and
give an infinite play with infinitely many resets.

If the stabilized last digit is even, every late occurrence of
length exactly $r$ is a side $N_r$. A main test of that length
would mark the digit, a side Yes would increase it. Again take
role $r$. On every late side exit the deviation is at $h\ge r$,
since the only other possibility would be the excluded side
$Y_r$. Both new histories of this role have a common parent in
the role. For $h>r$ it is the frozen $a$, and for $h=r$ it is
the deviating history. At $N_r$ this parent resets. Between
side exits all main tests preserve ancestry within the role.
The next common parent therefore extends one of the two
descendants of the previous common parent. In particular it
retains the reset if that exit was an $N_r$. The common parents
give one infinite play resetting at every late $N_r$.

In both cases the pieces are actual responses to the strategy,
each traversing a nonempty finite part of the tree. Their
concatenation contradicts the winning condition.
\end{proof}
\section{Computations in the rows}\label{cost:machine}

We use the same rows for the two reductions in
Theorem~\ref{cost:hard}. A row describes one step of a fixed machine
or a restart. Its length determines how much of the tapes we can
see. If the machine runs for a long time, we can repeat a long
initial segment of its computation cyclically, matching every
column. Conversely, if all allowed computations halt within $T$
steps, a sequence of sufficiently long rows with infinitely many
restarts must have recurring errors in its first $T+1$ columns.

\heading{The machine.}
Fix a deterministic Turing machine $M$ with finitely many two-way
tapes and a designated halting state.
Initially the first two tapes carry $1^x0^\omega$ and $1^j0^\omega$
to the right, starting under the heads. All remaining cells are
blank, with zero denoting blank. The machine takes at least one
step. We choose it so that for every computable predicate $Q$
there is a computable map $y\mapsto x$ satisfying, for all $j$,
\[
           M(x,j)\text{ halts}\quad\Longleftrightarrow\quad
                      \exists s\ Q(y,j,s).
\]
Indeed, let $x$ code the transition table of a Turing machine
deciding $Q$ together with the number $y$. One fixed machine
can enumerate candidates
consisting of $s$ and a finite accepting computation of that table
on $(y,j,s)$. It checks the initial tapes, each successive pair
of configurations against the supplied table, and the final
acceptance. This is a uniform finite check, since a configuration
can list just the finite tape segments containing the heads and
all nonblank cells, with blanks understood beyond them. The
machine halts on the first successful check. Invalid codes can
be made to diverge.

Represent a configuration by an infinite word. Column $h\ge0$
contains the finite control and, on each tape, the two symbols at
offsets $h$ and $-1-h$ from the current head. Thus column zero
alone tells us whether the machine has halted and, if it has
not, which instruction to execute.

\begin{lem}\label{cost:window}
There is a regular test on two words of the same length $L\ge1$
with the following properties.
\begin{enumerate}
\item The length-$L$ prefixes of a configuration and its successor
pass the test.
\item If a pair passes and its first word agrees with a nonhalting
configuration in the first $r$ columns, $1\le r\le L$, its second
word agrees with the successor in the first $r-1$ columns.
\end{enumerate}
\end{lem}
\begin{proof}
Require a constant control on each word, a defined instruction on
the first and the resulting control on the second. Check the tape
symbols of the second word except in its last column. A head moves
by at most one cell. Given the instruction, the new symbols in
column $h$ therefore use only old columns $h-1,h,h+1$, omitting
$h-1$ at zero. In particular offsets $-1$ and $0$ lie in the same
column. A finite automaton remembers the instruction and checks
each column with one column of delay. Every genuine step passes,
and every checked column $h<r-1$ uses only the known data.
\end{proof}

\heading{The fixed cost and the varying domain.}
Use the game of Lemma~\ref{cost:width} with a clock bit added to
each configuration letter. A test compares the entire letters,
including the bits. A bit at the round node designates a
\emph{restart}. Add to the fixed input guard the requirement that
every branch visiting infinitely many rounds visits infinitely
many restarts. This is ordinary MSO. Write $H_*$ for the resulting
cost. It is zero off the guard and finite everywhere, since on
the guard \low{} can pay the length of the first row.

Let $E\subseteq\N^2$ be given by a regular language of paired
unary tracks, with all finite lengths at least $\max(x,j)$
allowed for $(x,j)\in E$ by padding with zeros. Write $T_E$ for
the supremum of the running times on $E$, counting divergence as
infinity and the empty supremum as zero.

The varying test checks individual rows. It never compares the
top of one row with the bottom of the next. That comparison is
the task of the game.

The deterministic safety condition $D_E$ requires the local shape
and a restart at the first round. In every finite row require
exactly one clock bit set on each track, called its marker, and
a nonhalting bottom control.
\begin{itemize}
\item On an ordinary row apply Lemma~\ref{cost:window} from
bottom to top and move the marker one column to the right.
\item On a restart the bottom marker is last and the top marker
first. The top word, apart from the clock, must be a prefix of
the initial configuration for some $(x,j)\in E$.
\end{itemize}
The restart row need not be long enough to show both unary
inputs in full.
Its test is regular by taking the prefix closure of the padded
language and checking the remaining initial data. Run a fresh
deterministic scanner from each round, checking acceptance at the
end of the chain. Every failure has a finite witness. Finiteness
of the chains and recurrence of restarts belong to the fixed
guard. The safety condition never compares different rows.

\begin{prop}\label{cost:time}
For every such $E$,
\[
             T_E\ \le\ \sup_{t\in D_E} H_*(t)\
                   \le\ 3(T_E+2)+1 .
\]
\end{prop}
\begin{proof}
For the upper bound assume $T_E=T<\infty$ and put $k=T+1$.
Consider a guarded input in $D_E$. On an infinite route of last
Nos through rows of length greater than $k+1$, suppose that
adjacent rows match in their first $k$ columns from some point
on. Take a restart on this tail and complete its top to an input
$(x,j)\in E$. If $E$ is empty even the first restart is impossible.

Let $a\le T$ be the halting time on this input. For $0\le s\le a$,
the bottom of the $(s+1)$st row after the chosen restart has
marker at $s$ and agrees with the configuration after $s$ steps
in the first $k-s$ columns. This holds at zero by matching.
For $s<a$ the marker is not last, so the row must be ordinary.
Lemma~\ref{cost:window} gives the next, shorter configuration
prefix. The clock moves separately, and matching still transfers
all $k$ clock bits to the following bottom. In particular it
transfers the marker at $s+1$. At $s=a$ we still know column zero.
Its halted control is forbidden. This proves that mismatches recur
in the first $k$ columns, giving the bound by
Lemma~\ref{cost:width}.

For each integer $2\le n\le T_E$, choose an input running for at
least $n$ steps. Truncate the configurations at times
$0,\ldots,n-1$ to width $n$ and place each marker at the time
coordinate. Use a restart from the last configuration to the first,
then the $n-1$ ordinary steps. All bottoms are nonhalting. The
cycle matches exactly by construction and passes the row tests.
The regular witness of Lemma~\ref{cost:width} advances one row at
every mark, so every branch traversing infinitely many rounds
meets the extra guard. Its cost is $n$. For nonempty $E$ we can
also use one width-one restart from the initial configuration to
itself, with the only Yes leading to a stop. Only the length
procedure is possible and costs one. This proves the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cost:hard}]
For boundedness use $E=\{(x,0)\}$. By Proposition~\ref{cost:time}
the cost is bounded on $D_E$ exactly when $M(x,0)$ halts. Using
a predicate $Q$ independent of $j$ gives $\Sigma^0_1$-hardness.
Apply Corollary~\ref{cost:blocks} with just the fixed guard as
input restriction. Its inner formula
$\exists X\,\forall U\,\exists Z\,(\theta\land |Z|\le b)$
expresses $H_*(t)\le b$ at each $t$. Off the guard one can
always use $Z=\varnothing$. In the displayed definition of $\theta$
in that corollary, $D$ is the fixed guard, including restart
recurrence. Now replace $\theta$ by $D_E(t)\to\theta$. Only this
outer safety test varies, and the threshold is chosen before the
universal input.

\heading{External comparison.}
On the fixed guard let $G$ be the supremum, over all restart
rows, of the number of ones on the second input tape of the top
word, at nonnegative offsets. Use zero off the guard or in the
absence of restarts. Count the indicated symbols even on inputs
violating the row tests. This auxiliary cost may be infinite,
since finite restart rows need not have uniformly bounded length.
To express $G\le b$ on the guard, universally select a restart
and require a set of size at most $b$ consisting exactly of its
indicated positions. Invalid selections impose no condition.

Put $E_x=\{x\}\times\N$. We claim that
\[
        H_*\preceq_{D_{E_x}}G
        \quad\Longleftrightarrow\quad
        M(x,j)\text{ halts for every }j .
\]
Suppose first that all these computations halt. Fix $b$ and
let $T$ be the maximum running time for $j\le b$. On a guarded
input in $D_{E_x}$ with $G\le b$, put $k=\max(T,b)+1$. For a
restart of length $L>k+1$, every completion of its top uses
$j\le b$, since its count is $\min(j,L)$. The upper proof of
Proposition~\ref{cost:time} therefore applies to every route of
long rows and gives $H_*\le3(k+1)+1$. No restriction on the
completions of short rows is needed. Conversely, if $M(x,j)$
diverges, the width-$n$ witnesses for this input have
$G=\min(j,n)\le j$ and $H_*=n$ for every $n\ge2$.

Now put $J=\min(H_*,G)$, using disjunction at each threshold.
Both $H_*$ and $J$ are everywhere finite. Since
$\{J\le b\}=\{H_*\le b\}\cup\{G\le b\}$, replacing $G$ by $J$
preserves the displayed comparison. Indeed a bound $c$ on
$H_*$ where $G\le b$ gives the bound $\max(b,c)$ where $J\le b$.
Also $J\le H_*$, so the
same condition characterizes mutual domination of $H_*$ and $J$.
Applying the machine construction to $\forall j\,\exists s\,Q(y,j,s)$
proves $\Pi^0_2$-hardness for both problems. In both reductions
the safety automaton is effective in $x$. To check the first
input, count down from $x$ on each restart top, requiring ones
until zero and zeros thereafter, allowing an earlier chain end.
The second input is either all zero or an arbitrary prefix of
a unary input. One may also give both costs value zero outside
the supplied domain, moving the restriction into the formulas.

\heading{Upper bounds.}
At any prescribed threshold, exclude $b+1$ distinct members to
express $|Z|\le b$ in ordinary MSO. Rabin's theorem~\cite{Rabin}
then decides truth uniformly in the sentence and threshold.
For external domination it decides, for fixed $b,c$, whether
every input in the given regular domain with right cost at most
$b$ has left cost at most $c$. Thus the remaining numerical
quantifiers are $\exists b$ for finite value and
$\forall b\,\exists c$ for domination. For mutual domination
take the conjunction of the two comparisons.
\end{proof}

\heading{Counting every set quantifier.}
We now count the quantifiers used inside the ordinary MSO
predicates. Only one test grows with $x$, the test of the
first input tape on restart rows.

\begin{cor}\label{cost:five}
Over the two successor relations there are fixed first-order
contexts $\Phi[-]$, $C[-]$ and a fixed unary formula $B$ such
that the set of numbers $x$ for which
\[
  \forall T\ \exists X\ \forall U\ \exists P\ \exists Z\
          \bigl(\Phi[C^x[B]]\land |Z|\le b\bigr)
\]
holds for some $b$ is $\Sigma^0_1$-complete. Each capital letter
in the prefix denotes one set. The first-order part uses only
two variable names, with reuse. Each context has one occurrence
of its hole. The inner context maps unary formulas to unary
formulas.
\end{cor}

\begin{proof}
Use the singleton reduction for $(x,0)$. We first explain the
formula with fixed finite tuples for $T,X,U,P$, keeping $Z$
a single set throughout. The path record $P$ and payment set $Z$
belong to the same final existential block.

\heading{The universal input.}
Include in $T$ a run of the safety automaton with just one
relaxation. On restart tops it checks that the first input track
has the form $1^*0^*$ but allows any number of initial ones.
Keep the initial restart, zero second input, shape, clock and
all other checks. Validity of this fixed run uses only root and
parent-child conditions. Have it identify the first position
of each restart row. Write $I$ for the bit on the first input
track of the top and $S_0$ for the main successor. Set
\[
\begin{aligned}
 B(u)&=\mathrm{end}(u)\lor
        (\mathrm{pos}(u)\land\neg I(u)),\\
 C[\psi](u)&=\mathrm{end}(u)\lor
        \bigl(\mathrm{pos}(u)\land I(u)\land
             \exists v\,(S_0(u,v)\land\psi(v))\bigr).
\end{aligned}
\]
Here $\mathrm{pos}$ and $\mathrm{end}$ indicate a chain position
and its end node. Require $C^x[B]$ at the first position of
every restart row. By induction on $x$, a finite row of length
$L$ must start with $\min(x,L)$ ones and have a zero at $x$
if $x<L$. The run supplies all later zeros. This tests exactly
the required prefix, also at $x=0$ and $x=L$.

Use the conjunction of run validity and this extra requirement
once, as the antecedent of an implication. On finite chains an
input admits such a run precisely under the original safety
restriction. Invalid runs can always be answered with $Z$ empty.
An infinite chain already violates the fixed guard.

\heading{The common choice.}
A tag in $X$ at the root fixes one of four options before $U$
is chosen. The first three exhibit failures of the remaining
guard. The fourth supplies the game instructions.

An infinite chain is
witnessed by a nonempty set of positions closed under the main
successor. To exhibit a branch, select its root, require exactly
one selected child at each selected node and a selected parent
at each selected nonroot node. To require infinitely many unit
Yes marks on it, use a component of $U$ to test that every
nonempty subset of the branch closed under the branch successor
contains a unit Yes. Indeed such subsets are precisely the
nonempty suffixes. To witness failure of restart recurrence,
require by the same universal test infinitely many rounds, and
mark in $X$ a nonempty suffix with no restart. In both branch
tests the branch itself is fixed in $X$. The suffix challenge
ranges over all sets, independently of any table checks.

For the game option, include in $X$ the records of the finite
scans checking the legality condition $R$. In particular the
scan along a test must encounter the announced last digit and
selected slot in order, and check the index condition and the
exceptional bit. It sends the chosen top letter along the main
route to the next round and erases it on the other routes.
Require these local checks for every $U$, even an invalid table.
They enforce the instructions on finite chains, and every legal
decoration extends by its actual records.

\heading{The table and the answer.}
For the game option use $U$ for the marked table of
Proposition~\ref{cost:exact}. Validity is local, with one listed
reply for each legal nonempty move and declarations only on
payments. If the table is valid, $P$ must give an answer. Label a path
from the root by private states, moves and replies, checking
the initial state and each step against the table. Use the same
parent and child requirements as for a branch, except that a
terminal node has no selected child. Require a terminal node
for a finite path. In the qualitative case prohibit declarations
and end at an empty move or exhibit a nonempty suffix of an
infinite path taking only skips.

In the numerical case end at the target of the first declared
payment. Mark in $P$ a suffix containing this target. It must
begin at the root or just after a reset, and no edge of the
suffix may reset. Require $Z$ to consist exactly of the targets
of payments with both endpoints in this suffix. This includes
the declared payment, since it is not a reset. Thus $|Z|$ is
the required charge. Whenever no charge is tested, $Z$ can be
empty. By Proposition~\ref{cost:exact} the resulting formula has
the same truth value at every $b$ as the singleton reduction.

\heading{Two first-order names.}
Each check above uses unary labels, nonemptiness or local
conditions on a node and its parent or children. For example,
to prescribe both child labels, test them separately from the
same node, using functionality of the two successor relations.
The root is the node without a parent. These tests use just two
names. The hole in $C$ denotes a unary predicate applied to the
successor. At each substitution rename bound variables locally,
alternating the two names, so only the argument is free there.

Finally encode a tuple of $d$ sets by one set. Fix distinct words
$e_1,\ldots,e_d$ of equal length and read component $i$ at $u$
by membership of $ue_i$ in the coding set. All these addresses
are distinct across pairs $(u,i)$, so every tuple has a code.
Nested successor tests along each fixed word alternate the two
names, locally rebinding the name other than the argument.
This works even inside an edge condition. Apply this coding to
each of the four tuples and leave $Z$ unchanged. It preserves
the single occurrence of the varying test. Iterating the fixed
context $x$ times is effective, so the hardness and upper bound
just proved apply to this family.
\end{proof}
\section{The decidable order of the four blocks}\label{cost:prefix}

We prove the positive part of Theorem~\ref{cost:boundary}. Write the
sentence at threshold $b$ as
\begin{equation}\label{cost:sentence}
        \exists X\ \forall Y\ \exists Z\ \forall U\
                         \theta(X,Y,Z,U,b).
\end{equation}
Each of $X,Y,Z,U$ denotes a finite tuple of arbitrary sets of nodes, possibly
an empty tuple. The matrix is a positive Boolean combination of ordinary
MSO predicates and tests $|V|\le b$ on any of the displayed variables.
The question is whether \eqref{cost:sentence} holds for some $b$.
We may keep additional free input labels throughout the translation
up to the last step, where we test a sentence.

We first translate the part beginning with $\forall U$ into a
nondeterministic $B$ tree machine. This is the main step. For instance,
a disjunction of two size tests can fail only if \emph{one} assignment
makes both sets large. We give each set its own interval in one
accepting run, so that replacements on the two intervals can
witness both lower bounds together. The returns
used in the word conversion of Appendix~\ref{app:word} will allow us
to recognize such intervals. We will not ask a finite control
to count up to the unknown bound. Instead, it guesses marks on
repeated events. Two well-separated marks certify many possible
scores, while counters limit how many events can go unmarked.
For each clause the machine guesses one marking. Its parity
condition excludes an accepting counterexample run with compatible
marked intervals. Its counters bound the gaps between marks,
measured in events of the corresponding type.

The next two blocks then have simple interpretations. We guess $Z$
in the $B$ machine, use the conversion of Theorem~\ref{cost:bs}, and
guess $Y$ in the resulting $S$ machine. The two guesses take an infimum
and a supremum, respectively. Finally we decide whether the $S$ cost
is finite at some $X$.

\subsection{The last universal block}

Let $s$ collect all the parameters other than $U$ into one tree over
a finite alphabet. Write $C(s)$ for the least successful $b$ in
$\forall U\,\theta(s,U,b)$, with value $\infty$ if there is none.

\begin{prop}\label{cost:last}
One can construct a nondeterministic $B$ tree machine of cost $B(s)$
and a nondecreasing function $f\colon\N\to\N$ such that, for all $s,b$,
\[
 C(s)\le b\ \Longrightarrow\ B(s)\le b,\qquad
 B(s)\le b\ \Longrightarrow\ C(s)\le f(b).
\]
\end{prop}

Put the matrix in conjunctive normal form and distribute $\forall U$
over the conjunction. Consider one resulting clause
\begin{equation}\label{cost:clause}
       \forall U\ \left(P(s,U)\ \lor\
                       \bigvee_{i=1}^{r} (|V_i|\le b)\right)
\end{equation}
with $P$ ordinary MSO, possibly false. If $r=0$ this is an ordinary
regular test, implemented with no counter actions. Suppose $r\ge1$.
Take a nondeterministic parity tree automaton $A$, with state set $Q$,
for $\neg P(s,U)$. We call $s$ the visible labels and $U$ the private
labels. Each $V_i$ is read from the joint letter. A counterexample at
$b$ consists of private labels and an accepting run of $A$ for which
every $V_i$ has more than $b$ elements.

\heading{Counting on paths.}
A step from a node to one child \emph{scores for $i$} if the node is
in $V_i$ or the subtree rooted at the other child meets $V_i$.
Along one path different scoring steps account for distinct elements.
In the other direction,
\begin{equation}\label{cost:pathscore}
   \text{at most $h$ scores for $i$ on every root path}
        \quad\Longrightarrow\quad |V_i|\le 2^h-1.
\end{equation}
It suffices to prove this for each finite subset of $V_i$, scoring
only for that subset. For a nonempty finite subset go to its longest
common prefix. This node belongs to the subset or has elements in
both child subtrees. Thus the next step scores in either direction,
so $h\ge1$. By induction each child subtree contains at most
$2^{h-1}-1$ elements. Counting also the node proves the estimate.

\heading{The choices on a finite interval.}
Use nodes as cuts on a path. The interval $[u,v)$ consists of the
steps from $u$ down to $v$, including the step out of $u$ and ending
just before any step out of $v$. Label each edge of the visible tree
by a relation of triples
\[
           (q,I,q'),\qquad q,q'\in Q,\quad I\subseteq\{1,\ldots,r\}.
\]
Include a triple if one can choose a private letter at the source,
a whole transition from $q$ sending $q'$ down this edge, and private
labels with an accepting run from the prescribed state in the other
child subtree, so that exactly the indices in $I$ score on this step.
The visible labels are fixed throughout. The source letter and
transition must be chosen jointly for both children. No run below
$q'$ is required for this triple.

These relations are determined by $s$ alone. The assignment of the
exact relations to all edges is regular. For each triple, the choices
at the source are finite and the existence of the stated completion,
including which sets meet the other subtree, is an MSO test relativized
to that subtree. Require membership of the triple if and only if this
test succeeds for some source choice.

Multiply relations by composing at matching states and taking the
union of the index sets. This gives a finite monoid $\mathcal M$,
with identity $\{(q,\varnothing,q):q\in Q\}$. The product on $[u,v)$
describes precisely the corresponding choices on this whole interval,
recording for which indices at least one step scores. Indeed the
subtrees left to the side of successive steps are disjoint. In an
accepting run we can therefore replace the interval and all these
side subtrees by any realization with the same two endpoint states.
A branch entering a new side subtree has an accepting suffix there.
Every other branch keeps its old tail. The private labels may change
in this operation, but all edge relations remain the same.

\subsection{How to recognize an interval with many possible scores}

\heading{Returns.}
We recall the following form of the absorption calculation
\eqref{w:absorption} in Appendix~\ref{app:word}. Color the nonroot
cuts of each path, using finitely many ordered colors and a
deterministic finite computation on the edge relations up to the
cut. For each color $c$, group its occurrences by separating them
whenever a strictly smaller color intervenes. A \emph{return} is
the interval between successive occurrences in one group. Within
a group the product on any nonempty string of consecutive returns
is the product on its first return.

To see this directly, put $M=|\mathcal M|$ and give a product $x$ rank
$|\mathcal M x|$. Use the layers $M,\ldots,1$ of the appendix with
only the forced emissions. Feed each edge relation to layer $M$.
Layer $j$ appends its incoming token to its current block. If the
block product has rank below $j$, pass that product to layer $j-1$
and empty the block. Otherwise stop and color the cut by $(j,p)$,
where $p$ is the block product. Order the pairs lexicographically
with any fixed order on products. The incoming token has rank at
most $j$ and multiplication cannot increase rank on either side,
so $p$ has rank $j$. Layer one always stops if reached.

In a group of color $(j,p)$, layer $j$ never empties between cuts
of the group, since this would force a smaller stopping layer.
All higher layers are empty at those cuts. Each token passed down
is the product of its entire block. Thus the intervening tokens
at layer $j$ account for precisely the original edges of the
return, in order. Their product $x$ satisfies $px=p$ and has
rank at most $j$. Hence
$\mathcal M p\subseteq\mathcal M x$ with equality by rank, giving
$x=zp$ for some $z$. For any other return product $y$ in this group,
$xy=zpy=zp=x$, as required. There are at most $d=M^2$ colors.
Finite control can also report the product of each return at its
end, by accumulating products since the most recent cut of each
color and clearing the record on a smaller color.

\heading{Events and marks.}
For each triple $(c,q,i)$ report an event at the end of a return
of color $c$ if its product contains $(q,I,q)$ for some $I$ with
$i\in I$. Thus one can go from $q$ to $q$ and score for $i$.
This describes a possible replacement. The run under consideration
need not visit $q$ at both ends of that return. By absorption,
extending the return by any number of further returns in its group
leaves the product unchanged. The longer interval therefore also
admits a realization from $q$ to $q$ scoring for $i$.

Allow a separate mark on each event. On each branch number events
of each type from one, continuing across groups. For $a\ge1$ we
will use two properties of a marking.
\begin{itemize}
\item It is \emph{sparse} if successive marked events of the same
type have numbers differing by at least $a$.
\item It is \emph{dense} if every $a$ consecutive events of the same
type include a marked one.
\end{itemize}
Both requirements range over all types and all branches. Marking
the events numbered $a,2a,3a,\ldots$ of each type satisfies both.
This gives a single marking of the tree since the numbers depend
only on the path from the root.

Fix an accepting run, including the private labels. For index $i$
use the following test on an interval $[u,v)$.
\begin{enumerate}
\item The cuts $u<v$ are in one group of a color $c$ and the run
has the same state $q$ at both.
\item The first return from $u$ gives an event of type $(c,q,i)$.
Among all returns from $u$ to $v$, at least two give marked events
of this type.
\end{enumerate}
The test itself does not mention $a$.

\begin{lem}\label{cost:interval}
With sparse marks, a passing interval can be replaced at fixed
endpoint states to score at least $a$ times for $i$.
With dense marks, any finite interval containing no passing
subinterval for $i$ scores at most
\[
                         L=(2+2a|Q|)^d
\]
times for $i$ in the given run.
\end{lem}

\begin{proof}
With sparse marks, the two marked events guarantee at least $a$
events of this type between the cuts, counting the last return.
Split at the starts of all returns giving such events, marked or
unmarked. The first start is $u$. Each piece consists of one such
return followed by zero or more returns in the group. Realize a
scoring path from $q$ to $q$ on each piece and concatenate them.

With dense marks, argue by induction on the number $k$ of distinct
colors at interior cuts, with bound $(2+2a|Q|)^k$. For $k=0$ there
is at most one step. Otherwise split at all interior cuts of the
least interior color $c$. Apart from the two end pieces, the pieces
are consecutive returns in one group.

For each $q$ list, in order, the returns among these pieces that
start in run state $q$ and score for $i$. Each listed return except
the last gives an event of type $(c,q,i)$. Indeed from its start
to the next listed start the actual run goes from $q$ to $q$ and
scores. By absorption the product on this stretch is already the
product of the first return. The event need not use the actual state
at the end of that first return. It records a possible
replacement. If the list had at least $2a+1$ entries,
the interval from its first start to its last start would contain
at least $2a$ events of this type. Density gives two marked ones,
and the interval passes the test. Thus at most $2a|Q|$ returns
score. Each piece, including either end piece, has at most $k-1$
interior colors, since $c$ no longer occurs in its interior. Summing
the induction bound over the contributing pieces proves the claim.
\end{proof}

\subsection{Witnessing all the large sets together}

Consider the following condition on the visible tree with its marks.
There exist private labels, an accepting run of $A$ and $r$ branches,
one per index, each with a finite interval passing the test for that
index. We require two additional properties.
\begin{itemize}
\item The intervals have pairwise disjoint sets of step sources.
\item No such source is a fork of the selected branches, that is,
a node where two of them continue in different directions.
\end{itemize}
Branches may coincide. Two successive intervals may share a boundary
cut. The test compares no depths on different branches.
Call this condition $W$. It is regular.
The edge relations, colors and events can be checked as above.
The run, branches and endpoints can all be quantified in MSO.
Along a branch, membership in the same group requires equal colors
with no smaller intervening color, and a return additionally excludes
intervening occurrences of that color. The two extra properties only
test incidence of nodes and edges.

\heading{From $W$ to a counterexample.}
Suppose the marks are sparse. Perform the replacements of
Lemma~\ref{cost:interval} on all the selected intervals. At any
replaced step the side subtree misses every selected branch,
by the fork condition. These side subtrees are pairwise disjoint,
since the sources are distinct and lie on the selected branches.
Thus none of the replacements changes the labels or transitions
chosen by another. At an endpoint shared by successive intervals,
both agree with the old run state. The new run accepts, as there
are only finitely many replacements and each new side subtree
has an accepting run. For each $i$, the $a$ scoring steps on its
own interval supply at least $a$ elements of $V_i$ in the resulting
assignment. We have one counterexample to \eqref{cost:clause} at
$b=a-1$.

\heading{From a counterexample to $W$.}
Suppose the marks are dense. Put $H=r(L+1)$ and suppose there is
a counterexample at $b=2^{rH}-1$. Keep its labels and run.
By \eqref{cost:pathscore} choose for each $i$ a branch scoring at
least $rH$ times for $i$.

Give these branches disjoint stretches of depths as follows.
Start at depth zero. Stop at the first depth where one of the
remaining branches has accumulated $H$ scores for its own index
since the start of this stretch. Give it this stretch and remove
it from consideration, breaking ties arbitrarily. Start the next
stretch at the stopping depth. Each stretch uses at most $H$
scores of every remaining branch, so all $r$ stretches exist.
On each assigned stretch delete the steps out of forks of the
original $r$ branches. There are at most $r-1$ such steps on a
branch, since at each fork at least one other branch leaves it
forever. The remaining at most $r$ pieces have at least
$H-(r-1)=rL+1$ scores in total. One piece therefore contains
a passing interval by Lemma~\ref{cost:interval}. These intervals
witness $W$. Comparing depths on different branches served only
to choose the intervals in the proof. The regular test for $W$
uses neither equal depths nor a common ordering of cuts on
different branches.

\begin{proof}[Proof of Proposition~\ref{cost:last}]
For \eqref{cost:clause} guess a marking and require that marks occur
only on events and that $W$ fails. Use an ordinary parity automaton
for these conditions. On each edge, for each event type, increment
its own $B$ counter at an unmarked event, reset it at a marked event,
and hold it otherwise. Events and marks can be stored at their target
nodes and guessed when choosing both child states. The regular test
checks all guesses. Thus this is a nondeterministic $B$ machine.

If the clause holds at $b$, marking every $(b+1)$st event of each
type precludes $W$ by sparsity and gives peak at most $b$.
Conversely an accepting run of peak at most $b$ has dense marks for
$a=b+1$, since $b+1$ consecutive unmarked events of a type would
overflow its counter. Failure of $W$ implies that the clause holds
at $2^{rH}-1$ for this $a$.

Take the product for the finitely many clauses, using disjoint
counters and a deterministic parity monitor for the conjunction
of the branch conditions, as in Section~\ref{sec:finite}. At each
cap an accepting product run exists precisely when each factor
has one. Use the maximum of the resulting corrections and the
identity, which also handles an empty conjunction.
\end{proof}

\subsection{Finiteness at some input}

The outer existential block of \eqref{cost:sentence} will leave
us a choice of one input for an $S$ machine. The following test
uses the deactivation game of Section~\ref{sec:finite} twice,
first on a tree and then on a finite generator of that tree.

\begin{lem}\label{cost:some}
Given a nondeterministic $S$ tree machine of cost $V$, it is
decidable whether $V(X)<\infty$ for some input $X$.
\end{lem}

\begin{proof}
Fix $X$. Eve chooses an initial state and then whole transitions
on the given letters. All counters start active. Eve can offer a
transition only if every counter checked in either direction is
inactive. Adam chooses a direction and may deactivate any subset
of the active counters incremented on that edge. Resets, including
checks with reset, reactivate. Eve loses if she has no choice.
She wins an infinite play if parity holds or some counter is
incremented infinitely often while active and reset only finitely
often.

Let $D$ be the set of inputs where Adam wins. This language is
effectively regular. Use the finite Muller monitor of
Section~\ref{sec:finite} and positional determinacy in the resulting
parity game. At each address guess Adam's answers for all states,
activity sets, monitor states and legal offers. Require legal
answers and exclude every infinite compatible play winning for
Eve from any initial state. Such a play can be described in MSO
by one branch carrying the finite data of its rounds. This check
also handles absence of initial states or offers, since either
failure loses for Eve.

For every regular $X$,
\[
                     X\in D\quad\Longleftrightarrow\quad V(X)<\infty.
\]
Use the generator of $X$ as a singleton guard. It forces the
letters and successor states and has constant even priority.
The finite game of Section~\ref{sec:finite} then has the same plays.
Strategies transfer both ways since histories retain the directions,
which determine the generator state. By the proof of
Lemma~\ref{finite}, Eve wins from some initial state exactly when
$X$ admits arbitrarily high runs.

In fact $D$ is the least regular language containing
$\{V<\infty\}$. Each $L_b=\{V\le b\}$ is regular. To recognize
its complement, saturate counters at $b+1$ and allow checks
only at saturation, thus testing for a run above $b$.
Now $L_b\setminus D$ is regular with no regular tree, hence
empty by the regular basis theorem. So $\{V<\infty\}\subseteq D$.
If a regular $R$ contains $\{V<\infty\}$, then $D\setminus R$
likewise has no regular tree and is empty. Taking $R=\varnothing$
proves that an emptiness test on $D$ suffices.
\end{proof}

\heading{Why containment can be strict.}
Take a $B$ machine incrementing on one and resetting on zero,
with trivial parity, and convert it by Theorem~\ref{cost:bs}.
On regular trees the cost is finite exactly when every branch
sees infinitely many zeros. A block of ones longer than the
generator size would contain a repeatable loop. By the regular
basis theorem this branch condition therefore defines $D$. Yet
the tree with level labels $01\,011\,0111\,\cdots$ belongs to $D$
and has infinite cost.

\heading{Limitedness.}
Do the \emph{finite} values have a common bound? Equivalently,
do the $L_b$ stabilize? Since each $L_b$ is regular,
$\{V<\infty\}\subseteq L_b$ exactly when $D\subseteq L_b$.
Apply Lemma~\ref{finite} with guard $D$, or with the whole space
for uniform boundedness on all inputs. Both tests transfer to
$B$ by equivalence. This decides limitedness and uniform
universality for distance-parity automata~\cite[Section~2]{CL}.
Their nested actions are simultaneous increments, resets and
holds applied on both edges out of each state.

\begin{proof}[Proof of Theorem~\ref{cost:boundary}]
By positivity, satisfaction at $b$ means that the cost is at most
$b$. The cost of \eqref{cost:sentence} is therefore
\[
           \inf_X\ \sup_Y\ \inf_Z C(X,Y,Z).
\]
Here a finite infimum is attained, and a supremum is at most $b$
exactly when every term is at most $b$. Both implications of a
uniform correction, as in Proposition~\ref{cost:last}, persist
under either operation by these same facts.

Replace $C$ by the $B$ machine of that proposition. Guess $Z$ as
part of its whole transition at each node, taking the infimum over
$Z$. By Theorem~\ref{cost:bs} we obtain a
nondeterministic $S$ machine up to uniform correction. Now guess
$Y$ in its transitions, taking the supremum over $Y$. In both
guesses one run fixes one letter per address before sending states
to the children, so the resulting runs are precisely runs with
a common assignment of the guessed labels. Let $A(X)=\sup_Y\inf_Z C(X,Y,Z)$ and write
$V(X)$ for the resulting $S$ cost. With $f$ from
Proposition~\ref{cost:last} and $p,q$ from Theorem~\ref{cost:bs}
we have
\[
  A(X)\le b\ \Longrightarrow\ V(X)\le p(b),\qquad
  V(X)\le k\ \Longrightarrow\ A(X)\le f(q(k)).
\]
Indeed in the second implication, for each $Y$ the $B$ machine
after guessing $Z$ has cost at most $q(k)$. Some $Z$ attains
this bound or better, giving $C(X,Y,Z)\le f(q(k))$.

Thus the sentence has finite value exactly when $V$ is finite
somewhere. Apply Lemma~\ref{cost:some}. On a positive instance
choose a regular tree $X$ in its defense language. The bound $k$
from Lemma~\ref{finite} for the singleton guard gives $V(X)\le k$,
so $f(q(k))$ suffices in \eqref{cost:sentence}.

Both alternating orders of three blocks, and every shorter order,
are included by taking empty blocks. The opposite four-block order
$\forall^*\exists^*\forall^*\exists^*$ is $\Sigma^0_1$-hard by
Theorem~\ref{cost:hard}. Every alternating order with at least
five blocks contains this order in four consecutive blocks, so
the same reduction applies after inserting vacuous quantifiers.
For all these orders, testing successive fixed thresholds by
ordinary MSO gives the recursively enumerable upper bound.
\end{proof}
\section{What changes under one existential projection?}\label{cost:projection}

An $S$ tree machine can guess a letter at each address. Such a
guess takes a supremum over labelings, since the machine takes
a supremum over its runs. What happens if we ask for an infimum
instead? We show that even a fixed machine of finite value on
every input then gives rise to an undecidable problem.

\begin{thm}\label{cost:project}
There is a fixed nondeterministic $S$-\Bu{} tree machine $S(t,X)$,
where $X$ is one set of nodes, with finite value on every pair,
such that it is $\Sigma^0_1$-complete, given a deterministic safety
condition $D$, to decide
\[
           \exists b\ \forall t\in D\ \exists X
                    \quad S(t,X)\le b.
\]
No nondeterministic $S$-parity tree machine is equivalent to
$V(t)=\inf_X S(t,X)$, even on regular trees.
\end{thm}

\begin{proof}
We first fix the decoration. For any game of
Section~\ref{cost:tables} we claim that the value
on the joint input has an equivalent nondeterministic $S$-\Bu{}
tree machine. This is a special case of the conversion from
alternating $B$-co-\Bu{} to nondeterministic $S$-\Bu{} in
\cite[Appendix~A, Corollary~14]{CKLV}. We give a direct argument
to make the quantitative bounds explicit.

Proposition~\ref{cost:exact} gives precisely \eqref{eq:sandwich}
with $f(h)=h$ for the private game value, using the plain tables.
A $B$ word machine starts in the prescribed state at the root.
It can guess each private move, look up the reply prescribed by
the table, check agreement with the branch direction and
charge every payment. Use a partial machine. A missing move or a reply in the wrong
direction supplies no transition. An empty offer gives a skip into
an idle sink with skip loops. Give resets priority one and all
other edges priority zero, including the sink loops. Hence a cheap play exists exactly
when some branch admits a run at the given cap. No declarations
are needed since the word machine checks every increment itself.

We can use a \Bu{} condition for the $S$ word machine in
Lemma~\ref{word} because every accepting $B$-run of bounded
peak eventually takes only skips.
Indeed it makes finitely many resets, and after the last reset
only finitely many payments are possible. Conversely any infinite
suffix of skips satisfies parity, including at the idle sink.

Keep the entire construction of Appendix~\ref{app:word} except
for the parity test. At each cut let $R$ be the set of states
reachable from initial states by profiles in the chronological
product $P$ of the unfinished blocks. Initially $P$ is the identity.
We use two facts that need no acceptance assumption.
\begin{itemize}
\item In any computation with all checks so far above $\kappa(h)$,
$R$ contains the endpoint of every initial $B$-path of peak at most
$h$. Section~\ref{w:preserve} preserves its profile in each token
using only the checks up to this cut.
\item Under the causal rule for $k$, every state in $R$ is reached
by an initial $B$-path of peak at most $MU$. Indeed each of the
at most $M$ blocks has realization bound $U$ by
Section~\ref{w:realize}.
\end{itemize}
Track a set of states, initially $R$. On each letter take all
successors of the tracked set by skips alone, using the original
$B$ transitions on this letter. If the result is
empty, report a \Bu{} visit and replace the set by $R$ at the
new cut. Otherwise keep the result. This additional finite control
requires no counter tests.

Suppose there is a $B$-run at peak at most $h$ satisfying parity,
and consider any computation of the new machine with all checks
above $\kappa(h)$. By the first fact, a \Bu{} visit on the
final skip suffix loads the actual state of the run. It survives
all subsequent updates along that suffix.
There cannot be infinitely many visits. Conversely, use the causal
rule of Appendix~\ref{app:word} at $k$. If visits cease, from
the last loading of $R$, counting initialization, there are
paths of skips of arbitrary length. Finite branching gives an
infinite one from some $q\in R$. By the second fact we can
prepend a path to $q$ of peak at most $MU\le D_{\rm w}(k)$
by~\eqref{w:bound}.
Thus the word belongs to $L_{D_{\rm w}(k)}$. This proves both
implications of Lemma~\ref{word} with the same corrections.
Proposition~\ref{lift} preserves the \Bu{} condition on every
branch and proves the claim.

\heading{A finite cost on all pairs.}
We give a local implementation to which the same argument applies
on arbitrary inputs. It uses only one counter and the same parity
test. Let $X$ first be a decoration over a finite alphabet.
Include the instruction records of Corollary~\ref{cost:five}.
In the game option check the root locally. Give High one
offer containing the two original outcomes and a skip to a
checking state in each child. Each checker has one move offering
skips to both children, or no move if the local check fails.
The decoration can include expected child labels, to be verified
at the children. High can thus expose an error at any address,
even outside the game routes. A legal decoration on a guarded
tree extends to records passing all checks and these checks add
only plays of skips.

Alternatively the decoration can select a guard violation at the root and
specify a path for it. Use private states disjoint from the game
and no return to the game. The following options have no payments.
A prohibited label or a missing required choice leaves Low with
no move.
\begin{itemize}
\item Search by resets for an actual error in the local shape,
succeeding there. This uses the state of the deterministic safety
test. An endless search loses.
\item Reset until an announced cut and then skip, forbidding
restarts, stops and padding from the cut onwards. On a correct
shape such a tail witnesses an infinite chain or infinitely many
rounds with only finitely many restarts. Conversely either failure
supplies such a path. If no cut occurs, the resets continue
forever.
\item To witness infinitely many unit Yes marks, give High the
choice of $w$ or $z$ in the chosen child of the initial node. All copies follow
the same path specified in $X$. At a unit Yes, $w$ offers skips
to both copies and $z$ terminates successfully. Elsewhere $w$
skips to itself and $z$ resets to itself. With infinitely many such
marks every infinite play stays in $w$. With only finitely many,
High can enter $z$ at the last one or start there if none occurs.
The initial node itself is not a mark on a correct shape.
\end{itemize}
Consequently minimization over the decoration gives zero off the
guard and preserves the game value on the guard.

Finally give Low two additional private moves at the root for
\emph{every} decoration. Low can pay the first length or claim
that the first chain is infinite. Follow the initial chain, paying at every position
and winning at its end in the first case, skipping throughout
and losing at its end in the second. Both scans follow child
zero from the root through the first round and along its chain.
If an unexpected node kind occurs, both succeed immediately.
An end node at a position boundary is an expected kind. Low knows
the input, so one of these two scans wins at a finite bound.
On the guard their minimum is exactly the first length, which
already bounds $H_*$. Thus the extra moves preserve the infimum
over decorations. The resulting private value
$F(t,X)$ is finite everywhere and
\[
                          \inf_X F(t,X)=H_*(t).
\]

The claim gives a nondeterministic $S$-\Bu{} machine of cost
$S_0$ with
\[
  F(t,X)\le h\ \Longrightarrow\ S_0(t,X)\le\kappa(h),
  \qquad
  S_0(t,X)\le k\ \Longrightarrow\ F(t,X)\le D_{\rm w}(k).
\]
Here $D_{\rm w}$ is the word bound of Lemma~\ref{word}.
In particular $S_0$ is finite on every pair.

\heading{Encoding the decoration.}
Reduce the decoration to one set by the equal-length suffix
coding of Corollary~\ref{cost:five}, with a total decoding.
The machine guesses the decoded bits at each address and passes
the required checks down the specified suffixes. The suffixes
have bounded length, so only finitely many checks are pending
at once on a branch. A failed check forbids the transition.
Every accepting run uses exactly the decoded decoration, and the
true guesses extend every accepting run on that decoration.
This preserves the value and the \Bu{} condition.

\heading{The projected cost.}
The two uniform corrections survive the infimum, since a finite
infimum is attained and every decoration has a code. Thus $V$
is equivalent to $H_*$. This proves hardness. For the upper bound,
the language $S(t,X)>b$ is regular by truncating counters at $b+1$
and requiring every check to read this saturated value. Complement,
project out $X$ and test inclusion of the domain. Enumerate $b$.

\heading{Why regular inputs suffice.}
For costs with regular sublevel sets, domination on regular trees
implies domination on all trees with the same bounds. Indeed for
fixed $b,c$ the trees with $G\le b$ and $F>c$ form a regular
language, so if nonempty it contains a regular tree. This applies
to $B$ and $S$ costs by truncation, and to $V$ by the projection
just used.

Thus an $S$ representative for $V$ even just on regular trees
would be equivalent to $V$ on all inputs. Fixing this machine in
Lemma~\ref{finite} would decide uniform boundedness of $V$ on
the supplied safety domain, contradicting hardness. No effective
construction of the hypothetical representative is required.
\end{proof}

\begin{cor}\label{cost:strict}
Up to equivalence the nondeterministic $B$-parity costs form a
proper subclass of the nondeterministic $S$-parity costs. The
separation holds even on regular trees, with an everywhere
finite separating cost of a nondeterministic $S$-\Bu{} machine.
\end{cor}
\begin{proof}
Theorem~\ref{cost:bs} gives the inclusion. Suppose the joint cost
$S$ of Theorem~\ref{cost:project} had a nondeterministic $B$
representative even just on regular pairs. By the same sublevel
argument it would work on all pairs. Guess the bit of $X$ with
the whole transition at each node. A run has just one history at
each address, so this takes an infimum. Applying Theorem~\ref{cost:bs}
again would give the impossible $S$ representative of $V$.
\end{proof}

This refutes Conjecture~9.2 of \cite{HDR} even with effectiveness
dropped. In fact the private value $F$ above, before coding the
decoration, already separates alternating $B$-co-\Bu{} with one
counter from nondeterministic $B$-parity with arbitrarily many.
Give resets priority one and all other edges priority zero.
If $F$ had a nondeterministic $B$ representative, guessing the
decoration would represent $H_*$, which is equivalent to $V$.

\heading{What the prefixes express on free inputs.}
Allow the number of free sets to vary. The identities below hold
at every finite arity. Each strict inclusion has a witness at some
finite arity. Encode finite alphabets by bits, fixing a code for
each letter.
Write $[\pi]$ for costs up to equivalence with prefix $\pi$ and
matrices as in Theorem~\ref{cost:boundary}, allowing size tests
also on free sets. For the nondeterministic parity cost classes
$\mathcal B,\mathcal S$ we have
\[
 \mathcal B=[\exists^*\forall^*]
   \ \subsetneq\ \mathcal S=[\forall^*\exists^*]
   =[\forall^*\exists^*\forall^*]
   \ \subsetneq\ [\exists^*\forall^*\exists^*]
   =[\exists^*\forall^*\exists^*\forall^*].
\]
Indeed Proposition~\ref{cost:last} followed by guessing the
existential block gives $[\exists^*\forall^*]\subseteq\mathcal B$.
The construction of Section~\ref{cost:prefix} up to the test for
finiteness gives $[\forall^*\exists^*\forall^*]\subseteq\mathcal S$.

Conversely, for a $B$ machine ask for an accepting run such that
every set of increments of one counter along a finite path segment
without a reset of that counter has size at most $b$.
For $S$ require each accepting run to have a check for which some
set of size at most $b$ records exactly the increments. Count on
the path from the root, strictly before the checked edge and after
the last preceding reset of that counter, if any.

Encode the run, including the initial state and whole transitions,
by a tuple of sets and each increment by its target node. Use
acceptance as a conjunct for $B$ and as an antecedent for $S$,
so an invalid run code imposes no obligation in the latter case.
The counter, path and endpoints can be chosen inside ordinary MSO.
These are exact sublevel tests. In particular an accepting run
with no checks defeats the $S$ test for every $b$. This proves
the first two class identities since empty blocks are allowed.

Prefixing the two descriptions of $\mathcal S$ by an existential
block takes the same infimum up to equivalence. This gives the last
equality. The two strict inclusions are Corollary~\ref{cost:strict}
and Theorem~\ref{cost:project}, respectively.

\heading{Limitedness with free inputs.}
Limitedness is decidable for $\forall^*\exists^*\forall^*$
by Section~\ref{cost:prefix} and $\Sigma^0_1$-complete for
$\exists^*\forall^*\exists^*$. Hardness holds even for everywhere
finite costs. Leave $t$ free in Theorem~\ref{cost:hard}, giving the
cost zero outside the supplied safety domain.

For the upper bound write the cost up to equivalence as
$F(t)=\inf_X S(t,X)$ by the effective translations above.
Let $\pi$ forget $X$. Then $\{F<\infty\}=\pi\{S<\infty\}$.
Compute the least regular superset $D$ of $\{S<\infty\}$ as in
Lemma~\ref{cost:some}. Its projection $\pi D$ is the least regular
superset of $\{F<\infty\}$. Indeed if $R$ is any regular language
containing $\{F<\infty\}$, its inverse image $\pi^{-1}R$ is regular
and contains $\{S<\infty\}$, hence contains $D$. It thus suffices
to test successive $b$ for $\pi D\subseteq\pi\{S\le b\}$, a regular
inclusion at each step, since $\pi\{S\le b\}=\{F\le b\}$.


\section{Scope and further questions}\label{sec:scope}

\subsection{Formal verification}\label{sec:lean}

We use Lean 4.37.1 and its standard library. See \texttt{Check.lean}
and \texttt{CostCheck.lean} for axiom dependencies.
\texttt{Index/Statement.lean} uses numbered states and letters,
whole runs and intervals $[a,a+w]$.

\heading{Decision and synthesis.}
\texttt{Tables.lean} implements Theorem~\ref{sep} even for overlapping
languages. Failure rules out all table sizes. For $n$ input states,
\texttt{Minimal.lean} implements Corollary~\ref{index} by trying
$a=0,1$ and $w\le 2n+1$. The proofs include guidable
complementation, word conversion and the finite game solver.

\texttt{Separation.lean} gives the product bound of
Proposition~\ref{guide} even for nonregular $X$. For regular $X$,
\texttt{Cost/SepSentence.lean} proves the three-block translation
at each cap. From the tables and interval, \texttt{Cost/SepReduction.lean}
builds the sentence, decides it and on success synthesizes a
separator at the least sufficient cap for this source.

\heading{Numerical bounds.}
For Theorem~\ref{sim}, \texttt{Assembly.lean} uses $m,f$ of Theorem~\ref{sim:sharp},
including unused colors in the source palette $0,\ldots,c-1$.
\texttt{FreshPath.lean} proves the single-rank Lemma~\ref{routing}
by a last-contact argument. For Lemma~\ref{cost:route},
\texttt{Cost/Routing.lean} uses ranks at $0,2,\ldots,2t-2$.
\texttt{Cost/Multi.lean} uses the full palette $0,\ldots,2t-1$,
$t\ge1$. Padding can increase the bounds. For $\{1,2\}$ this gives
$t=2$ instead of $t=1$.

In $\kappa(h)=2s(h+1)^c$ of Lemma~\ref{word}, $s,c$ count state
and counter list entries after splitting parallel transitions with
different effects. For $M$ matrices over priorities from zero to
the maximum over all triples, even disabled ones, Lean uses
\[
  D_{\rm L}(k)=3\left(\left(1+(k+4)^{M(M+1)}\right)^M-1\right)
\]
in place of~\eqref{w:bound}. Proposition~\ref{lift} is verified
in its applications. In Lemma~\ref{finite} the $S$ machine
has one start state. With $v$ round positions including activity
bits and $e$ entries in the list of position, move and reply
triples, the solver records sets of symbols and gives the cutoff
\[
                k_{\rm L}=v\,(2^e)^{2^e}\,2^e .
\]
Section~\ref{sec:finite} uses a different monitor on $r$ individual
event names, giving $v r!$. With $h=f(D_{\rm L}(k_{\rm L}))$
from Proposition~\ref{lift}, $q$ source states and palette size
$c$, \texttt{Direct.lean} returns on success exactly
\[
            4q^3(w+1)\bigl(4(h+1)+1\bigr)^{c(w+1)}
\]
states, including unreachable ones.

\heading{Common witnesses.}
For Theorem~\ref{miss}, \texttt{Witnesses.lean} returns a family of
generators on negative instances. At $k=\kappa(qn)$ the generator
has $C(k+1)^b$ vertices with pathwidth at most $(2b+1)C-1$ and
cycle rank at most $(b+1)C$ (\texttt{Limit/Graph.lean}). Here $C$
counts the full controller list and all $b^b$ assignments of counters
to positions, including unreachable ones. In the variant verified in
\texttt{Limit/Digits.lean}, an inactive counter counts as a reset
for selection. On reachable vertices only the selected counter
moves to the back, and only on a reset or wrap. The same suffix clearing rule applies.

\heading{Memory on binary trees.}
\texttt{Payment/Streams.lean} proves Theorem~\ref{negative}
on infinite plays with a charge check after each edge. In the example,
menu entries with the same endpoint give identical edges. The generator
sees only directions. Strategies see addresses and update on edges. \texttt{Payment/Charge.lean} proves the
general $N+1$ bound and exact value for $K\ge N\ge1$.
\texttt{Payment/FixedTwo.lean} proves the two-state transfer.

\heading{Turing machines.}
For index and separation, \texttt{PilotMachines.lean} verifies
deterministic multitape machines. On valid unary inputs they return
a decision bit or, for synthesis, zero on failure and one plus a
table code on success.
\texttt{PilotMinimal.lean} covers the list of minimal intervals.
The same model defines computability below.
Both candidate size and the search for regular counterexamples
are bounded. The time bounds for the direct algorithm and the lower bound in
Section~\ref{sec:complexity} remain informal.

\heading{Regular domains.}
In \texttt{Cost/}, \texttt{DomainDecision.lean} proves
Theorem~\ref{dom:table} and Proposition~\ref{dom:width}.
\texttt{DomainTables.lean} gives the decision and both constructions
on finite tables. The proof uses a direct pumping argument for the
hierarchy witnesses. \texttt{DomainCoding.lean} brings together the
word and tree constructions of Lemma~\ref{dom:code}.

\heading{Cost logic.}
In \texttt{Cost/}, \texttt{Table.lean} proves Proposition~\ref{cost:exact}
including simultaneous defense, with an extra bit for the preceding
reset. \texttt{GenericSentence.lean} verifies the scoped sentence of
Corollary~\ref{cost:blocks} with one size test at each cap.
\texttt{Convert.lean} proves both polynomial comparisons of
Theorem~\ref{cost:bs}. \texttt{Counter.lean} charges a change of position
directly against a geometric sum. For alternating automata in
disjunctive normal form, \texttt{Alternating.lean} includes a direct
proof of threshold duality and the one-counter separation.

\texttt{Width.lean} proves both game estimates and
\texttt{MachineComplete.lean} proves completeness for the numerical
families. \texttt{MachineTwoNames.lean} verifies Corollary~\ref{cost:five}
in first-order syntax. \texttt{SafetySentence.lean} fixes both matrices
and varies only the deterministic safety table, using a total surjective
decoder. The last block binds a path and $Z$. Since only $Z$ is counted,
the path quantifier can go inside $\theta$ in Theorem~\ref{cost:hard}.

At a given cap, \texttt{PilotSyntax.lean} compiles the entire formula
in prefix notation, including ordinary MSO subformulas, to a parity
automaton on the free sets. \texttt{PilotComplete.lean} and \texttt{PilotPair.lean}
prove the arithmetic classifications on codes of sentences and of
formula pairs with any common free arity. Malformed codes are excluded.

For Theorem~\ref{cost:boundary}, \texttt{BlockOrder.lean} allows
arbitrary block lengths including zero. Ordinary predicates use
singletons to bind individual nodes. In \texttt{PilotDecision.lean}
one multitape machine decides finite value, rejecting malformed codes
and sentences outside the positive order. It computes a sufficient
cap from the total token count alone. The bound uses a small regular
witness in the defense language of Lemma~\ref{cost:some} when
nonempty, then the joint bound for its singleton guard.

For Theorem~\ref{cost:project}, \texttt{PilotProjection.lean} proves
$\Sigma^0_1$-completeness on arbitrary deterministic safety tables
and verifies the two obstructions on regular inputs, giving
Corollary~\ref{cost:strict}. The reverse translations encode runs by
sets. See \texttt{PrefixClasses.lean} and \texttt{PrefixStrict.lean}
for the consequences on free inputs.

\texttt{Limited.lean} proves minimality of the regular superset
in Lemma~\ref{cost:some}. The limitedness results on formula codes
are in \texttt{LimitedDecision.lean} and \texttt{LimitedCodeComplete.lean}.
To test $b$ we ask whether some finite value exceeds $b$. This
uses a size bound on a positive-order sentence, since exceeding $b$
is an ordinary MSO test.

\subsection{Further questions}

Even for a \Bu{} target the gap between Proposition~\ref{cx:hard}
and Theorem~\ref{cx:time} is large. Can we avoid enumerating
all local response tables? How much memory is needed for simultaneous
spoiling with an arbitrary correction? In Lemma~\ref{cost:spoil},
how much of the order of the last resets must Adam remember?

Corollary~\ref{cost:five} uses five individual sets and a
first-order matrix over the two successors. Do four suffice?
The last two sets in our reduction describe a path of arbitrary
length and count just its payments since the last reset.

\clearpage
\appendix


\section{A quantitative word construction}\label{app:word}

We prove Lemma~\ref{word}. The qualitative conversion belongs to
Colcombet's theorem on history determinism over infinite
words~\cite[Theorem~7.35]{HDR}, stated there as unpublished.
See also Vanden Boom~\cite[Theorem~3.3]{VB} and, for hierarchical
$B$-automata over finite words, Colcombet and
Fijalkow~\cite[Theorem~15]{CF}. We give a direct proof of the direction
used here, for $B$-counters whose increments are checked immediately.

The $S$-machine will look for evidence of a bounded accepting $B$-run.
It records sets of possible paths through finite factors. When many
similar factors occur, it may check a counter and discard some paths.
We need two guarantees.
\begin{itemize}
\item If all checks are high enough, the paths of any given cheap run
survive. Recurring evidence of such a run makes the $S$-machine reject.
\item A causal rule can perform enough checks that every surviving path
description has a uniformly cheap realization. We can then assemble
recurring evidence into a single bounded accepting $B$-run.
\end{itemize}
The key to the parity test is an identity $xy=x$. It allows a short
factor already read to stand for a much longer one whose end is still
unknown. This is the absorption property of forward Ramseyan
splits~\cite[Theorem~6]{Split}. We derive the local form we need below.

\subsection{Profiles and returns}

Let $Q$ be the set of $s$ states of the $B$-machine, let $c$ be its
number of counters and let $d$ be the size of its priority palette
after adjoining zero. A \emph{profile} of a finite path records the
two endpoints, the maximum transition priority (zero on an empty
path), and one symbol per counter from the ordered set $0<I<R$.
The symbol is $R$ if there is a reset, $I$ if there is an increment
and no reset, and $0$ if the counter only holds. Profiles compose at
matching endpoints by taking maxima on the priority and on each
counter coordinate.

Take all formal profile tuples, including unrealized ones.
Their power set forms a monoid
$\mathcal M$ of size
\[
                       M=2^{s^2 d\,3^c}.
\]
Multiplication takes all possible compositions, and the identity
consists of the zero profiles of the empty paths at all states.
Associativity follows from associativity of maximum. Products are
monotone for inclusion. Assign to each letter the set of profiles of
its legal transitions. Their product over a word gives precisely all
profiles of legal paths reading the word, since the transitions have
no guards on counter values.

Call a loop profile \emph{good} if it has no $I$ coordinate.
Repeating a path with this profile leaves the profile unchanged.
Moreover, each counter either holds throughout or resets in every
copy. For an idempotent $e$ in $\mathcal M$ let $G(e)$ be the set of
good loops in $e$ and put
\[
                       e^\#=eG(e)e .
\]
Then $e^\#\subseteq e$ and $ee^\#=e^\#e=e^\#$. Also $e^\#$ is
idempotent. Indeed $(e^\#)^2\subseteq e^\#e=e^\#$, and in any
composition $agb$ with $a,b\in e$ and $g\in G(e)$ we can replace $g$
by four copies, writing the same profile as $(agg)(ggb)$ in
$(e^\#)^2$. Call $e$ \emph{stable} if $e^\#=e$.

We measure a product $x$ by its rank
$\rho(x)=|\mathcal M x|$, between $1$ and $M$. We have
\[
 \rho(xy)\le\min\{\rho(x),\rho(y)\},\qquad
 \rho(e^\#)<\rho(e)\quad\text{for unstable idempotents }e .
\]
The first inequality follows from
$\mathcal M xy=(\mathcal M x)y\subseteq\mathcal M y$.
For the second, $\mathcal M e^\#\subseteq\mathcal M e$.
Equality would give $e=z e^\#$ for some $z$, hence
$ee^\#=e$ by idempotence of $e^\#$, contradicting $ee^\#=e^\#\ne e$.

\heading{Returns at constant rank.}
Consider a sequence of elements of $\mathcal M$, called tokens.
Suppose each token has rank at most $r$ and each nonempty finite prefix has
product of rank $r$. Then every nonempty finite interval has product
of rank $r$ as well. Its rank is at most that of its first token and
at least that of the prefix ending at the interval's right boundary.

Color each cut after a nonempty prefix by its prefix product.
A \emph{return} to $p$ is the interval between consecutive cuts of
color $p$. If $x$ is its product, then $px=p$. Thus
$\mathcal M p\subseteq\mathcal M x$, with equality by the rank
calculation. In particular $x=zp$ for some $z$. For any other
return product $y$ at the same color we obtain
\begin{equation}\label{w:absorption}
                       xy=zpy=zp=x .
\end{equation}
This holds also for $y=x$, so every return product is idempotent.
A nonempty string of consecutive returns to $p$ has the product of
its first return.

\subsection{The machine and its parity test}

The machine has layers $M,M-1,\ldots,1$. Each letter provides its
profile set as a token to layer $M$. A layer $r$ receives tokens of
rank at most $r$. It collects them in a block until it emits a single
token for this block to layer $r-1$ and starts afresh. Each token
thus represents a nonempty factor of the original word. The machine
stores only finite information about the unfinished blocks, all of
which start empty.

Here is the rule at layer $r$ on appending an incoming token.
\begin{enumerate}
\item If the new block product has rank below $r$, emit it and
empty the block.
\item Otherwise the product has rank $r$. Use it as the color $p$
of the new cut, computing colors from the start of this block.
If this completes a return to $p$ with unstable product $x$, the
machine may emit $p x^\#$ and empty the block. This emission
checks the old value of the $S$-counter indexed by $(r,p,x)$ and
resets it. The emitted rank is less than $r$ by the strict rank
decrease above.
\item If there is no emission, keep the extended block. Increment
the counter for $(r,p,x)$ if the option in step~2 was available.
\end{enumerate}
Either kind of emission resets all remaining counters of this layer.
All counters without a command hold. The counter tested in step~2
therefore counts \emph{earlier} returns of product $x$ to $p$ in
this block. The ordinary product of the extended block is $px=p$,
so this emission only discards profiles. All nonempty prefixes of
an unfinished block have the required rank for~\eqref{w:absorption}.

On each letter the procedure stops at the first layer $r$ that
keeps its block. It must stop since layer~$1$ cannot emit. At this
point let $P$ be the product of all unfinished blocks, taken in order
$1,\ldots,r$ with empty blocks contributing the identity. These blocks
partition the input prefix in chronological order. Indeed, each
emission replaces a suffix of the tokens by one token, and every
layer above $r$ is now empty. In particular, whenever the stopping
layer completes a return, $P$ is the same at its two boundary cuts.
The smaller layers have been unchanged since the start of the return,
and the block at $r$ has the same color at both ends.

A \emph{signal} occurs if the stopping layer completes a return of
product $x$ and some $q\in Q$ satisfies both of the following tests.
\begin{itemize}
\item $P$ contains a profile from a $B$-initial state to $q$.
\item $G(x)$ contains a loop at $q$ of even maximum priority.
\end{itemize}
A signal thus records evidence for a bounded accepting run of the
original machine. This is why it receives an odd priority.
Output priority $2(M-r)+1$ on a signal and $2(M-r)$ otherwise.

\heading{Finite implementation.}
In each layer record the block product, an empty flag and, for each
color already seen, the product since its last cut. Multiply these
last products on the right by each incoming token. At a visit to a
seen color, its updated entry gives the return product. On any visit
start its entry anew at the identity. Clear all entries on emission.
This gives at most $[2M(M+1)^M]^M$ controls with a single initial
control. Each layer makes at most one binary choice per letter and
has a disjoint set of counters. Thus one transition with at most
$2^M$ possible choices per control and letter implements the whole
procedure, including simultaneous checks in different layers.
The transition table never consults counter values, and we need
only enumerate controls reachable by these rules. There are at
most $M^3$ counters and the maximum priority is at most $2M+1$.
Products, ranks, the operation $e\mapsto e^\#$ and the signal test
can all be tabulated in polynomial time in $M$ and the input table
size, by enumerating the sets and their profiles. Consequently the
construction takes time $2^{\mathrm{poly}(M)}\mathrm{poly}(n)$
for an input table of size $n$.

\heading{The layer deciding parity.}
In an infinite computation take the smallest $r$ at which the
procedure stops infinitely often. After some point it never stops
below $r$. Every subsequent arrival at $r$ stays there, since an
emission would force a stop below $r$. Thus one unfinished block
grows forever at this layer. Its cuts extend arbitrarily far along
the word. Between any two such cuts the tokens added at $r$ cover
the exact intervening factor, as the higher layers are empty at both
cuts. By the priority rule the $S$-run fails parity exactly when
signals occur infinitely often at this layer.

\subsection{Preserving a bounded run}\label{w:preserve}

Fix a $B$-run witnessing membership in $L_b$ and any legal $S$-run
on the same word with all checks strictly above
$\kappa(b)=2s(b+1)^c$. We first show that each token contains the exact
profile of the fixed run on the factor it represents. This holds for
letters and is preserved by ordinary multiplication.

Consider a checked emission at $(r,p,x)$. Including the current
return there have been $t$ returns of product $x$ to $p$ in this
block, with $t-1>\kappa(b)$. Cut the block just before each of these
returns. This gives a prefix of product $p$ and $t$ pieces of
product $x$, since the intervening returns to $p$ are absorbed
by~\eqref{w:absorption}. The last piece is the current return.

Among the $t-1$ internal boundaries between pieces, two have the
same $B$-state and the same vector of actual counter values, as
there are at most $s(b+1)^c$ possibilities. The intervening path
has a good loop profile. An increment without a reset would have
changed the corresponding value. By induction on token construction
and $x^2=x$, this loop profile belongs to $G(x)$. The nonempty groups
of pieces on its two sides likewise contribute profiles in $x$.
Including the prefix gives the original profile in $p x^\#$, proving
the assertion. In particular, the priority maximum is preserved.

At the layer deciding parity, some color $p$ occurs infinitely often
in the growing block. At its cuts record the state $q$ and counter
values of the $B$-run, together with the product $x$ of the \emph{next}
return to $p$. Some tuple occurs infinitely often. Let $a$ be the
greatest recurrent priority of the $B$-run, which is even. Choose two
occurrences of this tuple beyond all priorities greater than $a$
and with an occurrence of $a$ between them. The intervening product
is $x$ by~\eqref{w:absorption}. It contains the actual loop profile.
This profile has maximum priority $a$ and is good by equality of the
counter values.
At the first cut $P$ contains the actual prefix profile reaching $q$.

Consequently the machine signals already at the end of the first
return after that cut. Indeed the return product is $x$ and $P$ has
the same value there. Only the proof used the later cut. We can take
the first cut arbitrarily late, so signals recur and the $S$-run
rejects. This proves $L_b\cap H_{\kappa(b)}=\varnothing$.

\subsection{Resolving choices and realizing profiles}\label{w:realize}

Fix $k\in\N$. Take a checked emission whenever it is available and
the old counter exceeds $k$. A resolver can simulate the counters
from the prefix, truncating them at $k+1$, and make each choice on
seeing the current letter. All checks then exceed $k$. In any
unfinished block each unstable return type $(p,x)$ occurs at most
$k+1$ times, since the next occurrence would cause an emission.

The \emph{local cost} of a path is its peak with all counters started
at zero. It is the least bound on the number of increments of any
one counter on any interval without a reset of that counter.
Local costs add as upper bounds under concatenation, since a
reset-free interval splits at the join into two reset-free parts.
Say that a product on a given factor has \emph{bound} $h$ if every
profile in it is realized on that factor by a legal $B$-path of local
cost at most $h$. The endpoints are prescribed by the profile, with
no initial-state restriction. The empty factor with identity product
has bound zero.

We need a uniform bound for all finite intervals of a growing
block. Suppose that every token received by a layer has bound $h$.
The following three steps give such an estimate.

\heading{A repeated stable product.}
Take a nonempty finite list of factors, all with the same stable
product $x$ and bound $t$. Their concatenation has bound
$2t$. For one or two factors this follows by addition. Otherwise,
write any desired profile in $x=xG(x)x$ as $agb$. Realize $a$ on
the first factor, $b$ on the last and the same good loop profile
$g$ on each inner factor. Repeating $g$ preserves the profile.
For each counter, either every inner factor contains a reset, in
which case a reset-free interval meets at most two factors, or
every inner factor only holds, in which case only the two outer
factors can contribute increments.

\heading{Consecutive returns to one color.}
Consider consecutive returns to $p$ within an unfinished block.
If each has bound $t$ and there are at most $i$ distinct return
products among them, their concatenation has bound
\[
                 A_i(t)=t\sum_{\ell=1}^{i}(k+2)^\ell .
\]
For $i=0$ the sequence is empty. Otherwise, for a nonempty sequence,
let $x$ be its first return product. Split just before each further
occurrence of $x$. Each piece has product $x$ by~\eqref{w:absorption}
and consists of one return followed by a sequence omitting $x$.
By induction it has bound $t+A_{i-1}(t)$. If $x$ is stable, the
previous step suffices. If $x$ is unstable, there are at most $k+1$
pieces by the resolver rule. In either case the bound
$(k+2)(t+A_{i-1}(t))=A_i(t)$ follows.

\heading{Arbitrary intervals.}
Put
\[
                  C=2+\sum_{\ell=1}^M(k+2)^\ell .
\]
An interval of tokens with at most $j$ distinct colors on its
\emph{internal} cuts has bound $C^j h$. Colors here still refer to
the entire unfinished block. With no internal cuts there is at most
one token. Otherwise select any internal color $p$ and split at
every internal cut of that color. The two outside intervals and
each intervening return to $p$ have at most $j-1$ internal colors.
By induction each has bound $t=C^{j-1}h$. The preceding step gives
bound $A_M(t)$ for the middle sequence, possibly empty. Adding
the outer bounds gives $2t+A_M(t)=C^j h$.

In particular every such interval has bound $C^M h$. On emission
we concatenate a previous unfinished block and one new token, giving
bound $(1+C^M)h$. Any deletion of profiles preserves this bound.
Starting with bound one for letters and passing through $M$ layers,
we obtain the common bound
\[
                         U=(1+C^M)^M
\]
for all tokens and all finite intervals of unfinished blocks.

\subsection{From recurring signals to one run}

Suppose the resolved run fails parity. Infinitely many signals at
the deciding layer use the same color $p$, return product $x$,
state $q$ and good loop profile $g\in G(x)$ at $q$ with even
maximum $a$. Select the \emph{starts} of these returns in the one
block growing forever. At the first selected cut $P$ contains a
profile from an initial state to $q$, since $P$ agrees there with
its value at the signal. Realize this prefix by one path per
unfinished block, at total local cost at most $MU$.

Between successive selected cuts, the product is $x$ regardless of
the intervening returns to $p$. This entire interval lies in the
growing block. Thus we can realize $g$ on it at local cost at most
$U$, independently of the gap between signals. The resulting paths
join at $q$ and cover the whole suffix. Each counter either holds
throughout the suffix or resets in every interval. The local cost of
the suffix is therefore at most $2U$. Every interval sees $a$ and
no larger priority. The joined run witnesses membership in $L_{D_{\rm w}(k)}$
for
\begin{equation}\label{w:bound}
      D_{\rm w}(k)=(M+2)U
          =(M+2)\left(1+
               \left(2+\sum_{\ell=1}^{M}(k+2)^\ell\right)^M
                      \right)^M .
\end{equation}
Thus the same causal rule witnesses $H_k$ on every word outside
$L_{D_{\rm w}(k)}$, in particular on all of $H_{\kappa(D_{\rm w}(k))}$. The machine itself
is independent of the thresholds. For a fixed input machine both
corrections are polynomial, with $D_{\rm w}$ of degree $M^3$. Since
$C\le 3(k+2)^M$ by the geometric sum, we also have
$\log(D_{\rm w}(k)+1)=O(M^3\log(k+2))$. This proves Lemma~\ref{word}.

\clearpage

\section{Domains on which every regular sublanguage admits a given index}
\label{app:domains}

Fix a regular language $D$ of full binary trees. We ask for which
intervals $J$ every regular $L\subseteq D$ has a nondeterministic
automaton of index $J$. Such an automaton must reject every tree
outside $D$. Equivalently, we want to recognize $D\cap L(A)$ at
index $J$ for \emph{every} parity automaton $A$. For example, the
full space of bit trees has a one-state safety automaton, yet no
fixed interval works for all its regular sublanguages.

There are related index bounds for trees with few branches.
Idziaszek, Skrzypczak and Boja\'nczyk~\cite[Theorem~26]{domThin}
give index $[1,3]$ for regular languages of thin forests, recognized
among all forests. Lehtinen and Lhote~\cite[Theorems~23 and~25]{LL}
give \Bu{} and three-priority automata agreeing with a given
automaton on trees of bounded finite Cantor--Bendixson rank and
on thin trees, respectively, in their model of unranked unordered
trees. Here all inputs have the same full
binary shape. We will see how to read the relevant branching
restrictions from \emph{any} parity automaton for $D$.

\subsection{Two tests on transitions}

Let $P$ recognize $D$. Retain the productive states, those from
which some tree is accepted, and the transitions with both child
states productive. Restrict to states reachable from an initial
state by these transitions. Any finite path in the resulting graph can be
realized in an accepting run by attaching accepting trees at its
endpoint and all unused children.
These trees may be taken regular by the regular basis theorem.
In particular, for each retained state $q$ we have a fixed
\emph{access context}, a path from an initial state to a hole at
$q$, with fixed labels and regular side trees. Any tree accepted
from $q$ can fill that hole.

A state is \emph{variable} if it accepts at least two distinct trees.
Every other retained state accepts a single regular tree. Its children
in every retained transition are again singleton states, since one
could otherwise vary a child independently. These tests are effective.
For each productive state find one regular tree by nonemptiness and
test for another by excluding this singleton. Equality to a regular
tree is checked deterministically by following its generator, with
no transition on a wrong label.

In the graph of variable states, keep the child edges of each transition
separate, even if they lead to the same state. A \emph{return} from
$q$ is a nonempty walk back to $q$. Its maximum counts the initial
state and omits the final copy of $q$. Call it even if this maximum is
even. Consider a single transition at $q$ and two returns starting
with its two different child edges.
\begin{itemize}
\item They form a \emph{mixed return} if at least one is even.
\item They form a \emph{double even return} if both are even.
\end{itemize}
Thus the second pattern is a special case of the first. After the
first transition the walks are independent. In particular their even
maxima may differ. These tests use just finite reachability, tracking
the maximum along the walk.

\begin{thm}\label{dom:table}
For a regular domain $D$ and a nonempty finite priority interval $J$,
every regular sublanguage of $D$ admits index $J$ if and only if the
corresponding condition below holds. Intervals are identified up to
even translation.
\begin{center}\normalfont
\begin{tabular}{@{}ll@{}}
\toprule
Target $J$ & Condition on $D$ \\
\midrule
Odd singleton & $D$ is empty \\
Even singleton & $D$ is finite \\
$[0,1]$ & $D$ is at most countable \\
$[1,2]$ or $[0,2]$ & No pair with at least one even return \\
Any interval containing $[1,3]$ & No pair with two even returns \\
\bottomrule
\end{tabular}
\end{center}
All conditions are decidable. In the positive cases one can construct
an automaton of index $J$ for $D\cap L(A)$ given $A$. In the negative
cases one can construct a regular sublanguage of $D$ outside the
target class.
\end{thm}

The two return tests control how often a run can split. In the
absence of double even returns, at most one direction per
transition can recur on an accepting branch of variable states.
We can use priority $3$ to forbid infinitely many departures from
the chosen directions. In the absence of mixed returns, consider an entry
into a strongly connected component of variable states in an
accepting run. Among the descendants reached without leaving the
component only finitely many nodes have both children in it.
A \Bu{} automaton can guess a finite prefix covering these forks.

\heading{Examples.}
The first two steps in the table are witnessed by the singleton
consisting of the constant zero tree and the countably infinite
language of bit trees with at most one $1$. Allowing arbitrary bits
on the leftmost ray and only zeros elsewhere gives an uncountable
domain with no mixed return. A recognizer follows that ray and
checks the all-zero tree on each right child.

For the next step use a live letter and a stop symbol $z$ whose
descendants must all be $z$. Allow only finitely many right steps
on each infinite live path. Use two variable states recording the
incoming direction, with priorities $0$ for left and $1$ for right.
At a live node send these states to their respective children,
and at a stop check the all-$z$ padding. Starting in the left
state, the live transition has a mixed return, but neither state
has a double even return. Finally the full bit-tree space admits a
double even return already in its one-state presentation.

\heading{Treewidth.}
The last two conditions also have a description in terms of generators.
A tree decomposition consists of bags of vertices indexed by a finite tree.
Each vertex occurs in a nonempty connected set of bags, and the ends
of each edge occur together in some bag. The treewidth of a graph is
the minimum possible largest bag size minus one.
For a regular tree $t$ write $w(t)$ for the minimum treewidth of the
underlying undirected simple graph over all finite generators of $t$.

\begin{prop}\label{dom:width}
There is no double even return if and only if $w(t)$ is uniformly
bounded on the regular members $t$ of $D$. There is no mixed return
if and only if this bound exists and $D$ itself admits index $[1,2]$.
\end{prop}

We prove the theorem in stages and then prove
Proposition~\ref{dom:width}. Niwi\'nski~\cite{domCard} showed how to
compute the cardinality of a regular tree language. We give direct
tests for finiteness and countability that also yield the required
automata and counterexamples.

\subsection{Singleton intervals}

An odd singleton recognizes only the empty language. With an even
singleton the recognized language is closed in the product topology.
Indeed the pairs of trees and runs satisfying all local requirements
form a closed subset of a compact product of finite spaces, and
projection preserves compactness.

If $D$ is finite, one can list its members by repeatedly finding
a regular member and excluding its singleton until the remainder is
empty. Test each member with $A$ and take the finite union of the
successful equality tests. Conversely, if $D$ is infinite, compactness
gives an accumulation point. The set of such points is effectively
regular. A tree $t$ belongs to it if for every finite prefix-closed
set of nodes there exists $s\in D$ agreeing with $t$ there and
differing from it somewhere. This is a regular test by Boolean
operations and projection of extra labels for the set and for $s$.
Indeed a prefix-closed set is finite exactly when every branch
eventually leaves it, by K\"onig's lemma. A difference is witnessed
by a finite path to a mismatching letter. This also decides finiteness,
since finite sets have no accumulation point. Choose a regular
accumulation point $t$ by nonemptiness. Then $D\setminus\{t\}$ is
regular and fails to be closed, whether or not $t$ belongs to $D$.

\subsection{Encoding a word or tree by contexts}
\label{dom:contexts}

We record a common argument for the lower bounds. At each letter of
an infinite word we may insert a fixed context with one hole, and
at each node of a tree a context with two ordered holes, one for
each child. The context is chosen by the letter alone. A context
consists of finite paths to its holes with fixed labels along them
and fixed regular trees on the sides. The holes are at positive depth
and, for trees, incomparable. Their addresses may depend on the letter.
An optional access context is added once at the root. We omit it
when the access path is empty.

For trees we also allow a stop symbol $z$, with the convention that all
descendants of $z$ are labeled $z$. We call such inputs padded. A
stopped subtree is replaced by a single fixed regular tree, with no
further recursion.

\begin{lem}\label{dom:code}
Under such a map $e$, images of regular languages are effectively
regular. For any interval $J$ containing an even priority, inverse
images of languages of index $J$ effectively admit the same index
on words or trees, as appropriate. In the version with stops the
inverse image includes the requirement of correct padding.
\end{lem}

\begin{proof}
For the image, check the access context and start the simulation
at its hole. At each subsequent context root guess the input letter
and, unless it is a stop, one transition of the simulated automaton.
Check the context, passing the prescribed states to the corresponding
holes and checking the fixed side trees by equality. At a stop,
check the fixed output and require that the simulated state
accepts the all-$z$ tree. Such tests
on regular trees are finite parity games on a generator and the state
set. On an infinite sequence of contexts use the simulated priorities
at their roots and the least simulated priority at intermediate nodes.
Branches entering equality tests receive an even priority there.
Here and below, when a priority depends on a local choice, guess
the corresponding state copy on entry and verify the choice at that
node. At the root use the set of all such initial copies.
This checks precisely the existence of an accepted preimage.

For the inverse, take an automaton on the output. For each context
choose a run fragment from an entry state to the states at the holes.
Use whole transitions, including a common choice on every shared
part of the two paths. At each side tree require that the state sent
there accepts that tree. For each hole separately record the maximum
priority on the path from the entry up to but excluding that hole.
Use the same test on the access context to obtain the possible
initial states at the first letter. At a stop require acceptance of
the fixed output from the current state, then check padding below
it with an even priority.

The inverse automaton chooses one such fragment per letter and passes
the exit states to the next positions, each with its own recorded
maximum as an incoming priority. This uses only priorities from $J$,
with an arbitrary initial priority in $J$. Along an infinite sequence
of contexts the recurrent maximum of these records equals that of
the original path, since the finite nonempty segments partition its
tail. An accepting output run restricts to these choices. Conversely,
the fragments fit together at their endpoints, and the side tests and
stop tests supply accepting runs on every remaining subtree.
\end{proof}

If $e$ is injective, $e^{-1}(e(L))=L$. Thus for any $J$ containing
an even priority, a regular language outside the target class gives
a regular image outside that class. With stops we use injectivity
on all padded trees.

\subsection{Countability and co-\Bu{}}

For this step consider \emph{all} retained states of $P$, including
singleton states. At each state $q$ with an even return choose one
such return and attach regular accepting trees at its unused
children. Iterate this context forever at its hole to obtain a regular
tree $T_q$ accepted from $q$. The set $F$ of chosen trees is finite
and effective. Carayol, L\"oding and Serre~\cite[Lemma~23]{domCLS}
also use distinct trees admitting even returns to the same state
to witness uncountability, with minimum parity.

Write $H_F$ for the trees built from an arbitrary finite prefix by
attaching members of $F$ at its frontier. The prefix may be empty
and its frontier need not have constant depth. This is a countable
language. For \emph{any} parity automaton $B$ one can recognize
$H_F\cap L(B)$ by a co-\Bu{} automaton. Guess transitions of $B$
in the prefix with priority $1$. At a frontier node choose a tree
of $F$ accepted from the current state of $B$ and switch permanently
to its equality test with priority $0$. Acceptance makes every branch
leave the prefix, so the prefix is finite. The guessed transitions
then extend to an accepting run of $B$ by attaching the verified
runs at the frontier. Conversely, an accepting run on a tree of $H_F$
can be cut at just such a frontier.

We can therefore test $D\subseteq H_F$. If it holds, take $B$ for
$D\cap L(A)$ in the preceding construction. If it fails, choose a
regular $t\in D\setminus H_F$ and a regular accepting run of $P$
on it, obtained by positional play on the product of a generator
with $P$. There is a branch along which no rooted subtree belongs
to $F$. Otherwise the first such subtrees on all branches would
give a finite prefix by K\"onig's lemma. This branch can be chosen
ultimately periodic in the joint generator, since equality of
subtrees to members of $F$ can be tested at each vertex.

Choose a vertex recurring on the branch at its largest recurrent
priority. Two sufficiently late occurrences give an even return
at its state $q$. The subtree at that vertex equals the infinite
iteration of the context between the occurrences, since both
occurrences have the same generator vertex. It differs from $T_q$.
We now have two one-hole contexts at $q$ with even maxima and
distinct infinite iterations. Choose an address at which the two
iterations differ. Replace each context by a finite power of itself
so that its hole is deeper than this address. Every completion now
reveals which context was used, by the label at that address alone.

Use these contexts to encode binary infinite words after the access
context for $q$. The first differing bit distinguishes the outputs,
even when the two hole depths differ. Every output lies in $D$.
A branch either leaves the coding path for an accepting side tree
or traverses infinitely many segments with even maxima. In particular
$D$ is uncountable.

Finally, take the image of the word language of infinitely many ones.
This language is regular and has no nondeterministic co-\Bu{}
word automaton. Indeed every such automaton recognizes an
$F_\sigma$ set, by bounding the last bad position and projecting
the compact sets of compatible input and run pairs for each bound.
Every closed subset of the words with infinitely many ones has
empty interior, and the complement of that language is countable.
An $F_\sigma$ presentation would contradict the Baire category
theorem. Lemma~\ref{dom:code} thus gives the required regular
sublanguage of $D$ outside co-\Bu{}.

\subsection{How to check parity along separate paths}

We next prove both positive assertions about returns. We will
simulate a run of $P$ together with one of $A$, choosing a pair
of transitions on the same input letter at every variable state
of $P$. At a singleton state with tree $T$, require that the
current state of $A$ accepts $T$ and use the equality test for $T$
with priority $2$. This allows both runs to be completed on that
subtree. It remains to check the branches staying in variable states.

On a single path, the two parity conditions can be checked together
by a nondeterministic \Bu{} word automaton. It may wait, then guess
two even recurrent maxima and forbid larger priorities in the respective
sequences from then on. It waits alternately for the two guessed
values, recording a hit on completion of each pair. Hits have
priority $2$ and all other steps have priority $1$. A hit can be recorded
in the next state. On a finite path the automaton may simply wait
throughout. The point of both constructions below is to let these
guesses be made independently on disjoint paths.

The following observation applies to any accepting run of $P$.
If a particular transition and choice of direction recur infinitely
often on a branch of variable states, that edge starts an even
return. Indeed, start at a late occurrence after all priorities
above the recurrent maximum have disappeared. Follow the branch
through that maximum to a subsequent occurrence of the transition.

\heading{No double even return.}
Mark one child of each transition at a variable state, choosing the
child that starts an even return whenever one exists. There is at
most one such child. By the observation, every branch remaining
in variable states in an accepting run eventually takes only marked
edges. Otherwise some unmarked choice would recur infinitely often.

Run the word automaton along the marked edges, starting afresh
at every unmarked child. Assign priority $3$ on entry by an unmarked
edge into a variable state, overriding the ordinary word priority
there. The incoming edge is remembered by a flag. An accepting pair
of runs yields an accepting computation because the maximal paths
of marked edges are disjoint. On each infinite such path the two
parities hold, so the word automaton can accept. On finite ones it
can wait. Conversely, an accepting
branch that remains in variable states sees only finitely many $3$'s,
so its final word computation certifies both parities. This gives
index $[1,3]$.

\heading{No mixed return.}
Consider the strongly connected components of the graph of variable
states. From an entry into a component $C$ follow all descendants
that stay in $C$. Call a node a fork if both children stay in $C$.
In an accepting run there are only finitely many forks below this
entry before leaving $C$. Indeed, given infinitely many forks,
follow the unique continuing child up to the first fork and choose
a child with infinitely many forks below it. Repetition produces
a branch through infinitely many forks. Some fork transition and
chosen direction recur infinitely often and hence start an even
return. The other child can also return through $C$, giving a
mixed return.

Upon entry into $C$ allow an initial phase of arbitrary paired
transitions with priority $1$. At any node the run can switch for
the rest of its stay in $C$ to the word check, now requiring at
most one child in $C$ at each step. Children leaving $C$ always
start their own computation. In an accepting pair of runs, choose
a finite prefix containing all forks of this entry. After it, the
remaining paths inside $C$ are disjoint, so they admit independent
word computations. Conversely, an infinite branch of variable states
eventually stays in one component. To accept, it must leave the
initial phase there, and its final word computation must accept.
This gives index $[1,2]$, hence also $[0,2]$.

\subsection{What two returns can encode}

Suppose there is a mixed return at $q$. Its two walks give a context
$C$ with holes in state $q$ at incomparable addresses $u,v$.
The shared first transition supplies both child states. Fix regular
accepting trees on the sides, and name the paths so that the one
to $u$ has even maximum.

We can store a letter from any fixed finite alphabet in a regular
tree accepted from $q$. Indeed $q$ accepts two distinct regular trees.
Iterating $C$ to a finite depth and choosing independently between
the two trees at the final holes gives arbitrarily many distinct
regular trees accepted from $q$. Fix a different such tree $T_a$ for each
letter $a$, including the stop symbol if present.

Use a second copy of $C$ at the first hole of $C$. Writing $C[S,T]$
for substitution at $u,v$ in that order, the context for $a$ is
\[
                C\bigl[C[\,\Box_0,T_a\,],\,\Box_1\bigr].
\]
The two continuations are at $uu$ and $v$, and the letter can be
read at $uv$ by identifying its subtree. For a stop, use $T_z$ in
the same position and fill both continuations with fixed regular
trees accepted from $q$. Prepend the access context once. This code
is injective on all padded inputs, since the letter can be recovered
before descending to either child.

Every encoded tree lies in $D$ provided each infinite path avoiding
stops takes only finitely many right edges. In fact every output
branch that continues through infinitely many contexts eventually
uses only the path to $uu$, whose maximum is even. All other
branches enter fixed accepting trees. In the case of a double even
return both continuations have even maxima, so \emph{all} trees
over the chosen alphabet can be encoded in $D$.

\heading{The lower bound for $[0,2]$.}
For a mixed return we need a language satisfying the restriction
on right edges and still requiring more than index $[0,2]$.
Consider the deterministic automaton with initial state $h$ and
states $h,b,c$ of priorities $1,2,3$, respectively. From each of
these states use the transitions
\[
 \begin{array}{c|ccc}
      & \text{idle} & \text{tick} & z\\
 \hline
      h,b,c & (h,c) & (b,c) & (s,s).
 \end{array}
\]
State $s$ has priority $2$ and permits only $z$, sending $(s,s)$.
This enforces padding. On a path avoiding stops, every right edge
visits $c$, so only finitely many right edges are possible in an
accepted tree.

This automaton contains the productive pattern $P(1,3)$ of
Niwi\'nski and Walukiewicz~\cite[Section~3.4 and Theorem~3.1]{NW}.
Both junctions are $h$. The left edge on idle gives a loop of
maximum $1$ and also supplies the connecting path from one junction
to the other. Start two loops with the left and right edges of the
same tick transition, respectively. Return from $b$ or $c$ to $h$
by the left edge on idle and traverse the connecting loop. The
maxima are $2$ and $3$. All states are reachable and accept the
all-$z$ tree. The cited theorem excludes any nondeterministic
$[0,2]$-automaton for this language. Hence by Lemma~\ref{dom:code}
its image in $D$ excludes both $[0,2]$ and $[1,2]$.

\heading{Larger intervals.}
For a double even return we can use the strictness witnesses of
Niwi\'nski~\cite{domHierarchy}, as stated in
\cite[Theorem~2.1]{NW}. After even translation, for target $[0,k]$
take the language of trees over $\{0,\ldots,k\}$ on which every
branch has odd recurrent maximum. For target $[1,k]$ take trees
over $\{0,\ldots,k-1\}$ with even recurrent maximum on every branch.
In each case the indicated regular language lies outside the target
class. The use of exact index endpoints in the cited theorem is
immaterial, since unreachable states may be added. A single initial
state can use the union of the initial transitions with any allowed
root priority. Encoding these
trees without stops and applying Lemma~\ref{dom:code} finishes the
proof of Theorem~\ref{dom:table}.

\subsection{Minimum treewidth of generators}

\begin{proof}[Proof of Proposition~\ref{dom:width}]
Suppose first that there is no double even return. For a regular
$t\in D$, take a positional accepting strategy for $P$ on a
generator of $t$. This yields a finite graph of reachable pairs of
generator vertices and states, with both successors fixed at each
pair. All infinite paths from the root accept. Cut the graph at
singleton states, retaining only the variable part.

In a strongly connected component of this part, at most one edge
per vertex stays inside, counting directions separately. Otherwise
each of the two edges could be continued back to the vertex. Both
walks would have even maximum since each can be repeated forever.
Projecting to $P$ would give a double even return. Thus the cyclic
components are simple directed cycles. Make a separate copy of the
downstream graph at each exit from a component, in the acyclic
order of components, and attach private copies of fixed generators
for the singleton trees at the cuts. This preserves $t$ and gives
a tree of cycles, single vertices and fixed graphs, joined by
bridges. It has width at most the maximum of two and the sizes of
the fixed graphs. Indeed one can walk around a cycle keeping its first vertex and
the current pair of consecutive vertices in the bag.
A bridge can have its own two-element bag joining the two
decompositions at bags containing its endpoints.

Conversely, suppose there is a double even return. Apply the code
above to bit trees without stops. Regular inputs have regular
outputs by replacing each generator vertex by a finite graph
implementing its context. More importantly, \emph{any} generator
of the output yields one of the input. Begin at the vertex reached
through the access context. Follow the fixed paths $uu$ and $v$
as the new left and right edges, reading the bit from the tree at
$uv$. The two possible markers differ at a fixed finite address,
so this gives a well-defined labeling. Restrict to vertices reached
by the new edges.

Let $m=\max\{2|u|,|v|\}$. Enlarge every bag in a tree decomposition
of the original generator by adding all vertices reachable from its
members within $m$ steps, before restricting to the new vertex set.
The bag sizes grow by a factor at most $2^{m+1}-1$, and the enlarged
bags cover the new edges. For any vertex $x$, the bags now containing
$x$ form the union of the old occurrence subtrees of vertices reaching
$x$ within $m$ steps. Along each witnessing path all intermediate
vertices qualify as well. Consecutive occurrence subtrees intersect,
so this union is connected. Thus a common width bound on the regular
outputs would imply one on all regular bit trees.

Here is an explicit family ruling out that conclusion. For $n\ge 2$
take $n$ disjoint cycles indexed by $i=0,\ldots,n-1$, with cycle $i$
of length $n+i$. The vertices on that cycle have positions $k$
starting at zero. Left edges advance around the cycle and right
edges lead to position zero of cycle $k\bmod n$. Label a vertex
by $1$ exactly at position zero and start at $(0,0)$.

In any generator of the same tree, every reachable vertex has a
well-defined pair $(i,k)$. The labels on its left ray have least
period $n+i$, and the distance to the next $1$ determines $k$.
The two successors must therefore respect the same rules in every
generator. Discard unreachable vertices.
Contract each connected component induced by a single value of $i$
and discard loops and parallel edges. Every contracted vertex has
neighbors of all other indices. Indeed, following left edges for a
period stays in the component and visits every position, from which
the right edges reach all indices collectively. The resulting graph
has minimum degree at least $n-1$, hence treewidth at least $n-1$.
To see this last implication, prune leaf bags contained in their
neighbors in a tree decomposition. A vertex exclusive to a remaining
leaf bag has all its neighbors there, and the one-bag case is immediate.
Contraction cannot increase width, since the two occurrence subtrees
of adjacent vertices intersect and may be merged. This proves that
every generator of the given tree has width at least $n-1$.

It remains to identify the mixed return condition. Its absence
implies both the width bound and \Bu{} recognition of $D$ by
Theorem~\ref{dom:table} and the preceding argument. Conversely, if
both conclusions hold, take a \Bu{} automaton for $D$. In this
presentation any mixed return would give a double even return.
The even walk visits priority $2$, and the other walk can be
extended at the common state by that even walk. The width bound
forbids this. Applying Theorem~\ref{dom:table} first to the
\Bu{} presentation and then to $P$ proves the assertion.
\end{proof}

\clearpage

\section{The degree of the bound for factor games}\label{sec:spoiling}

The construction in Section~\ref{cost:routing} stores the bits of
the greedy monitors and the order in which the counters were last
reset. In a factor game one can avoid both. The additional freedom
we exploit is that Eve may change the target priority of an offer
without changing its replies.

\begin{thm}\label{sim:sharp}
In Theorem~\ref{sim} assume that the reply list of each move,
including identities and destinations, is independent of the
target label, as in Section~\ref{sec:game}.
Let $q\ge1$ be the number of states, $c\ge1$ the
size of the source palette, $d$ the number of odd source priorities
and $t$ the number of even target priorities. One can take
\begin{align*}
 n_i&=q(c+1)^i, & m&=1+\prod_{i=1}^{t} n_i(2^{n_i}-1),\\
 H&=\max(1,h), & K&=(4n_t+1)H+2,\qquad
 f(h)=\max(H,2K^d+2).
\end{align*}
\end{thm}

For $d,t\ge1$ this changes the degree in $H$ from $dt$ in
Section~\ref{cost:routing} to $d$. The constants can move in
either direction. For instance, with one state, source palette
$\{0,1\}$ and $J=[1,2]$, the earlier construction gives
$m=64$ and $f(h)=17H+1$. Here we get $m=22$ and $f(h)=26H+6$.

We prove Theorem~\ref{sim:sharp} by removing the greatest target priority
$s$. An odd $s$ helps Adam if it occurs infinitely often. An even $s$
helps Eve, so Adam must either force a numerical violation or arrange
that $s$ eventually disappears. In the latter case he must still
defeat the remaining priorities. The challenge is to do this after
merging histories that arrive at the same address.

Fix the input tree and $h$, and use $H,K,n_i$ from the theorem.
Write $b=f(h)$. We spoil the slightly larger bound $H$.
Throughout the induction we keep $H,K,b$ fixed. After removing $i$
even priorities, allow up to $n_i$ states and private memory of size
\[
                        \prod_{j=i+1}^t n_j(2^{n_j}-1).
\]
At this stage we allow the initial memory to depend on the starting
position. We seek one table spoiling $H$ at all positions where Eve
cannot win at $b$. We may restrict the game to positions and delete
individual replies, keeping the identity of every retained reply.
Deletions will be the same for all remaining target labels.
Such restrictions are finite extra annotations at the nodes. Inactive
states can be given no moves. In particular the induction applies on
an arbitrary annotated tree. The empty target interval gives the base
case, with no possible offers and one memory state.

\subsection{An odd greatest priority}

Let $U$ be the set of positions where Eve cannot win at $b$.
At every position of $U$, every move has a reply staying in $U$.
Otherwise Eve offers that move with label $s$. She succeeds at once
or continues with a winning strategy at the actual successor. No
counted factor can touch this first step since $s$ is odd and greatest.

In $U$ retain all moves, only the staying replies and only labels in
$J'=J\setminus\{s\}$. No position in $U$ admits a win at $b$ in
this smaller game. To see this, suppose Eve had such a strategy.
In the full game follow it up to the first reply leaving $U$.
If there is no exit the strategy suffices. Through the exiting step
the bound still holds, since a staying reply would have written
exactly the same pair. At the successor use a winning full-game
strategy at $b$, making just one change. On its first offer keep
the move but replace the target by $s$. Feed the actual reply to
the strategy as if its intended label had been played. This is legal
because replies are independent of the label. The changed step
separates the two portions for every factor test, and changing one
label leaves infinite parity unchanged. A successful stop adds no
pair. This would give a win from $U$, a contradiction.

Apply induction on $J'$ to this restriction. On an offer labeled
$s$, Adam takes any staying reply and initializes the lower strategy
at its destination. On other offers he uses that strategy. Infinitely
many $s$ steps lose for Eve. After the last such step, or from the
start if there is none, a win for Eve would give a winning suffix
against the lower strategy. This also covers a singleton odd target.
No new memory was used.

\subsection{An even greatest priority}\label{sec:even}

A completed step labeled $s$ is a \emph{hit}. Cut just after each hit.
At each hit emit the greatest source priority of the block just
completed. All other steps are called blanks and emit nothing.
The pending maximum since the last cut, initially $\bot$ below all
source priorities, now becomes part of the state. From $n_i$ states
we pass to at most $n=n_{i+1}=n_i(c+1)$ augmented states. Every
hit resets the pending maximum.

For each odd $p$, count the emissions of $p$ in any interval without
an emission larger than $p$. Call the supremum of these counts the
emission bound $C$, with default zero. Let $F$ be the analogous
least factor bound for pairs $(p,s)$ only.
\begin{lem}\label{block}
Starting with empty pending maximum, $C\le F\le 2C+2$, also on
finite plays.
\end{lem}
\begin{proof}
A complete block ends at a hit and starts immediately after the
previous one, or at the beginning. Counted emissions of $p$ give
complete blocks of maximum $p$. Absorb intervening blocks with
smaller maximum into the factors. Conversely take a sequence of
factors as in the definition of $F$. Discard the first and last
and select one $p$ in each remaining factor. The complete block
of each selected position lies inside the original sequence
because of the hits in the adjacent factors. A block cannot contain
three selected positions, since the middle factor would supply a
hit strictly before the last position. Every intervening block is
also inside the sequence. Hence at least half the remaining factors
give distinct emissions of $p$ in an interval with no larger
emission. This uses no completion of a final unfinished block.
\end{proof}

\heading{A counter with carries.}
Use the raw tuple of Section~\ref{sec:routing} with $d$ digits, one per odd source priority,
in decreasing priority order, most significant first. A blank
leaves it unchanged. An emission clears the digits of smaller
priorities and, if odd, increments its own digit with carry.
This is the numerical convention of Section~\ref{sec:routing}
after numbering odd priorities in increasing order and identifying
even priorities that clear the same digits. Thus the definition
of $H$-safety there agrees with $C\le H$.

Avoiding overflow implies $C\le K^d$. Indeed, during an interval
without emissions above an odd $p$, the prefix down to digit $p$
cannot decrease and increases strictly on each emission of $p$.
Consequently by Lemma~\ref{block} it suffices for Eve to avoid
overflow to meet the bound $b$ for the top target. Later we will
use the converse observation with slack. Under bound $H$ a counter
starting at zero has considerable room to spare.

\subsection{Ranking the positions where a block fails}

Adam wants every hit to force overflow or decrease an ordinal rank.
Between hits he will use induction on the smaller target interval.
A configuration consists of an address, an augmented state and a
finite raw tuple. Think of one block as a game with a set $A$ of
forbidden destinations. Throughout this game impose the factor
bound $b$ for the lower targets $J'=J\setminus\{s\}$, checked
from scratch. At a first hit, Eve succeeds exactly if these tests
hold, the tuple does not overflow and the new configuration lies
outside $A$. Without a hit use ordinary lower parity on an infinite
play, and the usual stopping rules on a finite one. In particular
a replyless offer labeled $s$ is a successful stop after a safe
prefix and produces no emission.

Let $P(A)$ contain the starts with no winning block strategy.
Enlarging $A$ makes success harder, hence $P$ is monotone. Set
$A_0=\varnothing$, $A_{\alpha+1}=P(A_\alpha)$ and take unions at
limits. The sequence increases by monotonicity, including at a limit
since each earlier successor stage is included in the image of the
union. It stabilizes, as strictly growing at every countable successor
would require uncountably many configurations. We call the first entry stage the
\emph{rank} of a configuration in the fixed point. It is always a successor.

Outside the fixed point, fix winning blocks against that fixed point
and concatenate them, always carrying the actual updated configuration.
Hits separate all lower chains. Infinitely many hits give even target
parity, and a final block without a hit supplies its own terminal or
parity guarantee. There is no infinite concatenation of zero-length
blocks since a continuing block consumes a completed hit. Starting with empty
pending maximum and $z=0$, this gives an emission bound of $K^d$,
and hence top factor bound at most $2K^d+2$ by Lemma~\ref{block}.
This also applies before a stop with an unfinished final block.
Thus every start at which we need to spoil has a rank with the
initial data $(\bot,0)$. This implication uses
only the existence of Eve strategies outside the fixed point.

\heading{Lower games.}

Fix a successor $\beta=\alpha+1$ up to stabilization and a finite
tuple $z$. Write $x$ for an address together with an augmented state.
Use the section
\[
                    U_{\beta,z}=\{x:(x,z)\in A_\beta\}.
\]
It includes \emph{all} positions at this tuple that entered earlier.
This allows the rank to decrease on a lower move without leaving
the section. At each such position every move has a reply,
and for a hit some reply overflows or reaches $A_\alpha$, since
otherwise the single offer wins the block. When $J'$ is nonempty,
$s-1$ is its greatest label and odd. Retain all moves and exactly the
lower replies staying in this section, using the updated pending
maximum. Each list is nonempty. If all replies left, a first $s-1$
followed at each successor by a winning block against $A_\alpha$
would win. Such blocks exist by nonmembership in
$A_\beta=P(A_\alpha)$, and $s-1$ cuts all lower tests.

No member wins the restricted $J'$-game at $b$. Otherwise simulate that
strategy up to an exit. Staying forever wins the block, and a retained
reply certifies the identical safe sequence of pairs through any exiting step.
At the exit successor, with the \emph{updated} pending maximum and the
same $z$, choose a winning block against $A_\alpha$. Keep a first hit
as prescribed. For a first lower move replace only its target by
$s-1$ and simulate its intended label. Either completed step cuts lower
tests. The latter substitution leaves the move, reply identities,
pending maximum, hit pattern, eventual parity and any first hit test
including the destination unchanged. A successful terminal offer needs
no substitution. This would win the block from a member of $P(A_\alpha)$.
Empty $J'$ needs neither a staying-reply assertion nor a splice.

Apply induction separately to each such section, simultaneously from
all its members. Choose one table and initialization function per
section \emph{before} constructing the routing. The section data for a
fixed input use only a finite annotation as above, since pending
maxima are finite and staying is independent of the lower label.
Indeed every remaining label is below each enclosing even priority,
so all update its pending maximum in the same way. Membership of
the successor in each enclosing section is therefore unchanged
when one such label is substituted for another.
Tables can reuse the same private label names across all sections.

\subsection{How to keep only finitely many configurations}\label{sec:selection}

A direct strategy for Adam could now store the entire raw tuple.
At a hit he forces overflow or a smaller rank. While waiting he plays
the lower game for the current section. But the tuple ranges over
$K^d$ possibilities, and $K$ grows with $h$. We need to keep only
a bounded number of representatives at each address. Changing
representatives can undo a rank decrease. Even in the absence of
hits, it might force the lower strategy to restart forever.

Here is the precise selection problem. Attach to each ranked
configuration the index
\[
                        \lambda=(\beta,z)
\]
in lexicographic order, using its \emph{first} entry stage $\beta$.
Thus equal indices give equal tuples. We work with finite lists at
each address, proceeding down the tree. Each list contains two kinds
of candidates.
\begin{itemize}
\item Add a fresh configuration with empty pending maximum and zero
tuple for every required start at that address.
\item Extend each selected representative at the parent. For a hit
use the fixed reply forcing overflow or descent, omitting overflowing
extensions. For a blank include every reply staying in the section of
the parent representative. Send each extension to its actual child.
\end{itemize}
Keep the identity of the parent and of the reply, even for equal
destinations. An extension weakly decreases the index, strictly on
a hit. This uses the fact that a blank preserves the raw tuple and
stays within the section, though it may drop to an earlier rank.

Apply Section~\ref{sec:routing} to these lists, routing only
within the same augmented state. The selection lemma takes the
following form here.

\begin{lem}[Routing]\label{routing}
Suppose at most $n$ states occur at each address, $H\ge1$ and
$K\ge(4n+1)H+2$. Use the tuple updates above without overflow, allowing arbitrary
finite arrivals with finite tuples and arbitrary subsets of extensions.
It suffices that indices belong to a well-order, determine the tuple,
and weakly decrease on extensions, strictly on hits. One can select at
most $2^n-1$ representatives per state so that, with $v=2nH$,
\begin{enumerate}
\item routing a candidate of tuple $a$ to one of tuple $z$ gives
$F_v(z)\le F_v(a)$,
\item on every infinite $H$-safe routed path on which all selected
tuples have finite $F_v$, eventually every step is blank and the
index stays unchanged through both extension and routing.
\end{enumerate}
\end{lem}

\begin{proof}[Proof of Lemma~\ref{routing}]
Give hits priority $2$ and blanks priority $1$, with the index
as the rank at $2$. Use the actual numerical emission on a hit
and a hold on a blank. There is just one even priority and no
greater priority, so Lemma~\ref{cost:route} gives both conclusions
with margin $2nH$ and $2^n-1$ slots per state.
\end{proof}

\subsection{Finishing the strategy}

Use the lemma with $n=n_{i+1}$. Number the selected representatives
at each address using at most $n(2^n-1)$ slots, distinct even across
augmented states. A slot identifies its representative only at the
current address. The memory carries a slot and one lower memory
state. It fits the announced product. The ordinal and tuple at a slot
are only used to define the local table.

At a start, route the fresh configuration and initialize the lower
strategy of the receiving section. On a hit give the fixed reply and
initialize again at the routed child. If it overflows, the subsequent
memory can be arbitrary. On a lower offer use the actual reply
and memory update of the current lower table. Its extension was
included in the list. Route it and retain the returned lower memory
exactly when the index stayed unchanged throughout this step. This
includes a change of slot within the same section. Otherwise initialize
the lower strategy at the receiver. The parent table can specify
the full new memory. Fill unused entries with arbitrary legal replies
and updates.

Suppose a play following this strategy wins at $H$. No reached
representative allows a replyless move. The augmented state is
preserved in routing, so the pending maximum tracks the actual play.
By Lemma~\ref{block} the emissions are $H$-safe.

At each prefix compare the selected tuple to the tuple whose digit
for each odd $p$ is $v$ plus the actual count of $p$ since the latest
larger emission, or since the start. This is $v$-admissible since
$2v+H+2\le K$. It bounds the initial receiver by routing zero.
Updating the comparison tuple never carries, and a cleared digit
becomes zero where the new comparison tuple allows $v$. By monotonicity
the actual updated tuple stays below or equal to the new comparison
tuple. In particular even a first overflow is impossible. Rounding
at $v$ and routing preserve the inequality.

The play must be infinite. By the second conclusion of
Lemma~\ref{routing}, there is a last initialization, possibly at
the start. From that initialization on, the same lower table has
been followed with its actual memory updates in one section.
All moves and replies are legal there. The lower factor bound
passes to the suffix, and parity is unchanged by deleting a finite
prefix. This contradicts the inductive guarantee. For empty $J'$
there cannot even be an infinite blank suffix.

This finishes the induction. At the outermost level add one initial
memory state. On its first query it uses the start-specific memory
at that position and performs the corresponding response and update.
This gives the common initial state and proves Theorem~\ref{sim:sharp}.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}


\end{document}